\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace,longtable}
\usepackage{fancyhdr,pict2e}
\newcommand{\runningtitle}{Dormant divisors and genus-one curvature fibrations}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Dormant Divisors and Genus-One Curvature Fibrations in a Rank-Six Orthogonal Family},
  pdfkeywords={p-curvature, Cartier descent, orthogonal monodromy, genus-one fibrations}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}

\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\CC}{\mathbb C}
\newcommand{\OO}{\mathcal O}

\newcommand{\dd}{\mathrm d}

\newcommand{\abs}[1]{\lvert #1\rvert}

\allowdisplaybreaks[2]
\makeatletter
\renewcommand{\@pnumwidth}{3.2em}
\makeatother
\begin{document}
\title{Dormant Divisors and Genus-One Curvature Fibrations in a Rank-Six Orthogonal Family}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We determine the zero-$p$-curvature scheme and the nonzero scalar-curvature fibres in a two-parameter family of rank-six orthogonal logarithmic connections on the three-punctured line. For every sufficiently large good prime $p$, the full curvature ideal cuts out a smooth geometrically integral rational divisor. A single short horizontal vector in a rank-four spin system detects dormancy, and the maximal minors of its polynomial system generate the full ideal. The degree over the residue flag is $\lfloor p/5\rfloor+(1+\left(\frac p7\right))/2$ away from one exceptional flag, where we obtain an exact formula with leading term $p/20$. The divisor has multiplicity four in the quartic curvature invariant. Every nonzero scalar fibre is smooth and geometrically integral with elliptic completion of $j$-invariant $1728$. Over $k(a)$ with $k$ algebraically closed the generic curve has Jacobian $V^2=U^3+a^3U$ and index $p$. The singular fibres of the relatively minimal model are $\mathrm{III}^*$ and $p\,\mathrm{III}$. In characteristic zero, for the prescribed spectra in every even rank $r\ge6$, we prove that the monodromy is either the standard $\operatorname{Alt}_{r+1}$ or Zariski dense in $\operatorname{SO}_r$. We give a lower bound for the degrees of the finite points over $\QQ$ and locate both rank-six points explicitly.
\end{abstract}


\section{Introduction}
Let $U=\PP^1\setminus\{0,1,\infty\}$. In characteristic $p>0$ a connection $\nabla$ on $U$ has Frobenius-linear curvature
$\psi_p(\partial)=\nabla_\partial^p-\nabla_{\partial^{[p]}}$ \cite{KatzNilpotent}.
We call $\nabla$ \emph{dormant} when $\psi_p=0$. The characteristic polynomial of $\psi_p$ gives its de Rham--Hitchin invariants. Their common vanishing detects nilpotence, so the zero fibre of these invariants can contain connections with nonzero curvature. How does the dormant scheme sit inside that fibre, and how does it vary when the residue flags are held fixed?

We answer these questions in an explicit nonrigid family of rank-six orthogonal logarithmic connections. The parameter surface is $\mathcal M=\mathbb G_m\times\mathbb A^1$ with coordinates $(\xi,\eta)$. The first coordinate records a residue flag, and the second varies the connection with that flag fixed. Only one scalar curvature invariant is needed in this family. The dormant scheme gives the central component of its zero fibre on the relatively minimal model. A rank-four spin lift turns the zero-curvature equations into a polynomial linear system of small degree. The degree of the resulting divisor over the flag line then controls the number of components of the geometric generic scalar fibre.

\subsection{Main results}
We use geometric isomorphism over an algebraic closure of the indicated field. In the statements on the fixed rank-six chart, \emph{sufficiently good} means outside a finite set of rational primes independent of $(\xi,\eta)$. We specify the sources of these exclusions below.

\paragraph{The full curvature ideal.}
Put $R_p=\FF_p[\xi,\xi^{-1},\eta]$ and $P=\psi_p(x(x-1)\partial_x)$. Let $I_p$ be generated by all coefficients in $x$ of all entries of $P$. Write $a_{4,p}$ for the quartic coefficient after removing the fixed spatial factor in \eqref{eq:rank6-curvature-quartic}, and set $a=a_{4,p}/4$. Theorems~\ref{thm:rank6-global-dormant} and~\ref{thm:rank6-dormant-multiplicity} give
\[
 I_p=(D_p),\qquad a_{4,p}=D_p^4N_p,\qquad D_p\nmid N_p .
\]
The divisor $\mathcal D_p=V(D_p)$ is smooth, geometrically integral and rational. Its coordinate on a dense open comes from the flags of its Cartier descent. Theorem~\ref{thm:short-spin-exact} gives a second description of $I_p$ by the maximal minors of the short spin system \eqref{eq:short-spin-pencil}. The proof that one horizontal vector suffices uses the rigidity of a rank-three quotient. Lifting this argument over the dual numbers recovers the scheme multiplicities.

\paragraph{Degrees over the original flag.}
The flag degree at a geometric value $\xi=c$ is the length of the affine fibre of $\mathcal D_p\to\mathbb G_m$. Theorems~\ref{thm:exact-spin-flag-degree} and~\ref{thm:exact-exceptional-flag-degree} give
\[
 \deg_\eta D_p(c,\eta)=
 \begin{cases}
 \displaystyle\left\lfloor\frac p5\right\rfloor+
       \frac{1+\left(\frac p7\right)}2,&c\ne0,-1,\\[5pt]
 \displaystyle\frac{p+5e-4j_*-10\epsilon}{20},&c=-1 .
 \end{cases}
\]
Here $\left(\frac p7\right)$ is the Legendre symbol, $\epsilon=-\left(\frac p7\right)$, $e\in\{\pm1\}$ satisfies $e\equiv p\bmod 4$, and $j_*$ is the unique element of $\epsilon\{1,-1,-2,-3\}$ congruent to $-p$ modulo five. The degrees have respective leading terms $p/5$ and $p/20$. The missing length at the exceptional flag occurs at $\eta=\infty$ in the projective closure.

\paragraph{The genus-one fibration.}
For $k$ algebraically closed of sufficiently good characteristic, every geometric fibre of $a$ over $\mathbb G_m$ is a smooth integral affine curve with elliptic completion of $j$-invariant $1728$. Its projection to the flag line is separable of degree $4p$ (Theorem~\ref{thm:spin-integral-fibres}). The smooth proper generic curve over $k(a)$ has Jacobian $V^2=U^3+a^3U$ and index $p$. The relatively minimal rational surface has a fibre of type $\mathrm{III}^*$ at zero, with $\mathcal D_p$ giving the central valuation, and a multiple fibre $p\,\mathrm{III}$ at infinity (Theorems~\ref{thm:spin-generic-jacobian}, \ref{thm:spin-central-IIIstar}, \ref{thm:spin-index-p} and~\ref{thm:spin-halphen-model}). On every fixed arithmetic parameter curve of positive genus the scalar is nonconstant after all sufficiently good reductions, by Corollary~\ref{cor:spin-positive-genus-nonnilpotence}.

\paragraph{Arithmetic monodromy.}
The rank-six chart belongs to the family of peripheral classes \eqref{eq:orth-target-spectra} of orders $(2,r+1,r-1)$ in even rank $r\ge6$. Theorems~\ref{thm:orthogonal-exact-finite} and~\ref{thm:rank6-full-dichotomy} give $(r-2)/2$ finite classes, with group $\operatorname{Alt}_{r+1}$ in its standard representation, and Zariski closure $\operatorname{SO}_r$ in every infinite case. By Theorem~\ref{thm:field-growth}, a number field of definition of a finite point has degree at least $(r-1)\log 3/(2\log(2r))>1$ over $\QQ$. In the chart the two finite points are exactly
\[
    3\xi^2+24\xi+20=0,\qquad 140\eta+\xi=0
\]
(Theorem~\ref{thm:rank6-exact-parameters}). Their reductions supply two distinct points of $\mathcal D_p$ in every sufficiently good characteristic.

\subsection{Relation to previous work and scope}
\paragraph{Finite images and covers.}
We use the real rotation group classification of Lange and Mikhailova \cite{LangeMikhailova}, Carter's analysis of Weyl groups \cite{CarterWeyl} and the algebraic group theorem of Guralnick and Saxl \cite[Theorem~8.3]{GuralnickSaxl}. The permutation covers belong to the theory of Shabat polynomials and diameter-four plane trees \cite{AdrianovDiameterFour,BetremaZvonkin,MustyBelyi,ZapponiTrees,LandoZvonkin}. The polynomial used to parametrize these covers also arises in the billiard problem of Gutkin \cite{BFLT}. Two additional steps are needed here. We first exhaust the possible finite orthogonal images with the prescribed spectra. We then compute the trace-zero direct images in the specified logarithmic lattice and match them to the coordinates $(\xi,\eta)$.

\paragraph{Parabolic connections and the spin system.}
The spin lift has spectral multiplicities $(2^2,1^4,1^4)$, the affine $E_7$ type appearing in Boalch's list \cite{BoalchE}. Matsumoto \cite{MatsumotoE} describes the corresponding complex parabolic moduli spaces in terms of initial conditions of difference Painlev\'e equations. Here we fix the actual residues and the logarithmic lattice of Theorem~\ref{thm:rank4-spin}. The original flag map is part of the data. Its degree depends on the chosen projection, as the second pencil in Corollary~\ref{cor:spin-lattes-pencil} illustrates.

For Cartier descent, parabolic bundles and dormancy see \cite{Osserman,WakabayashiIndigenous,LinParabolic,Shen}. We use the relative Cartier equivalence \cite[Theorem~5.1]{KatzNilpotent}, the interpretation of strongly parabolic connections on root stacks \cite[Theorems~4.20 and 4.31]{BorneLaaroussi}, and the parabolic Frobenius and subbundle correspondence \cite[Theorems~4.5 and 4.6]{WakabayashiParabolic}. Our calculation concerns the ideal in the given affine coordinate ring. In particular the two degrees above measure lengths in a flag projection and have a different moduli interpretation from counts of dormant opers.

\paragraph{Spectral and surface models.}
Groechenig's elliptic quotient construction \cite[Sections~4 and 5.3]{GroechenigHilbert} includes a related affine $E_7$ model with a fourth-order action on $y^2=w^3+w$. The quotient has orbifold orders $(2,4,4)$, whereas the orders in our spin realization are $(4,7,5)$. Huang \cite[Lemma~6.13]{HuangHitchin} obtains the $\mathrm{III}^*,\mathrm{III}$ configuration on a relatively minimal Higgs surface. We use the de Rham--Hitchin equivalence for tame orbicurves \cite{GroechenigFlat} with the generic scheme condition discussed in \cite[Warning~6.17]{BarzLog}. Related parahoric and parabolic correspondences appear in \cite{LiSunParahoric,ShenTameGL}.

The theories of Halphen surfaces and elliptic ruled surfaces provide the geometric setting \cite{DolgachevMartinHalphen,AtiyahElliptic}. In particular the ruled surface after $t^4=a$, its multiple fibre and the two translation constructions have precedents in \cite{TogashiUehara,FongMaccan}. The section count on it is given in \cite[Proposition~2.2]{Zahariuc}. Our task is to recover this model from the curvature of the specified connections, identify its ruling with the spectral line-class map, and determine the torsor and its index over the original scalar field. This last step accounts for the multiplicity $p$ at infinity.

\paragraph{Arithmetic scope and good reduction.}
Finite monodromy implies dormancy at almost all good primes. The varying divisors computed here do not settle the converse for a fixed arithmetic parameter, which is the corresponding instance of the Grothendieck--Katz $p$-curvature conjecture.

In the uniform rank-six results we exclude primes dividing fixed denominators or the orders of the tame stabilizers, primes of degeneration of the fixed nonzero coefficients and minors used in the calculations, and the finitely many small primes excluded by the weight, degree and valuation inequalities. The bounds $p>7$ for the two finite reference points and $p>138$ for the stability step are proved in Corollary~\ref{cor:rank6-matching-equations} and Theorem~\ref{thm:rank6-rational-chart}, respectively. They apply to those steps only. For an auxiliary fixed arithmetic object, such as a curve in Corollary~\ref{cor:spin-positive-genus-nonnilpotence}, we also omit its places of bad reduction. The finite checks in Section~\ref{sec:exact-degrees} are independent of the proofs of the uniform formulas.

\subsection{Organization}
Section~\ref{sec:orthogonal-classification} classifies finite monodromy and studies fields of definition. Section~\ref{sec:cartier-background} develops the Cartier flag description. Section~\ref{sec:rank6-chart-main} treats the infinite-image case and constructs the rank-six chart and its spin realization. Sections~\ref{sec:reference-geometry} and~\ref{sec:exact-degrees} determine the dormant scheme and its exact flag degrees. Section~\ref{sec:scalar-geometry} treats the elliptic fibres and their Jacobian. Section~\ref{sec:halphen} determines the index, the Halphen model and the explicit splitting torsors.

\clearpage
\tableofcontents
\clearpage

\section{Finite orthogonal monodromy}\label{sec:orthogonal-classification}
\subsection{Classification of the finite images}\label{subsec:orthogonal-finite-locus}
We determine the finite-image locus of the orthogonal spectral family on the geometrically irreducible part, including the exceptional small ranks. The finite classification does not require adjoint irreducibility. This gives a concrete, finite list of arithmetic target connections, rather than a test involving unknown Betti periods. The group classification used here is the theorem of Lange--Mikhailova \cite{LangeMikhailova}, and the one exceptional finite calculation uses Carter's Weyl-group classification \cite{CarterWeyl}. The resulting arithmetic test does not assert that dormancy forces a point to belong to the list.

Throughout this section let $r\ge6$ be even, put $n=r+1$ and $m=(n-3)/2$, and take peripheral matrices $A,B,C\in\operatorname{SO}_r(\CC)$ with $ABC=I$, of exact finite orders $(2,n,n-2)$ and spectra
\begin{equation}\label{eq:orth-target-spectra}
 \{1^{r-2},-1,-1\},\qquad
 \{\zeta_n^j:1\le j\le n-1\},\qquad
 \{1,1\}\sqcup\{\zeta_{n-2}^j:1\le j\le n-3\}.
\end{equation}
The finite classification will be stated under irreducibility on the defining space. Theorem~\ref{thm:rank6-full-dichotomy} proves that this is automatic and settles the infinite case without an adjoint hypothesis. Geometric isomorphisms of regular singular connections in this section are isomorphisms of the underlying differential modules (simultaneous $\GL_r$-conjugacy of Betti triples).

\begin{lemma}[A bounded finite-image exception on the orthogonal adjoint locus]\label{lem:orthogonal-finite-bound}
Let $r\ge6$ and $L\subset\operatorname{SO}_r(\CC)$ act irreducibly on $\mathfrak{so}_r(\CC)$ by conjugation. If $L$ is infinite, it is Zariski dense in $\operatorname{SO}_r$. If $L$ is finite, its order is at most $2^r J(r)$, with $J(r)$ any Jordan constant for $\GL_r(\CC)$.
\end{lemma}
\begin{proof}
The Lie algebra of the Zariski closure is $L$-invariant, so in the infinite case it is nonzero and hence the entire Lie algebra. Connectedness of $\operatorname{SO}_r$ gives density. In the finite case Jordan's theorem (see \cite{CollinsJordan}) gives an abelian normal subgroup $D\triangleleft L$ of index at most $J(r)$. If some $d\in D$ satisfies $d\ne d^{-1}$, the nonzero matrix $d-d^{-1}$ belongs to $\mathfrak{so}_r$ (using an orthonormal complex frame) and is fixed by $D$. The space of $D$-fixed adjoint vectors is $L$-invariant by normality, so is all of $\mathfrak{so}_r$. Every element of $D$ is then central in the connected group $\operatorname{SO}_r$, whose center has order at most two. Otherwise every element of $D$ squares to the identity, and simultaneous diagonalization gives $|D|\le2^r$. Both cases prove the bound.
\end{proof}

\begin{theorem}[Exact finite image in the orthogonal family]\label{thm:orthogonal-exact-finite}
Under \eqref{eq:orth-target-spectra} and irreducibility on the defining space, the finite-image triples have, up to simultaneous $\GL_r(\CC)$-conjugacy, precisely the following representatives in the standard representation of $\operatorname{Alt}_n$ on the coordinate-sum-zero subspace:
\[
 b:j\longmapsto j+1\pmod n,\qquad
 a=(0\ 1)(d\ d+1),\qquad c=(ab)^{-1},
 \qquad 2\le d\le (n-1)/2.
\]
Thus there are exactly $m=(r-2)/2$ finite-monodromy points, each with monodromy group of order $(r+1)!/2$. Under the additional assumption of adjoint irreducibility, density in the infinite case follows already from Lemma~\ref{lem:orthogonal-finite-bound}. If oriented orthogonal conjugacy rather than $\GL_r$-conjugacy is used, there is exactly one representative of each of these classes for either choice of the special-orthogonal conjugacy class of $B$ within its full orthogonal class.
\end{theorem}
\begin{proof}
Suppose that $G=\langle A,B,C\rangle$ is finite. Let $N$ be the normal closure of $A$. The quotient $G/N$ is generated by the image of $B$, with order dividing both $n$ and $n-2$, so it is trivial. Hence $G$ is generated by conjugates of the rank-two involution $A$.

A finite irreducible orthogonal group of complex matrices is conjugate to a real orthogonal group. Indeed an invariant positive Hermitian form is obtained by averaging. Relative to this form the invariant nondegenerate symmetric bilinear form defines an invertible antilinear intertwiner $J$; in an orthonormal frame it has the form $w\mapsto\overline{Qw}$ for a symmetric invertible matrix $Q$. Its square is $\overline Q Q=Q^*Q$, which is a positive scalar by Schur's lemma. Normalize $J$ to an involution. Its fixed real form is invariant and carries a positive definite invariant real symmetric form (the original form up to positive normalization). Thus $G$ is an absolutely irreducible finite real rotation group, generated by elements with a codimension-two fixed space.

Apply the classification in \cite[Theorem 1 and Section 5.1]{LangeMikhailova}. Realifications of complex unitary reflection groups with a reducible complexification are excluded by absolute irreducibility. An imprimitive system of blocks of dimension at least two is impossible even without adjoint irreducibility. An involution interchanging two blocks of dimension $e$ has rank $e$ for its difference from the identity on their sum. Thus for $e\ge2$ the induced permutation of $A$ is either the identity or one transposition, since $\rk(A-I)=2$. The block permutations of $B,C$ have odd order, hence are even. The relation $ABC=I$ forces the block permutation of $A$ to be even, so it is the identity. But $G$ is the normal closure of $A$, so every block is invariant under $G$, contrary to irreducibility. A real monomial group is likewise impossible: a signed permutation matrix of odd order has only positive signed cycles, and a primitive $n$th-root eigenvalue would require a cycle of length at least $n>r$. This rules out the classical monomial types $B_r,D_r$ and all other monomial cases in the classification. In rank at least ten the only remaining group is the orientation-preserving part of the Weyl group of type $A_r$, namely the standard $\operatorname{Alt}_n$.

For $r=6$ the additional possibilities are $W^+(E_6)$, its extension by $-I$, and the six-dimensional rotation representation of $\operatorname{PSL}_2(7)$. The first two have order not divisible by $7$ (their orders are $25920$ and $51840$); the last has order $168$, not divisible by $5$. For $r=8$ the additional exceptional group is an extension of $\operatorname{Alt}_8$ by a group of order $2^7$. It has no element of order $9$: such an element would inject into the quotient, whereas a permutation of eight letters cannot have order $9$. The remaining possibility $W^+(E_8)$ is excluded in Lemma~\ref{lem:e8-exception-test} below. This completes the group exclusion in every stated rank.

In the standard representation of $\operatorname{Alt}_n$, adding the trivial line recovers the permutation representation. The spectra in \eqref{eq:orth-target-spectra} force cycle types $(2,2,1^{n-4})$, $(n)$ and $(n-2,1,1)$. After relabeling, $b$ is the cyclic shift. A fixed point of $ab$ arises precisely from a transposition of $a$ of the form $(j\ j+1)$ in cyclic indices. Since $ab$ has exactly two fixed points, both disjoint transpositions of $a$ are such adjacent pairs. Conversely multiplying the cycle by these transpositions removes the two fixed letters from the cycle and leaves an $(n-2)$-cycle. The centralizer of $b$ in the permutation group is its cyclic subgroup. Its action on unordered pairs of disjoint adjacent edges identifies the separation $d$ with $n-d$, giving exactly the displayed range.

For completeness every such pair generates $\operatorname{Alt}_n$, even for composite $n$. An invariant nontrivial block system for a transitive group containing $b$ must be the residue classes modulo a proper divisor of $n$ (the block containing $0$ is a subgroup of the cyclic regular group). The block size is odd and at least three. Since $a$ sends $0$ to $1$, it would have to move every element of two distinct blocks, contradicting its four-letter support. The generated group is primitive. If $2\le d\le(n-3)/2$, the supports of $a$ and $b^{d+1}ab^{-(d+1)}$ meet in the single letter $d+1$. If $d=(n-1)/2$, use $b^{d-1}$ instead; the supports meet in $d$. Their commutator is a $3$-cycle. A primitive permutation group containing a $3$-cycle contains the alternating group (Jordan's theorem); alternatively the normal closure of this cycle is transitive by primitivity, its triple-support hypergraph is connected, and the cycles on successively intersecting triples generate the alternating group on their union. For the latter assertion, a triple meeting the union in two letters adjoins its third letter by conjugating with the alternating group on the union. If it meets in one letter, conjugating to change that letter and taking a product with an inverse first gives a triple meeting in two letters, and one adjoins the two new letters successively. The initial union has three letters, and conjugation and inversion give both orientations on each needed unordered pair. Since all generators are even, the group is exactly $\operatorname{Alt}_n$.

Distinct separations give distinct simultaneous linear conjugacy classes: an intertwiner of the standard triples induces an automorphism of the faithful group $\operatorname{Alt}_n$, and for $n\ge7$ every automorphism is induced by a permutation of the $n$ letters. A permutation conjugating the chosen $b$ to itself is a cyclic shift, which gives exactly the equivalences already counted. The standard representation and its exterior square are irreducible (the restrictions of the corresponding symmetric-group hook representations to $\operatorname{Alt}_n$ remain irreducible for $n\geq7$). Finally Schur's lemma allows any linear intertwiner of the orthogonal triples to be rescaled into $O_r$. The common centralizer there is $\{\pm I\}$, of determinant $+1$ since $r$ is even, so each full orthogonal orbit has two special-orthogonal orbits. The centralizer of $B$ alone in $O_r$ has determinant $+1$, because its eigenvalues are distinct and none is $\pm1$; the two orbits are distinguished by the two special-orthogonal classes of $B$. This proves the counting assertions.
\end{proof}

\begin{lemma}[The rank-eight Weyl-group exception]\label{lem:e8-exception-test}
In the reflection representation of $W(E_8)$, let $A$ be an involution with a two-dimensional negative eigenspace and $B$ have characteristic polynomial $(X^9-1)/(X-1)$. If $(AB)^7=I$, then $\langle A,B\rangle$ is a proper subgroup of $W^+(E_8)$. In particular the exceptional group in rank eight cannot occur in Theorem~\ref{thm:orthogonal-exact-finite}.
\end{lemma}
\begin{proof}
Carter's Tables 3 and 11 in \cite{CarterWeyl} show that the only fixed-point-free conjugacy class of order nine in $W(E_8)$ is the class with diagram $A_8$. We may therefore take $B$ to be the cyclic coordinate shift on the sum-zero hyperplane in $\mathbb R^9$. Use the $E_8$ root system in this hyperplane with roots $e_i-e_j$ and the vectors $\pm(\sum_{i\in J}e_i-\frac13\sum_{i=0}^8 e_i)$ for $|J|=3$. These have squared norm two; this is the standard $A_8$ realization of $E_8$. Carter's Lemmas 2 and 5 express $A$ as the product of the reflections in two orthogonal roots. We give a complete small integer enumeration of these pairs, using the exact algorithm below. For clarity the following describes all loops, tests and outputs of the enumeration; it requires neither floating-point arithmetic nor an enumeration of the Weyl group itself.

Scale root vectors by three and choose one representative per root line. The resulting list is
\[
 \mathcal R=\{3(e_i-e_j):0\le i<j\le8\}\ \cup\
 \{3\textstyle\sum_{i\in J} e_i-\sum_{i=0}^{8}e_i: |J|=3\}.
\]
It has $36+84=120$ members, each of squared norm $18$. For every unordered pair $(u,v)$ in this list with $u^tv=0$, set $M=9I_9-uu^t-vv^t$. The matrix of $A$ on the hyperplane extended by the identity on the all-ones line is $M/9$. Test $(MB)^7=9^7 I_9$. For each accepted pair, compute the orbits on $\mathcal R$ modulo sign by the two maps $u'\mapsto Mu'/9$ and $u'\mapsto Bu'$. Exact integer arithmetic gives
\[
\begin{array}{lr}
\text{orthogonal pairs tested}&3780\\
\text{pairs satisfying the seventh-power identity}&81\\
\text{two difference-type lines among accepted pairs}&27\\
\text{two triple-type lines among accepted pairs}&54\\
\text{one line of each type among accepted pairs}&0\\
\text{accepted pairs with orbit sizes }(36,84)&81.
\end{array}
\]
Here orbit computation is simply repeated closure of the smallest unused line under the two permutations, followed by removal of the resulting orbit. The test and orbit computations were performed with arbitrary-precision integers using the Python 3 enumeration described above; its assertions check the counts and the bijective permutations on the 120 lines. These counts give an exhaustive finite verification of the lemma: $W(E_8)$ is transitive on root lines, and $W^+(E_8)$ is also transitive since the reflection in a target line corrects orientation while stabilizing the line. Every tested pair meeting the order condition instead has two orbits. No classification of a larger set of approximate real matrix solutions is implicit in this check.
\end{proof}

\subsection{Covers and fields of definition}\label{subsec:cover-fields}
The exact finite locus admits a description by rational maps, and its fields of definition are controlled by an explicit polynomial of degree $m$. This removes the need to evaluate complex Betti traces to recognize finite monodromy in this particular family. After moving the totally ramified point and its image to infinity, the covers of the indicated passport are Shabat polynomials. Their bicoloured plane trees have a vertex of valency $n-2$, two arms of length two and all remaining arms of length one. The diameter-four plane-tree literature \cite{AdrianovDiameterFour}, the low-degree catalogues discussed in \cite{BetremaZvonkin}, and the Belyi database \cite{MustyBelyi} supply antecedents at the cover level. With the index of \cite{BFLT} set equal to $n-1$, its polynomial in the Gutkin problem is exactly $P_n$ below. The multiplicity at one and the unit-circle property are recorded in \cite[Lemmas~20--21]{BFLT}. We include the short root calculation to explain the real parameter and the descent of the associated differential module.

\begin{theorem}[Belyi equations for every finite point]\label{thm:orthogonal-belyi-locus}
Label the base punctures $1,0,\infty$ by $A,B,C$, respectively. Put
\[
 P_n(X)=(n-2)X^n-nX^{n-1}+nX-(n-2).
\]
Define $F_n(T)\in\ZZ[T]$ by the reciprocal-polynomial identity
\begin{equation}\label{eq:belyi-target-polynomial}
 \frac{P_n(X)}{(X-1)^3}=X^m F_n(X+X^{-1}).
\end{equation}
Then $F_n$ has degree $m$, leading coefficient $n-2$, and $m$ distinct real roots, all in $(-2,2)$. For each root $\theta$, take a root $\lambda$ of $\lambda+\lambda^{-1}=\theta$, and set
\begin{align*}
 Q_\lambda(w)&=w^2-\frac{(n-2)(1+\lambda)}{n-1}w+\frac{(n-2)\lambda}{n},\\
 f_\lambda(w)&=Q_\lambda(1)\frac{w^n}{Q_\lambda(w)}.
\end{align*}
These are exactly the degree-$n$ Belyi covers of the finite triples in Theorem~\ref{thm:orthogonal-exact-finite}, up to isomorphism over the labelled base. The two choices of $\lambda$ give isomorphic covers, and different roots $\theta$ give distinct covers and distinct differential modules. The corresponding rank-$r$ connection $V_\theta$ is the trace-zero summand of the finite \'etale direct image of the trivial line connection along $f_\lambda$ restricted over the three-punctured base. It admits a model over $\QQ(\theta)$.
\end{theorem}
\begin{proof}
The natural permutation cover of a finite triple has cycle types $(2,2,1^{n-4})$, $(n)$ and $(n-2,1,1)$. Its compactification has genus zero by Riemann--Hurwitz: the three ramification deficits sum to $2+(n-1)+(n-3)=2n-2$. Choose coordinates upstairs sending the unique point above zero to zero, the point of ramification index $n-2$ above infinity to infinity, and one of the two simple ramification points above one to $1$. The other simple ramification point is then $\lambda\ne0,1$. The function is a nonzero constant times $w^n/Q(w)$ with $Q$ a monic quadratic having distinct nonzero roots. Its two critical points away from zero and infinity are the roots of $nQ-wQ'$. Specifying them as $1,\lambda$ gives exactly $Q_\lambda$. The condition $f(1)=1$ fixes the scale, and $f(\lambda)=1$ is equivalent to $P_n(\lambda)=0$ because
\[
 Q_\lambda(1)=\frac{n-(n-2)\lambda}{n(n-1)},\qquad
 Q_\lambda(\lambda)=\frac{\lambda(n\lambda-(n-2))}{n(n-1)}.
\]
Conversely a root of $P_n$ other than $1$ is nonzero and makes both displayed quantities nonzero. A repeated root of the quadratic would also be a root of $nQ-wQ'$, which would make one of the quantities zero. Thus the quadratic has two distinct nonzero roots. The resulting rational function has exactly the prescribed ramification, and its cover is connected. Its monodromy in the natural permutation representation has the cycle types already analyzed in Theorem~\ref{thm:orthogonal-exact-finite}, and hence is $\operatorname{Alt}_n$. Interchanging the two simple ramification points replaces $\lambda$ by its inverse; no other ambiguity remains in the normalization.

The root $1$ has multiplicity exactly three in $P_n$, since $P_n'''(1)=n(n-1)(n-2)\ne0$. The other roots are simple: at a common root of $P_n,P_n'$ the identity $XP_n'-nP_n=0$ gives $X^{n-1}=(n-1)X-(n-2)$. Substitution into $P_n=0$ gives $(n-1)(n-2)(X-1)^2=0$. Also $P_n(-1)=-4(n-1)\ne0$. The quotient in \eqref{eq:belyi-target-polynomial} is reciprocal of degree $2m$. Integral symmetric Laurent polynomials in $X,X^{-1}$ are integral polynomials in $X+X^{-1}$, by the recursion for $X^j+X^{-j}$. This proves the integral polynomial assertion and its degree. To locate its roots, put $\lambda=e^{2i\phi}$ with $0<\phi<\pi$. The root condition is equivalent to
\[
 (n-2)\sin(n\phi)-n\sin((n-2)\phi)=0,
\]
which is twice the numerator of the derivative of $\sin((n-1)\phi)/\sin\phi$. This quotient is the Chebyshev polynomial of the second kind $U_{n-2}(\cos\phi)$. The polynomial $U_{n-2}$ has $n-2$ distinct roots in $(-1,1)$, so its derivative has $n-3$ distinct roots there by Rolle's theorem. They produce all $n-3$ roots of $P_n$ other than $1$ on the unit circle. Pairing inverse roots gives $m$ distinct values $\theta=4\cos^2\phi-2$ strictly between $-2$ and $2$.

For descent, use the coordinate $w=(1+\lambda)z$, permitted since $\lambda\ne-1$. The map becomes
\[
 f_\lambda((1+\lambda)z)=
 \frac{K_\lambda z^n}{z^2-\frac{n-2}{n-1}z+\frac{n-2}{n(\theta+2)}},
 \qquad K_\lambda=Q_\lambda(1)(1+\lambda)^{n-2}.
\]
The equality $P_n(\lambda)=0$ gives $K_{\lambda^{-1}}=K_\lambda$. Hence this coefficient lies in $\QQ(\theta)$, including if the quadratic equation for $\lambda$ splits over that field. This constructs the cover over $\QQ(\theta)$. The trace map of the \'etale algebra splits off the trivial summand in characteristic zero, and its kernel is the standard permutation local system. Equivalently its differential module is obtained algebraically by taking the field trace-zero subspace of $\QQ(\theta)(w)$ over $\QQ(\theta)(x)$ with the derivation extending $\dd/\dd x$. An explicit rational matrix can be obtained without any period computation. In the descended coordinate $z$ let $Q(z)=z^2-\frac{n-2}{n-1}z+\frac{n-2}{n(\theta+2)}$ and $K_\lambda$ be the numerator coefficient above. Work in the degree-$n$ field extension given by $K_\lambda z^n-xQ(z)=0$. The elements
\[
 z^j-\frac1n\operatorname{Tr}_{\QQ(\theta)(z)/\QQ(\theta)(x)}(z^j),\qquad 1\le j\le n-1,
\]
form a basis of the trace-zero subspace. Differentiate using
\[
 \partial_x z=\frac{Q(z)}{nK_\lambda z^{n-1}-xQ'(z)}.
\]
Polynomial reduction modulo the defining polynomial and inversion by the extended Euclidean algorithm then give the connection matrix in this basis; the trace commutes with the extended derivation, so the differentiated basis stays in the trace-zero subspace. This is a rational differential-module presentation, not necessarily a logarithmic matrix on a trivial bundle. The regular-singular Riemann--Hilbert correspondence identifies this with the required connection. Distinct covers give distinct modules by the automorphism argument of Theorem~\ref{thm:orthogonal-exact-finite}. All constructions are defined over algebraic numbers. This proves the assertion.
\end{proof}

\begin{corollary}[Exact field-of-definition obstruction]\label{cor:orthogonal-fields}
For a number field $K\subset\CC$, a finite-monodromy connection in the locus \eqref{eq:orth-target-spectra} can be defined over $K$ if and only if its parameter $\theta$ belongs to $K$. When $n=r+1$ is prime, the $m$ finite points form a single Galois orbit, and each requires a field of degree at least $m$ over $\QQ$. More precisely $F_n$ is irreducible and a number field over which such a point is defined must contain a copy of the totally real field $\QQ(\theta)$ of degree $m$. Thus, for example, no connection in this locus defined over $\QQ$ has finite monodromy when $r+1$ is prime.
\end{corollary}
\begin{proof}
The construction of $V_\theta$ from the trace-zero \'etale algebra is Galois-equivariant and the parameters are distinct as geometric connections. Any automorphism of $\overline\QQ$ fixing the field of definition of a connection fixes its isomorphism class, hence fixes $\theta$. The converse is the explicit descent in Theorem~\ref{thm:orthogonal-belyi-locus}. If $n$ is prime, reduce $P_n$ modulo $n$ to obtain $-2(X-1)^n$. Dividing by $(X-1)^3$ and using $T-2=(X-1)^2/X$ gives
\[
 F_n(T)\equiv -2(T-2)^m\pmod n,
 \qquad F_n(2)=\frac{n(n-1)(n-2)}6.
\]
The leading coefficient of $F_n$ is $n-2$ and $n\ge7$, so $F_n(T+2)$ is Eisenstein at $n$. Its roots are real by the preceding theorem. The statements follow. The conclusion over $\QQ$ concerns the exact fixed spectra and defining irreducibility; it does not assert existence of an almost-everywhere dormant connection over $\QQ$ in this locus.
\end{proof}

The orbit statement for prime $n$ also has an interpretation in the arithmetic of diameter-four trees. The branch type at the central vertex is $(1^{n-4},2,2)$. For prime $n$ every nonempty proper subsum of the branch lengths is prime to $n$. In the notation of \cite[Section~9, Theorem~9.3]{ZapponiTrees} this is the regular case at infinity, with $h=1$ and
$n_0=\gcd(2(n-4),(n-4)(n-5),2)=2$.
The theorem gives a ramification index divisible by $(n-3)/2$ in the field of moduli, which already accounts for all the trees. The Eisenstein argument above gives this orbit directly in the coordinate $\theta$.

\begin{theorem}[Degrees and orbits of finite points]\label{thm:field-growth}
For every odd $n=r+1\ge7$ and every root $\theta$ of $F_n$ one has
\begin{equation}\label{eq:field-growth}
 [\QQ(\theta):\QQ]\ \ge\ \frac{(n-2)\log 3}{2\log(2n-2)}\ >\ 1 .
\end{equation}
In particular no finite point of \eqref{eq:orth-target-spectra} is defined over $\QQ$. For each fixed number field $K$, only finitely many even ranks admit a finite point defined over $K$.

The number of Galois orbits is at most the number of distinct prime divisors of $n-2$. In particular, there is a single orbit if $r-1$ is a prime power. There is also a single orbit for all but $O_\varepsilon(X^{4/5+\varepsilon})$ even ranks $6\le r\le X$, for every $\varepsilon>0$.
\end{theorem}
\begin{proof}
Write $\theta=\lambda+\lambda^{-1}$ as in Theorem~\ref{thm:orthogonal-belyi-locus}. All conjugates of $\lambda$ have absolute value one. We first show that $\theta$ cannot be an algebraic integer. Otherwise $\lambda$ would be integral, and
\[
 (n-2)(\lambda^n-1)=n(\lambda^{n-1}-\lambda)
\]
would imply that $(\lambda^n-1)/n$ is integral, since $\gcd(n,n-2)=1$. All its conjugates have absolute value at most $2/n<1$. Taking norms gives $\lambda^n=1$, and the same identity gives $\lambda^{n-2}=1$. This would force $\lambda=1$, which was excluded.

Let $L=\QQ(\theta)$, $d=[L:\QQ]$, and let $\mathfrak d=\{u\in\OO_L:u\theta\in\OO_L\}$ be the denominator ideal of $\theta$. The leading coefficient of $F_n$ shows that $(n-2)\theta$ is integral. Thus $\mathfrak d$ is a proper ideal dividing $(n-2)$, with absolute norm at least three since $n-2$ is odd. Put
\[
 z=n-(n-2)\lambda,\qquad z'=n-(n-2)\lambda^{-1}.
\]
Both $z+z'$ and $zz'$ lie in $\OO_L$, so $z$ and $z'$ are integral. The equation $P_n(\lambda)=0$ gives $\lambda^{n-2}z=z'$, whence
\[
 \lambda^{n-2}+\lambda^{2-n}=\frac{z^2+(z')^2}{zz'}.
\]
The left side is a monic integral polynomial of degree $n-2$ in $\theta$, by the recurrence $C_0=2$, $C_1=T$, $C_{j+1}=TC_j-C_{j-1}$. At every prime of $L$ at which $\theta$ has negative valuation, the leading term has strictly smaller valuation than all other terms. The denominator ideal is therefore exactly $\mathfrak d^{\,n-2}$. It divides $(zz')$ because the numerator on the right is in $\OO_L$. At every embedding of $L$ we have $0<zz'\le(2n-2)^2$. Hence
\[
  3^{n-2}\le \mathrm N(\mathfrak d)^{n-2}
       \le \lvert\mathrm N_{L/\QQ}(zz')\rvert\le(2n-2)^{2d}.
\]
This proves the lower bound. The bound exceeds one by $3^5>12^2$ and the increase of $3^{n-2}/(2n-2)^2$ for $n\ge7$. The assertions for fields of definition follow from Corollary~\ref{cor:orthogonal-fields} and the divergence of the bound.

By \eqref{eq:belyi-target-polynomial} the two highest coefficients of $F_n$ are $n-2$ and $2(n-3)$, which are coprime. Factor this primitive polynomial into primitive irreducible integral factors with positive leading coefficients. Each leading coefficient exceeds one by nonintegrality of the roots. A prime dividing two such coefficients would divide both highest coefficients of $F_n$, which is impossible. Thus the leading coefficients are pairwise coprime and their product is $n-2$. This gives the orbit bound.

Finally, Borisov, Filaseta, Lam and Trifonov \cite[Theorem~4]{BFLT}, with their parameter set equal to $r$, give irreducibility of $P_{r+1}(X)/(X-1)^3$ for even $r$ outside the stated exceptional set. A factor $H(T)$ of $F_{r+1}$ of degree $j$ would yield the factor $X^jH(X+X^{-1})$ of degree $2j$ in this quotient. Hence its irreducibility implies that of $F_{r+1}$. The Galois-equivariant identification in Theorem~\ref{thm:orthogonal-belyi-locus} transfers this conclusion to the finite points.
\end{proof}

For example the target polynomials in the first four even ranks are
\[
\begin{array}{c|l|c}
 r&F_{r+1}(T)&\text{number of finite points}\\ \hline
 6&5T^2+8T-1&2\\
 8&7T^3+12T^2-6T-8&3\\
 10&9T^4+16T^3-15T^2-24T+1&4\\
 12&11T^5+20T^4-28T^3-48T^2+9T+12&5
\end{array}
\]
The expressions were also checked by direct polynomial division and substitution in \eqref{eq:belyi-target-polynomial}. In rank six the two parameters are $(-4\pm\sqrt{21})/5$. The field is already visible in the tree calculation of \cite[Example~2.2.27]{LandoZvonkin}. Taking $(m,n)=(2,1)$ in the notation of that example gives discriminant $3(m+2n)(2m+3n)=84$. The residue computation of Theorem~\ref{thm:rank6-exact-parameters} will locate the corresponding points in the de Rham chart. In rank eight the classification uses the finite root-line check above; no irreducibility of the displayed cubic is needed for the counting result.

\section{Cartier descent and stable orthogonal flags}\label{sec:cartier-background}
Let $C$ be a smooth projective geometrically connected curve over a number field and $D$ a reduced marked divisor. After a finite field extension, label the marked points $x_1,\ldots,x_s$ of $D$. Suppose the local monodromy is semisimple with rational exponents. Use the logarithmic extension with horizontal exponents
\[
 \lambda_{ij}\in[0,1)\cap\QQ,\qquad 1\le i\le s,\quad 1\le j\le r,
\]
where the residue eigenvalues of $\nabla$ are $-\lambda_{ij}$. Thus $\deg E=\sum_{i,j}\lambda_{ij}$ by the degree--residue identity. Take a common positive denominator $N$. For each $u\in(\ZZ/N\ZZ)^\times$ put
\begin{equation}\label{eq:horn-weights}
 w_{ij}(u)=\{-u^{-1}\lambda_{ij}\}\in[0,1),
\end{equation}
where $\{\cdot\}$ denotes fractional part and an integral representative of $u^{-1}$ is used. If $p\equiv u\pmod N$ is sufficiently large, the least nonnegative residue $b_{ij}=[\lambda_{ij}]_p$ satisfies the exact identity
\begin{equation}\label{eq:horn-affine}
 b_{ij}=p w_{ij}(u)+\lambda_{ij}.
\end{equation}
This choice of logarithmic lattice avoids the ambiguity at integral exponents. Equal weights are combined into a single step of a flag.

\begin{theorem}[Arithmetic Cartier stability]\label{thm:cartier-stability}
Let $(E,\nabla)$ be a fixed arithmetic logarithmic connection with the normalized semisimple rational exponents above on any smooth projective curve. At every sufficiently large good prime at which $\psi_p=0$, its horizontal Cartier descent $H$ on $C'=C^{(p)}$, with the filtration at the punctures supplied by the logarithmic lattice, is parabolically semistable for the weights $w_{ij}(p\bmod N)$ and has parabolic degree zero. If the characteristic-zero differential module is geometrically irreducible, this parabolic bundle is stable at every sufficiently large such prime.
\end{theorem}
\begin{proof}
Fix a good prime with zero $p$-curvature, and work over an algebraic closure of its residue field. Set $H=\ker(F_*\nabla)$. Its rank is $r$ by Cartier descent over the generic point. The evaluation $F^*H\to E$ is injective and an isomorphism away from $D$.

Here is the local description, including the compatibility with subbundles that is essential for the proof. Write $t$ for a local parameter, $z=t^p$ on $C'$, and let $A=\nabla_{t\partial_t}$. On the completed lattice $E$ we have $A^p=A$, since $(t\partial_t)^{[p]}=t\partial_t$. The operator is linear over $k[[z]]$, and its polynomial $X^p-X$ has simple roots. Applying the eigenspace projectors to lifts of a residue eigenbasis gives a $k[[t]]$-basis $e_j$ with $Ae_j=-b_{ij}e_j$. The horizontal $k[[z]]$-basis is $h_j=t^{b_{ij}}e_j$. Equip $H_{x_i'}$ with the decreasing filtration whose step at weight $w$ is spanned by those $h_j$ for which $w_{ij}\ge w$. This filtration is intrinsic: it is the filtration on horizontal initial values by the order of their evaluations in $E$, with the orders $b_{ij}$ in $[0,p-1]$. The ordering and repetitions of $b_{ij}$ agree with those of $w_{ij}$ for all sufficiently large $p$.

Let $B\subset H$ be any nonzero subbundle with locally free quotient, of rank $k_0$, and let $E_B$ be the saturation in $E$ of the image of $F^*B$. It is invariant under the logarithmic connection: at the generic point it is invariant, and saturation extends this property across every point. Write $J_i(B)$ for the submultiset of the indices $j$ occurring in the graded pieces of the induced filtration of $B_{x_i'}$. To calculate the local modification length, take a basis of $B$ adapted to the induced fibre filtration. For a basis vector of weight $w_{ij}$, all coefficients at strictly smaller weights are divisible by $z=t^p$, while the leading coefficients at its own weight are linearly independent in the corresponding graded piece. Since all $b_{ij}<p$, dividing its evaluation by $t^{b_{ij}}$ gives a regular vector. The divided vectors have linearly independent initial values, by the adapted basis property. Thus they form a basis of the saturated image. It follows that the local length is precisely $\sum_{j\in J_i(B)}b_{ij}$. Consequently
\begin{align}
 \deg E_B
 &=p\deg B+\sum_i\sum_{j\in J_i(B)}b_{ij}\notag\\
 &=p\,\operatorname{pardeg}_{w(u)}(B)+\sum_i\sum_{j\in J_i(B)}\lambda_{ij}.\label{eq:horn-degree}
\end{align}
For $B=H$ this gives $\operatorname{pardeg}(H)=0$, using the characteristic-zero degree--residue identity, whose degree is preserved by reduction.

For each rank $k_0$, the degrees of subbundles of $E_p$ have a uniform upper bound $M_{k_0}$ independent of sufficiently large $p$. Indeed, choose a fixed injection $\bigwedge^{k_0}E\hookrightarrow A_{k_0}^{\oplus m_{k_0}}$ with $A_{k_0}$ a line bundle; the injection persists after spreading out, so one can take $M_{k_0}=\deg A_{k_0}$. The parabolic degrees in \eqref{eq:horn-degree} belong to $N^{-1}\ZZ$ and the final sum is nonnegative. If some proper subbundle had positive parabolic degree, we would obtain $\deg E_B\ge p/N>M_{k_0}$ for large $p$, a contradiction. This proves semistability.

Suppose now that the characteristic-zero module is geometrically irreducible. Failure of parabolic stability supplies a proper subbundle of parabolic degree zero, hence a proper invariant saturated subbundle of $E_p$ of degree exactly $\sum_i\sum_{j\in J_i(B)}\lambda_{ij}$. This belongs to a fixed finite set of integers. For each of the finitely many possible ranks and degrees, use the relative Quot scheme of the fixed integral model of $E$. The locus of locally free quotients with invariant kernels is constructible: local freeness is open, and on that locus invariance is the vanishing of the second fundamental form $E_B\to(E/E_B)\otimes\Omega^1_C(\log D)$. Equivalently, its zero condition can be imposed on finite-type charts after stratifying for base change of the Hom space. The resulting constructible image in the arithmetic base has empty geometric generic fibre by irreducibility, so is supported at finitely many closed primes. Removing these primes proves stability.
\end{proof}
\subsection{A pencil and a flag quotient for stable dormant connections}\label{subsec:orthogonal-dormant-pencil}
We now describe the stable dormant data for the orthogonal spectral family \eqref{eq:orth-target-spectra} in a single characteristic, including a uniform flag quotient and a rational normal form in rank six.

Write $r=2h$ with $h\ge3$ and $n=r+1$. Label the three marks $a,b,c$ by their peripheral orders $2,n,n-2$, respectively. We may change coordinates to $a=0,b=1,c=\infty$. Let $k$ be a perfect field of sufficiently large characteristic $p$, and use the normalized horizontal exponents in $[0,1)$:
\begin{equation}\label{eq:dormant-orth-weights}
 \{0^{r-2},1/2,1/2\},\qquad
 \{j/n:1\le j<n\},\qquad
 \{0,0\}\sqcup\{j/(n-2):1\le j<n-2\}.
\end{equation}
For an exponent $\lambda$, put $b_\lambda=[\lambda]_p$ and $w_\lambda=\{-p^{-1}\lambda\}$, where the inverse is taken modulo the denominator. As in Theorem~\ref{thm:cartier-stability}, $b_\lambda=pw_\lambda+\lambda$. The multisets of $w_\lambda$ are exactly \eqref{eq:dormant-orth-weights} at all three marks, though the exponent labels are permuted. For sufficiently large $p$ the ordering of the $b_\lambda$ agrees with that of the $w_\lambda$. Let $l_x$ be the number of positive weights at a mark $x$; then
\[
 (l_a,l_b,l_c)=(2,r,r-2),\qquad
 \sum_{x,j}w_{x,j}=r,\qquad
 \sum_j b_{x,j}=(p+1)l_x/2.
\]

We consider logarithmic connections $(E,\nabla)$ with the indicated residue eigenvalues $-\lambda$ in $k$, zero $p$-curvature and a horizontal nondegenerate symmetric rational form $q_E:E\otimes E\to k(\PP^1)$ (invariant under changes of the rational frame). We require that the form be perfect away from the marks, have at most a simple pole at each mark, and in local bases have elementary divisors of orders $-1$ repeated $l_x$ times and $0$ repeated $r-l_x$ times. These are the exact lattice conditions for the canonical logarithmic extension of an arithmetic orthogonal connection of type \eqref{eq:orth-target-spectra}: in characteristic zero the exponents pair as $\lambda,1-\lambda$ when positive and pair with zero when zero, so that the symmetric horizontal form has precisely these pole orders. Finite local monodromy permits the usual local exponent model without logarithms. These algebraic elementary-divisor conditions spread out for each fixed arithmetic connection. The determinant connection of the normalized lattice need not have a nowhere-vanishing horizontal volume section on the complete curve. No orientation is included in the data here. We require geometric stability of the parabolic vector bundle of degree zero obtained by Cartier descent, for the weights $w_\lambda$; in particular stability tests all subbundles, not only isotropic ones. Every sufficiently large dormant reduction of a fixed geometrically irreducible arithmetic orthogonal connection in the locus satisfies this stability condition by Theorem~\ref{thm:cartier-stability}. Isomorphisms of the paired objects are horizontal bundle isomorphisms preserving the rational symmetric form.

\begin{theorem}[Pencil classification of stable dormancy]\label{thm:orth-dormant-pencil}
Let $H=\ker(F_*\nabla)$ on the Frobenius-twisted projective line, with its weighted flags. For the stable dormant data just specified one has
\[
 H\simeq \OO(-1)^{\oplus r}.
\]
The descended symmetric form $q_H:H\otimes H\to\OO$ can be written in homogeneous coordinates $[X:Z]$ (on the Frobenius twist) as
\begin{equation}\label{eq:orth-dormant-pencil}
 q_H=(X-Z)\bigl(Xq_U+Zq_W\bigr),\qquad
 k^r=U\oplus W,\quad \dim U=2,\quad \dim W=r-2,
\end{equation}
where $q_U,q_W$ are nondegenerate symmetric forms on their indicated summands, extended by zero on the other. Both forms are split. The positive-weight subspaces at $a,b,c$ are $U,k^r,W$, respectively. At $a$ there is no further flag. At $c$ the further data are a complete isotropic flag of $(W,q_W)$, and at $b$ a complete isotropic flag of $(U\oplus W,q_U+q_W)$; the lower-weight flags are determined by orthogonal complementation. Every such choice giving a geometrically stable parabolic bundle arises from a unique paired dormant object up to isomorphism. All assertions are valid over $k$.

Fix the split forms and a standard complete isotropic flag at $c$. Let $\mathcal F_r$ be the variety of complete isotropic flags of the split $r$-dimensional symmetric space, including both choices of component of its maximal isotropic subspaces. Let $\mathcal F_r^{\rm st}$ be its open subset on which the resulting parabolic vector bundle is geometrically stable. If $B_W$ is the Borel subgroup of $\operatorname{SO}(W)$ stabilizing the flag at $c$, the paired isomorphism classes over $k$ are exactly
\begin{equation}\label{eq:orth-dormant-quotient}
 \mathcal F_r^{\rm st}(k)\big/\bigl(\operatorname{O}(U)(k)\times B_W(k)\bigr).
\end{equation}
Over an algebraic closure the stabilizer of every stable flag in this group is exactly $\{I,-I\}$.
\end{theorem}
\begin{proof}
First $H$ is a rank-$r$ bundle and $\deg H=-r$. One may obtain the degree either from the parabolic degree-zero condition or from the determinant of the form below. Stability and nonnegative weights exclude every subline of degree at least zero. The splitting theorem on the projective line, valid also over $k$, therefore forces $H=\OO(-1)^r$.

At a marked point take a parameter $t$ and the parameter $z=t^p$ in Frobenius coordinates. The logarithmic operator satisfies $\nabla_{t\partial_t}^p=\nabla_{t\partial_t}$. Its eigenspace projectors give a local frame $e_j$ of $E$ with eigenvalues $-b_j$, and a horizontal frame $h_j=t^{b_j}e_j$ of $H$. This is the construction in Theorem~\ref{thm:cartier-stability}. It also follows that any flag-adapted frame of $H$ has an associated frame of $E$ obtained by dividing by the same powers of $t$; changing the adapted frame has the coefficients to lower-weight steps divisible by $z$, so does not change the lattice. The form on the horizontal vectors is a differential constant, hence belongs to the fraction field of $k[[z]]$. Its pole order after pullback is at worst one, because the $h_j$ are regular in $E$ and $q_E$ has at most a simple pole. Since all orders of a differential constant are divisible by $p$, the form on $H$ is regular. It is perfect away from the marks.

At a mark the determinant of the form in the horizontal frame has order on the original curve
\[
 2\sum_j b_j-l_x=(p+1)l_x-l_x=pl_x.
\]
Thus its order on the Frobenius twist is $l_x$. If one vector belongs to the positive-weight step, its evaluation has positive order greater than one for sufficiently large $p$ (all weights are fixed rational numbers), and its pairing with every regular horizontal vector vanishes modulo $z$. The radical of the reduced form therefore contains the $l_x$-dimensional positive-weight space. The determinant order $l_x$ forces equality and also forces all the nonunit elementary divisors to have order exactly one. In particular the first-order form on this radical, obtained by dividing the pairing by $z$ and reducing, is nondegenerate; it is independent of how vectors in the radical are lifted.

For positive weights $w_i,w_j$ with $w_i+w_j>1$, the order of $q_E(h_i,h_j)$ is at least $b_i+b_j-1>p$ for sufficiently large $p$. Consequently the first-order form on the radical pairs these weight steps to zero. Complementary weights sum to one, and their corresponding positive indices sum to $p+1$. The symmetry of the multiplicities and nondegeneracy show that the flags on the radical are self-dual for its first-order form. More explicitly, for the distinct positive weights at $b,c$, the steps of weight greater than $1/2$ form a complete isotropic flag ending in a maximal isotropic subspace; the orthogonal complements give all other steps. At $a$ the only positive weight is $1/2$ and no additional flag condition is imposed. The weight-zero part has only a single step, so there are no additional choices there.

Since $H=\OO(-1)^r$, the form $q_H$ is a symmetric matrix of quadratic homogeneous polynomials. At $b$ its entire fibre vanishes, so it is divisible by $X-Z$. The remaining linear pencil is $XM+ZN$. Its value at $a$ has rank $r-2$, and its value at $c$ has rank $2$. Put $U=\ker N$, $W=\ker M$. Their intersection is zero, since the form is generically nondegenerate, and their dimensions sum to $r$. On this decomposition $M$ is supported on $U$ and nondegenerate there, and $N$ is supported on $W$ and nondegenerate there. This proves \eqref{eq:orth-dormant-pencil}. The first-order forms on the respective radicals at $a,b,c$ are, up to nonzero scalars, $q_U,q_U+q_W,q_W$. The full isotropic flags at $c,b$ imply that $q_W$ and $q_U+q_W$ are split over $k$. Witt cancellation (in odd characteristic) then implies that $q_U$ is split as well.

Conversely start with the pencil and the indicated flags. Apply ordinary Cartier pullback to $H$, away from the marks, and at a mark enlarge the lattice in its rational differential module to the lattice generated by $t^{-b_j}F^*h_j$ for an adapted local frame. The construction is independent of the frame and of the choice of parameter, glues, and is logarithmic with residue eigenvalues $-b_j=-\lambda_j$ in $k$. It has zero curvature, since on the rational module it is the ordinary Cartier connection. The chosen forms and flags guarantee that the induced horizontal form has at most simple poles: entries with two zero weights are regular, entries with one positive weight are divisible by $z$ before enlargement, and entries of positive weights with sum greater than one are divisible by $z^2$. For the remaining positive-weight pairs, $b_i+b_j\le p+1$ for sufficiently large $p$. The order after enlargement is thus at least $-1$. Complementary weights give the nondegenerate first-order graded pairing in the coefficient of $t^{-1}$, of rank $l_x$; the determinant has order exactly $-l_x$ by the preceding determinant calculation in reverse. Hence the exact elementary divisors are as required. This construction is inverse to logarithmic Cartier descent. In families of the paired flags, the inverse construction is performed using local frames adapted to direct-summand flags, with the same powers $t^{-b_j}$. The transition divisibilities and the conditions on the coefficients of the pairing used above are identities of modules over the base, not just fibrewise inequalities. The complementary graded pairings are perfect, so the specified determinant's leading coefficient is a unit locally on the base. Thus these inverse lattices are locally free and have the stated form and residue projectors over arbitrary parameter bases. For the forward construction at zero curvature, the logarithmic idempotents for $X^p-X$ and the relative Cartier equivalence used in Lemma~\ref{lem:dormant-global-tangent} recover the horizontal bundles and weighted flags compatibly with base change. The local morphism condition is equally explicit: a horizontal map between two adapted frames is a matrix of differential constants; it is regular on the enlarged lattices if and only if its Cartier matrix is regular and preserves the weighted flags. Indeed its entries in the enlarged frames have orders $p\ord_z f_{ij}+b_i-b_j$, and $\abs{b_i-b_j}<p$. This proves the claimed equivalence on isomorphisms and, without the isometry requirement, on horizontal Hom spaces for the same weights.

Finally, all automorphisms of $\OO(-1)^r$ are constant matrices. Preserving the pencil is equivalent to preserving its two summands and their respective forms, giving $\operatorname{O}(U)\times\operatorname{O}(W)$. The split orthogonal group acts transitively over $k$ on complete isotropic flags of $W$ (including both components); choose a hyperbolic frame adapted to the flag to see this. Its stabilizer is the Borel $B_W$ of the connected group. This proves \eqref{eq:orth-dormant-quotient}. Geometric stability for parabolic vector bundles implies that their parabolic endomorphisms are scalar, by the usual stable-bundle Hom lemma; it follows equally from the parabolic kernel and saturated-image slope inequalities. Scalars preserving a nondegenerate symmetric form are precisely $\pm I$. This proves the stabilizer assertion.

We record also uniqueness of the form up to scalar on a fixed stable unpaired object. In the local enlarged frame the matrix of any compatible horizontal symmetric form is regular on the weight-zero block, has at worst a simple pole on the positive block, and has regular mixed blocks. The mixed-block assertion follows from the divisibility by $z$ before enlargement and $b_j<p$. If $D$ is the diagonal matrix equal to the identity on the zero block and $t^{-1}I$ on the positive block, the form matrix is $D M$ with $M$ regular and invertible: regularity follows from the block conditions and invertibility from its determinant order $-l_x$. For two forms the comparison matrix is consequently $M_1^{-1}M_2$, regular at the marks, and it is regular away from them because both forms are perfect. The comparison is horizontal. By the local morphism criterion and stability it is scalar. This proves that over an algebraic closure the underlying stable unpaired connection determines the paired class, and over a finite field the scalar multiples of a given form fall into exactly two isometry classes (the two square classes), since every horizontal automorphism is scalar.
\end{proof}

\begin{theorem}[Dimension and uniform finite-field count]\label{thm:orth-dormant-count}
For fixed even $r\ge6$ and all sufficiently large characteristics, $\mathcal F_r^{\rm st}$ is nonempty and dense in both components of $\mathcal F_r$. Its geometric orbit space has dimension
\begin{equation}\label{eq:orth-dormant-dim}
 h-2=(r-4)/2.
\end{equation}
Over any finite field $k=\FF_q$ in those characteristics let $D_r(q)$ be the number of $k$-isomorphism classes of paired stable dormant objects in Theorem~\ref{thm:orth-dormant-pencil}. Then, writing $d_h=h(h-1)$,
\begin{equation}\label{eq:orth-dormant-count}
 D_r(q)=\frac{\#\mathcal F_r^{\rm st}(\FF_q)}{(q-1)^h q^{(h-1)(h-2)}}
       =2q^{h-2}+O_r(q^{h-3}).
\end{equation}
The implied constant is independent of $p$ and of the extension degree defining $q$. In particular $D_6(q)=2q+O(1)$. For underlying normalized logarithmic connections admitting the required pairing, with isomorphisms not required to preserve a chosen form, the corresponding count is exactly $D_r(q)/2=q^{h-2}+O_r(q^{h-3})$; it also counts their geometric classes admitting such a $k$-model. An explicit upper bound for the paired count is
\[
 D_r(q)\le \frac{2\left(1+q+\cdots+q^{h-1}\right)
 \displaystyle\prod_{j=1}^{h-1}(1+q+\cdots+q^{2j-1})}
 {(q-1)^h q^{(h-1)(h-2)}}.
\]
\end{theorem}
\begin{proof}
Fix one of the explicit finite-monodromy target connections of Theorem~\ref{thm:orthogonal-belyi-locus}, with its invariant symmetric form from the permutation pairing. It is geometrically irreducible, and all sufficiently large reductions have zero curvature and stable parabolic Cartier descent by Theorem~\ref{thm:cartier-stability}. At each sufficiently large characteristic this gives a geometric point of $\mathcal F_r^{\rm st}$. Stability is open for the fixed weighted flags. The two components of $\mathcal F_r$ are interchanged by a determinant-minus-one isometry on $U$, preserving the flag at $c$ and the pencil; hence both contain a stable point and the stable subset is dense in both.

The dimension of each component of the full isotropic flag variety of a split $2h$-space is the number $h(h-1)$ of positive roots of type $D_h$. The dimension of $\operatorname{O}(U)\times B_W$ is $1+(h-1)^2$. All stable orbits have that dimension by the finite stabilizer assertion, giving \eqref{eq:orth-dormant-dim}; equivalently this is the dimension of the geometric moduli of stable orbits, or of the quotient stack with finite inertia. No scheme structure of the curvature-zero locus is inferred from the count.

For uniformity in the finite-field estimate the split flags, split pencil and their rational weights are fixed over a localization of $\ZZ$. The weights as ordered multisets do not depend on the prime class. Parabolic stability is an open condition in this fixed family (one can use the bounded degrees and relative Quot incidence conditions of the relative Quot argument above). After localization its complement is a bounded algebraic family of closed subsets of the two flag varieties, of fibre dimension at most $d_h-1$ by the preceding nonemptiness. More explicitly the underlying bundle is fixed, so a possible destabilizing subbundle has rank in a fixed finite interval and degree in a bounded interval, since the sum of the weight corrections is bounded and the ordinary degree has a uniform upper bound. The flag incidence conditions and the corresponding Quot parameter problem are of finite type; equivalently use openness of parabolic stability. A fixed projective embedding and bounded defining degrees give a uniform $O_r(q^{d_h-1})$ point bound for the bad fibres, by the elementary degree bound for rational points of algebraic sets (or the uniform form of Lang--Weil). The full split flag variety has $2q^{d_h}+O_r(q^{d_h-1})$ points by its Bruhat cells, one cell of dimension $d_h$ in each component. The same estimate holds for the stable flags.

The split groups have orders
\[
 \#\operatorname{O}(U)(\FF_q)=2(q-1),\qquad
 \#B_W(\FF_q)=(q-1)^{h-1}q^{(h-1)(h-2)}.
\]
Every stable flag has precisely two elements in its rational stabilizer. Dividing the flag count by the common orbit size proves both assertions in \eqref{eq:orth-dormant-count}. The exact upper bound follows from the split flag count, whose Weyl-group length polynomial for type $D_h$ is the product with degrees $2,4,\ldots,2h-2,h$ displayed in the statement; there are two components. For the unpaired count, the comparison-of-forms argument at the end of Theorem~\ref{thm:orth-dormant-pencil} gives exactly two isometry classes of compatible forms on each underlying $k$-object. Moreover two such underlying $k$-objects that are geometrically isomorphic are already isomorphic over $k$: their space of regular horizontal Hom maps is one-dimensional after scalar extension to an algebraic closure, by stability, hence is one-dimensional over $k$ by flat base change for the finite-dimensional section equations. Every nonzero such map is an isomorphism. This establishes the asserted interpretation of the count.
\end{proof}

\begin{proposition}[One rational parameter in rank six]\label{prop:rank-six-dormant-chart}
For $r=6$, over an algebraically closed field of sufficiently large characteristic, a dense open part of the stable orbit space in Theorem~\ref{thm:orth-dormant-count} is given by one parameter in $\PP^1$, with distinct parameters giving distinct geometric paired classes. Both the finite list of excluded parameters in this chart and the number of stable orbits outside it are bounded independently of the characteristic. The chart uses no varying degree or transcendental period.
\end{proposition}
\begin{proof}
Use the exterior-square realization of the split six-dimensional symmetric space. Write $L=P\oplus Q$ with $P=\langle e_1,e_2\rangle$, $Q=\langle e_3,e_4\rangle$, and give $\bigwedge^2 L$ the symmetric wedge pairing with values in a fixed volume line. Then
\[
 U=\bigwedge^2P\oplus\bigwedge^2Q,\qquad W=P\wedge Q.
\]
The split forms in \eqref{eq:orth-dormant-pencil} may be identified with the restrictions of this pairing, since all are split. Fix the flag at $c$ given by the line $\langle e_1\wedge e_3\rangle$ inside the isotropic plane $e_1\wedge Q$. The exterior-square isogeny $\SL_4\to\operatorname{SO}_6$ has kernel $\mu_2$ and identifies the connected stabilizer of these data with the image of block upper triangular matrices in $\operatorname{S}(\GL_2\times\GL_2)$. Indeed the two decomposable generators of $U$ record the planes $P,Q$, and the flag in $W$ records the chosen lines in them. The two components of the full orthogonal flag variety at $b$ are interchanged by the disconnected part of $\operatorname{O}(U)$. It is enough to use one component and its connected stabilizer. In that component a full flag $\ell\subset M\subset J$ in $L$ corresponds to the isotropic flag
\[
 \bigwedge^2M\ \subset\ \ell\wedge J\ \subset\ \ell\wedge L
\]
of dimensions $1,2,3$. These are the usual flag-variety identifications for the exterior-square isogeny; one may recover $\ell,J,M$ from the three wedge subspaces.

On the open locus where the projections of $\ell$ into $P,Q$ have nonzero $e_2,e_4$ coordinates, the block upper triangular group takes $\ell$ to
\[
 \ell_0=\langle e_2+e_4\rangle.
\]
Its stabilizer on the four-dimensional space consists of diagonal matrices of the form $\operatorname{diag}(a,d,c,d)$ with $acd^2=1$. The covector of a hyperplane $J$ containing $\ell_0$ has the form $(\alpha,\beta,\gamma,-\beta)$. On the further open locus $\alpha\beta\gamma\ne0$, this diagonal stabilizer takes $J$ to
\[
 J_0=\ker(1,1,1,-1),
\]
by choosing $a=\alpha d/\beta$, $c=\gamma d/\beta$ and solving the determinant condition for $d$. The remaining stabilizer in $\SL_4$ is scalar (and acts trivially on flags). Thus the intermediate plane is the sole remaining invariant. Explicit representatives are
\[
 M_\xi=\langle e_2+e_4,\ e_1-e_3+\xi(e_1-e_2)\rangle,
 \qquad \xi\in\PP^1,
\]
where at infinity the second vector is $e_1-e_2$. The two vectors $e_1-e_3,e_1-e_2$ give a basis of $J_0/\ell_0$. The nonempty stable open of the flag variety meets this dense normal-form locus, so stability holds for all but finitely many parameters in the displayed chart. The excluded set is uniformly bounded, by the fixed algebraic family and the fixed weights used in Theorem~\ref{thm:orth-dormant-count}. The complement of the normal-form locus in the chosen flag component is closed of dimension at most five. Every stable orbit has dimension five in this component, so its closure in the complement is an irreducible component of dimension five. A component cannot contain two different dense locally closed orbits. The number of these components is uniformly bounded since this complement is defined over a fixed localization of $\ZZ$. This gives the assertion for the boundary. The displayed normal form and the local enlargement construction in Theorem~\ref{thm:orth-dormant-pencil} give explicit connections from the flag parameter in each characteristic. No simultaneous characteristic-zero lift with vanishing curvature is asserted.
\end{proof}

The following observation will give a uniform stability criterion for the connections in the next section. The proof uses only the weight pattern and works in arbitrary even rank in our family.

\begin{lemma}[Absence of strictly semistable bundles]\label{lem:automatic-stability}
Let $r\ge6$ be even. Every semistable parabolic vector bundle of parabolic degree zero on the three-marked projective line over an algebraically closed field, with weight multisets \eqref{eq:dormant-orth-weights}, is stable.
\end{lemma}
\begin{proof}
Suppose a proper nonzero subbundle has parabolic degree zero. The number of its weights equal to $1/2$ at the first mark is even, since $n$ and $n-2$ are odd. Thus either the subbundle or its quotient has only zero weights at that mark. Denote this nonzero parabolic bundle by $F$. Both the subbundle and quotient are semistable of parabolic degree zero, by additivity for the induced filtrations. Every splitting summand of $F$ has degree at most $-1$ since every weight at the second mark is positive. As a quotient line it has degree at least $-1$, since the two remaining weights sum to less than two and its parabolic degree is nonnegative. Hence $F=\OO(-1)^{\oplus\rk F}$. The two remaining flags on the constant multiplicity space admit a common adapted basis. Indeed one may successively lift bases of the graded spaces for the first filtration, choosing on each graded space a basis adapted to the filtration induced by the second and lifting inside its indicated steps. Each resulting line has parabolic degree zero by semistability and additivity. This would give
\[
             j/n+k/(n-2)=1,\qquad 1\le j<n,\quad 0\le k<n-2,
\]
contrary to $\gcd(n,n-2)=1$.
\end{proof}

\section{The rank-six de Rham chart and spin realization}\label{sec:rank6-chart-main}
\subsection{Monodromy in even rank and the rank-six arithmetic chart}\label{subsec:rank6-arithmetic-chart}
We return to the orthogonal spectra \eqref{eq:orth-target-spectra}, with the labels $a=0,b=1,c=\infty$ of \eqref{eq:dormant-orth-weights}. We first settle the infinite-image case in all even ranks. We then construct the rank-six de Rham chart and give its explicit curvature tests. We also determine the possible curvature characteristic polynomials in the even-rank orthogonal spectral family. In rank six the nonnilpotent case has a fixed elliptic splitting cover.

\begin{theorem}[Monodromy dichotomy in every even rank]\label{thm:rank6-full-dichotomy}
Let $r\ge6$ be even and $n=r+1$. A complex representation of the three-punctured sphere with the peripheral conjugacy classes of \eqref{eq:orth-target-spectra} is irreducible on its defining space, even without an orthogonal structure. If the representation preserves a nondegenerate symmetric form, its Zariski closure is either the standard finite image of $\operatorname{Alt}_n$ or the full $\operatorname{SO}_r$. Every regular singular orthogonal connection of this type defined over $\QQ$ has Zariski-dense monodromy in $\operatorname{SO}_r$. Over any fixed number field the same density conclusion holds in all sufficiently large even ranks.
\end{theorem}
\begin{proof}
Write $\Gamma=\langle A,B,C\rangle$ and $V=\CC^r$. On any nonzero invariant subspace the three determinants have pairwise coprime orders dividing $2,n,n-2$ and their product is one. Thus all three are one. The multiplicity of $-1$ for $A$ on the subspace is zero or two. In the first case $A$ acts trivially there. Then $B$ and $C$ act as inverses, hence trivially by coprimality. This contradicts the absence of the eigenvalue $1$ for $B$. In the second case the same argument excludes a nonzero quotient. This proves irreducibility.

Suppose now that the representation is orthogonal. The determinants give $G=\overline{\Gamma}^{\,\mathrm{Zar}}\subset\operatorname{SO}(V)$. The finite case is Theorem~\ref{thm:orthogonal-exact-finite}. Assume $G$ is infinite. We verify the hypotheses of the small-codimension classification of Guralnick and Saxl \cite[Theorem~8.3]{GuralnickSaxl}. The normal closure of $A$ in $\Gamma$ is $\Gamma$, since in the quotient $B,C$ are inverses of coprime orders.

\emph{Primitivity.} In a nontrivial direct-sum decomposition permuted by $\Gamma$ the summands have a common dimension $e$ by irreducibility. For $e\ge2$, the block permutation argument in Theorem~\ref{thm:orthogonal-exact-finite} applies to infinite groups as well. Each transposition contributes $e$ to the rank of $A-I$, so $A$ induces at most one transposition. The odd orders of $B$ and $C$ make this permutation even. Thus $A$ fixes each block, and normal generation contradicts irreducibility.

If all blocks are lines, $G^\circ$ is a connected subgroup of a diagonal torus and is nontrivial because $G$ is infinite. Its weight spaces are permuted transitively by $\Gamma$. A single weight would give only orthogonal scalars, impossible for a nontrivial connected torus. Multiple weight spaces must be lines by the previous paragraph. No weight is trivial, by transitivity. The form pairs each weight with its inverse, and a nontrivial torus character differs from its inverse. The resulting pairs give a system of two-dimensional blocks, already excluded.

\emph{Tensor indecomposability.} Suppose that $G$ acts by tensor products on $V_1\otimes V_2$, with $u=\dim V_1\ge2$ and $v=\dim V_2\ge2$. If the two factors could be interchanged, the induced action of $\Gamma$ on them would be trivial since $B,C$ have odd order and generate $\Gamma$. The two projective actions of $A$ must both be nontrivial. Otherwise normal generation would make one projective action of $\Gamma$ trivial, contradicting irreducibility. Since $A^2=I$, inverse rescalings of its two factors make both non-scalar involutions. If their negative eigenspaces have dimensions $x,y$, then
\[
 2=\rk(A-I)=x(v-y)+(u-x)y\ge u+v-2>2.
\]
Indeed the minimum on $[1,u-1]\times[1,v-1]$ occurs at a corner, and $uv=r\ge6$. This contradiction proves the claim.

\emph{The classification.} The minimum codimension of a scalar eigenspace in the sense of \cite[Theorem~8.3]{GuralnickSaxl} is at most two, as witnessed by $A$. In characteristic zero and even dimension at least six, the $G_2$ and $A_1$ cases in that list do not occur. The six-dimensional symmetric square for $A_2$ is not self-dual. The tensor product of three natural two-dimensional $A_1$-modules has an invariant alternating form and, by irreducibility for their product, no invariant symmetric form. The half-spin image of type $D_4$ already has Lie algebra $\mathfrak{so}_8$ by dimension. Among the natural classical representations only the orthogonal case preserves our form, and then $G$ contains $\operatorname{SO}(V)$.

It remains to exclude the eight-dimensional spin module of type $B_3$. The connected spin image has no outer automorphism and its centralizer consists of scalars. Thus $A$ is a scalar times an element of that image, which can be placed in a maximal torus since it is semisimple. The eight weights are $(\pm e_1\pm e_2\pm e_3)/2$. Flipping the $i$th sign changes the eigenvalue by the value of the character $e_i$ or its inverse. As $A$ is a non-scalar involution, at least one of these ratios is $-1$. Pairing along that direction gives four negative eigenvalues, contradicting $\rk(A-I)=2$.

We have proved $G=\operatorname{SO}(V)$ for every infinite image. The arithmetic conclusions now follow from Theorem~\ref{thm:field-growth}.
\end{proof}

\paragraph{An explicit rational de Rham surface.}
The flag normal form of Proposition~\ref{prop:rank-six-dormant-chart} was a parametrization of the Cartier data in characteristic $p$. We use the same flags, but now construct a connection in characteristic zero with those residue flags on its \emph{dual normalized lattice}. The second parameter is a connection parameter, not another Cartier flag. In what follows $\xi$ is a nonzero scalar and $\eta$ is arbitrary. Put
\begin{align*}
 u&=-\frac{140\eta(\xi+1)+25\xi+12}{140\xi},\
 v&=\frac{140\eta(\xi+1)-8\xi-21}{140},\\
 w&=\frac{140\eta(\xi+1)-7\xi+12}{140\xi},\\
 z&=\frac{-35\eta(\xi+1)+2\xi}{35},
\end{align*}
and define the traceless four-by-four matrix
\begin{equation}\label{eq:rank6-spin-matrix}
 S(\xi,\eta)=
 \begin{pmatrix}
 -1/5&u&v&-u\\
 0&1/5&z&17/140\\
 \eta-1/20&w&-1/10&-w\\
 \eta&31/140&0&1/10
 \end{pmatrix}.
\end{equation}
Use the six-dimensional space $V=\bigwedge^2\QQ^4$ with ordered basis $(e_{12},e_{34},e_{13},e_{14},e_{23},e_{24})$, where $e_{ij}=e_i\wedge e_j$, and symmetric wedge pairing $q$ relative to the volume $e_1\wedge e_2\wedge e_3\wedge e_4$. Write $U=\langle e_{12},e_{34}\rangle$ and $W=\langle e_{13},e_{14},e_{23},e_{24}\rangle$. Let $T$ be the Lie-algebra exterior-square action of $S$ (that is, $T(e_i\wedge e_j)=Se_i\wedge e_j+e_i\wedge Se_j$), and $\Pi_U,\Pi_W$ the two coordinate projections. Define
\begin{equation}\label{eq:rank6-residue-chart}
 R_a=\tfrac12\Pi_U-\Pi_U T\Pi_W,\qquad R_b=\tfrac12 I_6+T,\qquad R_c=I_6-R_a-R_b.
\end{equation}
The connection, in the affine frame of $H_0=\OO(-1)^6$, is
\begin{equation}\label{eq:rank6-connection-chart}
 \nabla_{\xi,\eta}=\dd+\left(\frac{R_a}{x}+\frac{R_b}{x-1}\right)\dd x.
\end{equation}
We use the dual of this connection when referring to the original normalized model with horizontal exponents in $[0,1)$; orthogonality identifies their generic differential modules.

\begin{theorem}[A rational family of dense orthogonal arithmetic connections]\label{thm:rank6-rational-chart}
Equations \eqref{eq:rank6-spin-matrix}--\eqref{eq:rank6-connection-chart} define, over $\QQ$, a family on $\mathbb G_m\times\mathbb A^1$ with the prescribed peripheral spectra in rank six. Its members are geometrically irreducible in characteristic zero, and distinct pairs $(\xi,\eta)$ give distinct geometric isomorphism classes. For every rational pair with $\xi\ne0$, the algebraic monodromy group is $\operatorname{SO}_6$. The formula gives the full affine line of compatible connections for each residue flag in this open flag chart. For $p>138$ every dormant chart member has geometrically stable parabolic Cartier descent on the normalized dual lattice. In every sufficiently large rational characteristic the members of the chart with zero $p$-curvature inject into the geometric stable dormant classes of Theorem~\ref{thm:orth-dormant-pencil}. In particular the number of pairs in $\FF_p^\times\times\FF_p$ with zero curvature is at most $p+O(1)$, with an absolute implied constant for this fixed family.
\end{theorem}
\begin{proof}
Let $q_U,q_W$ be the restrictions of the wedge pairing. In the affine frame of $H_0$ the symmetric horizontal form will be
\[
 q_0(x)=(x-1)(xq_U+q_W).
\]
It is a global quadratic matrix of a map $H_0\otimes H_0\to\OO$. Since $T$ is skew for $q_U+q_W$, its diagonal blocks are skew and its lower left block is the negative adjoint of its upper right block. Direct substitution into \eqref{eq:rank6-residue-chart} gives, with $A(x)=R_a/x+R_b/(x-1)$,
\[
 q_0'(x)=A(x)^t q_0(x)+q_0(x)A(x).
\]
For example, the diagonal contributions are those of the scalar connections $\tfrac12(1/x+1/(x-1))$ on $U$ and $1/(2(x-1))$ on $W$; the off-diagonal blocks have the relation imposed by $xq_U+q_W$. The transition of $\OO(-1)$ at infinity gives the residue $I-R_a-R_b$. All three residues are logarithmic. The rational form is perfect away from the marks and its vanishing elementary divisors at $a,b,c$ are $1$ with multiplicities $2,6,4$, respectively, and zero otherwise, so its inverse on $H_0^\vee$ has precisely the pole elementary divisors required in the preceding subsection.

For the eigenvalues and flags, use the four-dimensional flag frame with successive columns
\[
 e_2+e_4,\quad e_1-e_3+\xi(e_1-e_2),\quad e_1-e_2,\quad e_4.
\]
Its determinant is $-1$. In this frame \eqref{eq:rank6-spin-matrix} is upper triangular with diagonal $(9,1,-3,-7)/28$, by direct multiplication. The exterior-square shifted eigenvalues of $R_b$ are therefore $j/7$ for $1\le j\le6$, in the ordering determined by the flag of Proposition~\ref{prop:rank-six-dormant-chart}. The $U$ diagonal block of $T$ vanishes: the traces of the two diagonal two-by-two blocks of $S$ vanish. Hence $R_a$ has the two distinct eigenvalues $0,1/2$ on its diagonal blocks and is semisimple. On $W$ the induced action of the two upper triangular diagonal blocks of $S$ has diagonal $(-3,-1,1,3)/10$ in the indicated basis, and preserves the standard complete isotropic flag. The residue $R_c$ has zero action on the quotient $U$ and diagonal eigenvalues $4/5,3/5,2/5,1/5$ on $W$. It is semisimple since the positive eigenvalues are distinct and do not coincide with zero. In characteristic zero these nonresonant (apart from equal eigenvalues with semisimple residue) data yield the prescribed finite local monodromies; inversion of the local monodromy eigenvalues on taking the dual does not change the prescribed monodromy spectra. Theorem~\ref{thm:rank6-full-dichotomy} gives geometric irreducibility and density for rational parameters.

We explain the completeness in the displayed flag chart. A connection on $H_0$ in the affine coordinate has matrix $R_a/x+R_b/(x-1)$. Preservation of the pencil $q_0$ first fixes the scalar diagonal terms displayed above. Its remaining diagonal terms are skew on the two summands. If its upper right block is $M(x)$, its lower left block is $-xM(x)^\dagger$, where the adjoint is for $q_U,q_W$. The logarithmic pole conditions at zero, one and infinity imply $M(x)=M/[x(x-1)]$ with $M$ constant. The prescribed residue on $a$ kills the skew diagonal terms at zero, and the zero residue on the quotient at $c$ kills the $U$ skew term at one. The remaining choices are exactly of the form \eqref{eq:rank6-residue-chart} for a skew $T$ with $T_{UU}=0$ and with the prescribed graded actions on the flags at $b,c$. Via the isomorphism $\mathfrak{sl}_4\to\mathfrak{so}_6$, the conditions at $c$ and $U$ mean that the diagonal two-by-two blocks of $S$ are upper triangular with diagonals $(-1/5,1/5)$ and $(-1/10,1/10)$. The condition at $b$ is the triangular condition in the above flag frame. This linear calculation also works over a nonreduced base. In row-major order on the sixteen entries of $S$, let $B$ be the displayed flag frame. Order the equations by the four diagonal entries of $S$, then $S_{21}=S_{43}=0$, then the four diagonal entries of $B^{-1}SB$, its six strictly lower triangular entries in row-major order, and finally $S_{41}=\eta$. Deleting the tenth row gives a square coefficient matrix of determinant $\xi$. Direct substitution of \eqref{eq:rank6-spin-matrix} satisfies all seventeen equations. Thus the solution is unique over any algebra over the coefficient ring with $\xi$ invertible, after inverting the fixed residue denominators. In particular the affine-line normal form introduces no additional infinitesimal parameters. The determinant and substitution can be checked directly from the stated linear system.

The uniqueness of the flag representatives in Proposition~\ref{prop:rank-six-dormant-chart} uses only the specified open flags, not their stability: after fixing the line and hyperplane the remaining block triangular stabilizer acts by scalars on the intermediate planes. Both flag components are interchanged by a determinant-minus-one isometry on $U$, so within the chosen component this gives uniqueness modulo the scalar center. In characteristic zero an isomorphism between the rational differential modules extends to their normalized lattices by the uniqueness of the nonresonant logarithmic extension. Irreducibility shows that it preserves the symmetric form up to scalar. Over an algebraic closure rescale to an isometry. Such an isometry is constant, preserves the pencil, and respects the residue flags. Consequently $\xi$ is determined by the connection and the remaining action on the matrix $S$ is trivial; hence $\eta$ is determined as well.

We give an explicit uniform estimate for the stability step. Suppose $p>138$ and the chart member is dormant. Use the normalized dual lattice $E=H_0^\vee=\OO(1)^6$. Its Cartier descent $H$ has parabolic degree zero. Indeed the local length formula \eqref{eq:horn-degree} applies here, since the exponents have denominators $2,7,5$ and $p>7$ ensures the ordering of the local indices. For a proper saturated subbundle $B\subset H$ of rank $s$, the saturation $E_B\subset E$ has degree at most $s$. Let $\sigma_s$ be the sum at the three marks of the $s$ smallest exponents at each mark. Then
\[
 70p\,\operatorname{pardeg}(B)
 \le 70(s-\sigma_s),\qquad
 \bigl(70(s-\sigma_s)\bigr)_{s=1}^{5}=(60,110,136,138,81).
\]
Since $70\operatorname{pardeg}(B)$ is integral, this proves semistability for $p>138$, independently of both parameters.

Lemma~\ref{lem:automatic-stability} now gives geometric stability.

For sufficiently large $p$, the stable Hom and comparison-of-forms argument of Theorem~\ref{thm:orth-dormant-pencil} shows that geometrically isomorphic dormant normalized models have forms differing only by a scalar. After rescaling, the same flag normal form recovers both parameters. The unpaired count of Theorem~\ref{thm:orth-dormant-count} therefore bounds the number of dormant chart points by $p+O(1)$.
\end{proof}

\begin{theorem}[Exact single-point recurrence in the arithmetic chart]\label{thm:rank6-one-point-test}
At a prime $p>7$ where the parameters are integral and $\xi$ is a unit, put $N_0=R_a+2R_b$ and $N_1=R_a+R_b$ in the residue field. Starting with $Y_{-1}=0,Y_0=I_6$, compute
\begin{equation}\label{eq:rank6-three-term-recurrence}
 2(k+1)Y_{k+1}=-(3kI_6+N_0)Y_k-((k-1)I_6+N_1)Y_{k-1},\qquad 0\le k\le p-2.
\end{equation}
Put
\begin{equation}\label{eq:rank6-obstruction}
 Z_p=(3(p-1)I_6+N_0)Y_{p-1}+((p-2)I_6+N_1)Y_{p-2}.
\end{equation}
Then $\psi_p=0$ identically if and only if $Z_p=0$. More precisely, for $\delta=x(x-1)\partial_x$,
\begin{equation}\label{eq:rank6-Z-is-curvature}
 \psi_p(\delta)|_{x=2}=-Z_p.
\end{equation}
The recurrence and exact single-ordinary-point test also work in any rank for a logarithmic connection on $\OO(-1)^r$ in the indicated Fuchsian frame, with semisimple rational residue eigenvalues at all three marks and sufficiently good reduction. The number of matrix operations is linear in $p$.
\end{theorem}
\begin{proof}
In the affine frame set $Q=x(x-1)$ and $N=(x-1)R_a+xR_b$. A horizontal fundamental series satisfies $QY'+NY=0$. At $x=2+t$, $Q=2+3t+t^2$, $N=N_0+tN_1$, giving \eqref{eq:rank6-three-term-recurrence}. The truncated series $Y=\sum_{i=0}^{p-1}Y_i t^i$ has $(\nabla_{\partial_x}Y)=Z_p t^{p-1}/2+O(t^p)$. Applying $\nabla_{\partial_x}^{p-1}$ at $t=0$ gives $(p-1)!Z_p/2$, since lower derivatives of this series vanish there. On the function field $\partial_x^{[p]}=0$, so this is $\psi_p(\partial_x)(2)$ because $Y(0)=I$. Multiplying by $Q(2)^p=2^p$ and using Wilson's theorem proves \eqref{eq:rank6-Z-is-curvature}.

The matrix $P(x)=\psi_p(\delta)$ is polynomial of degree at most $p$: the endomorphism bundle of $\OO(-1)^r$ is trivial and $\delta$ is logarithmic except for its simple pole as a logarithmic vector field at infinity. Alternatively use the exact numerator recurrence $B_0=I$, $B_{j+1}=QB_j'-jQ'B_j+NB_j$, giving $P=B_p$ and $\deg B_j\le j$. At $0,1$ the curvature on the local logarithmic derivation is $R^p-R=0$ on the fibre, so $P(0)=P(1)=0$. Curvature is horizontal as a rational endomorphism. If it vanishes at the ordinary point $2$, its first nonzero Taylor order there, if any, is divisible by $p$: in the horizontal equation $P'+[A,P]=0$, the connection matrix is regular and the lowest nonzero derivative term cannot otherwise cancel. Thus all entries are divisible by $(x-2)^p$, in addition to $x(x-1)$. Their degree bound forces $P=0$. This proves the equivalence without sampling a large number of ordinary points.
\end{proof}

\paragraph{The curvature spectral polynomial in all even ranks.}
The following local calculation is independent of the preceding chart. It uses horizontality in characteristic $p$, including the full logarithmic operator rather than only its residue. Its relation to the classical parabolic Hitchin base is transparent, but the valuation proof here applies directly to the $p$-curvature, without assuming a Higgs-bundle presentation. For related type-$D$ parabolic Hitchin geometry see \cite{WWWParabolicSO}.

\begin{lemma}[Local cyclic residue valuation]\label{lem:local-residue-cycles}
Let a logarithmic connection in characteristic $p$ have semisimple residue with eigenvalues $\alpha_i\in\FF_p$ at a parameter $t$. Set $P_t=\psi_p(t\partial_t)$. There is a formal frame in which its $(i,j)$ entry has only powers $t^m$ satisfying $m\equiv\alpha_j-\alpha_i\pmod p$, and has no constant term. In a nonzero permutation term of a principal minor, each cycle therefore contributes a positive multiple of $p$ to the valuation. If the total for a cycle is exactly $p$, the residues of the indices in that cycle are pairwise distinct.
\end{lemma}
\begin{proof}
Let $D=\nabla_{t\partial_t}$ on the completed lattice. It is linear over $k[[t^p]]$, and its reduction on the lattice modulo $t^p$ has eigenvalues in $\FF_p$ by the filtration by $t^i$: the graded operators have eigenvalues $\alpha_j+i$. The primary decomposition modulo $t^p$ lifts over the complete ring $k[[t^p]]$ by Hensel factorization of the characteristic polynomial into pairwise coprime primary factors. Denote the resulting summands by $L_a$, $a\in\FF_p$. The relation $D(t v)=t(D+1)v$ shows $tL_a\subset L_{a+1}$: apply a shifted primary annihilating polynomial, which is invertible on every other summand. Choose lifts of the residue eigenbasis in the corresponding $L_{\alpha_i}$ using the primary projectors. They form a $k[[t]]$-basis by Nakayama's lemma. The matrix $P_t=D^p-D$ is $k[[t]]$-linear, commutes with $D$, preserves the primary summands, and is zero modulo $t$ by semisimplicity of the residue. Expanding each coefficient in powers of $t$ modulo $p$ gives the claimed congruence, and the no-constant-term assertion follows from $P_t(0)=0$.

In a permutation cycle the residue differences telescope, so the sum of the positive orders is a positive multiple of $p$. If it is exactly $p$, the partial sums strictly increase from zero to $p$; no two proper partial sums have equal residues modulo $p$. Thus no residue index value repeats around that cycle. This proves the assertion term by term, including when coefficients cancel.
\end{proof}

\begin{theorem}[The restricted orthogonal curvature polynomial]\label{thm:orthogonal-curvature-polynomial}
Let $r=2h\ge6$ and let a connection with a horizontal nondegenerate symmetric rational form have the logarithmic semisimple residues of \eqref{eq:dormant-orth-weights} or their negatives, in sufficiently large characteristic. No assumption of dormancy, stability or irreducibility is made. Set $u=x^p$ and $P=\psi_p(x(x-1)\partial_x)$. There are scalars $a_4,a_6,\ldots,a_{r-2}\in k$ such that
\begin{equation}\label{eq:orthogonal-full-curvature-charpoly}
 \boxed{\det(\lambda I-P)=\lambda^r+(u-1)\sum_{j=2}^{h-1} a_{2j}u^{2j-2}\lambda^{r-2j}.}
\end{equation}
In particular the quadratic coefficient and the determinant (equivalently the Pfaffian after a choice of orientation) vanish identically, and the generic matrix rank is at most $r-2$. The Frobenius-descended characteristic coefficients are controlled by only $h-2$ scalars. The curvature is nilpotent exactly when all these scalars vanish. This is a necessary shape of the characteristic polynomial; no assertion that every point of this coefficient space occurs is needed.

When $a_{r-2}\ne0$, let $S(v)=\sum_{j=2}^{h-1}a_{2j}v^{r-2-2j}$. The nonzero spectral component after removing the factor $\lambda^2$ is birational, in the Frobenius coordinates, to the curve
\begin{equation}\label{eq:orthogonal-spectral-hyperelliptic}
 y^2=S(v)\bigl(S(v)+4v^{r-2}\bigr).
\end{equation}
If $S$ has degree $r-6$ and the polynomial on the right is squarefree, its smooth normalization has genus $r-5$. The quotient by the spectral sign involution $v\mapsto-v$, $y\mapsto y$ has genus $h-3$; thus the corresponding Prym dimension is $h-2$.
\end{theorem}
\begin{proof}
Write $c_j(P)$ for the coefficient of degree $j$ in the entries of $P$, that is the coefficient of $\lambda^{r-j}$. It is horizontal as a scalar and hence belongs to $k(x^p)$. It is a global section on the Frobenius curve of the $j$th tensor power of the logarithmic cotangent bundle: the Frobenius-linearity of curvature gives the indicated transition law. In the coordinate frame chosen for $P$, it is polynomial in $u$ of degree at most $j$, since $\delta$ is logarithmic on the finite affine line and has at most a simple pole relative to the logarithmic tangent at infinity.

Apply Lemma~\ref{lem:local-residue-cycles}. At $a=0$ there are just two residue values, of multiplicities $2$ and $r-2$. In a nonzero permutation term on $j$ indices let $m$ be the number of transitions from the first value to the second. The number of reverse transitions is the same and $m\le\min(2,\lfloor j/2\rfloor)$. Every equal-residue entry has order at least $p$. The two opposite types of different-residue entries have least positive orders adding to $p$. Thus the whole term has order at least $(j-m)p$. In particular the order is at least $p$ for $j=2$, and at least $(j-2)p$ for every $j\ge4$. At $b=1$ the order is at least $p$ for every $j\ge1$. At $c=\infty$ it is also at least $p$ in the local logarithmic frame, and is at least $2p$ for $j=r$: a single permutation cycle through all $r$ indices would include the repeated residue, while two or more cycles already give the required bound. Passing from local logarithmic curvature to $P$ at infinity multiplies the degree-$j$ coefficient by a function of pole order $jp$.

Skew-adjointness for the horizontal symmetric form implies that odd-degree coefficients vanish in odd characteristic. The quadratic coefficient would be a polynomial of degree at most one in $u$, vanishing at both $0$ and $1$, and is therefore zero. For $4\le j\le r-2$, $j$ even, the coefficient has degree at most $j-1$, is divisible by $u^{j-2}(u-1)$, and hence is a scalar multiple of that polynomial. For $j=r$ its degree is at most $r-2$ with the same required divisor of degree $r-1$, so it vanishes. This proves \eqref{eq:orthogonal-full-curvature-charpoly}. A skew-adjoint matrix for a nondegenerate symmetric form has even rank (multiply by the invertible form matrix to obtain an alternating matrix). Its zero determinant thus forces rank at most $r-2$. The nilpotence assertion follows from Cayley--Hamilton.

On the nonzero component divide by $\lambda^2$ and substitute $\lambda=uv$. The resulting equation is $u^2v^{r-2}+(u-1)S(v)=0$. Its quadratic discriminant in $u$ is $S(v)(S(v)+4v^{r-2})$, which gives the stated birational equation. Under the squarefreeness and degree assumptions it has degree $(r-6)+(r-2)=2r-8$ and nonzero constant term. The usual hyperelliptic genus formula gives genus $r-5$. The polynomial is even; replacing $v^2$ by a coordinate gives the sign quotient with squarefree polynomial of degree $r-4=2h-4$, hence genus $h-3$. The Prym dimension is the difference of these genera. This calculation of the normalized component does not assert smoothness of the entire spectral scheme with its repeated zero component.
\end{proof}

\begin{corollary}[A fixed CM elliptic splitting cover in rank six]\label{cor:rank6-cm-cover}
In rank six write $a_{4,p}=a_4$ for the coefficient of Theorem~\ref{thm:orthogonal-curvature-polynomial}. We reserve $a=a_{4,p}/4$ for the scalar of the spin system. The characteristic polynomial is
\begin{equation}\label{eq:rank6-curvature-quartic}
 \lambda^2(\lambda^4+a_{4,p} u^2(u-1)).
\end{equation}
If $a_{4,p}\ne0$, the generic curvature is semisimple of rank four. After a finite extension of the constant field, its four nonzero eigenvalues split on the fixed separable cover
\begin{equation}\label{eq:rank6-fixed-elliptic-spectral-cover}
 Y:\ y^2=w^3+w,\qquad x=w^2+1.
\end{equation}
This is a degree-four map from an elliptic curve of $j$-invariant $1728$, independent of $p$ and the connection. The pullback differential module over the function field of $Y$ is a direct sum of four invariant rank-one modules and one rank-two module of zero curvature; the latter itself splits into rank-one zero-curvature modules over the function field by Cartier descent. With $D$ dual to the invariant differential $\dd w/(2y)$, the four nonzero eigenvalues of $\psi_p(D)$ are constants forming one scalar multiple of $\mu_4$. If $a_{4,p}=0$, then $P^5=0$; thus for every curvature value the stronger matrix identity
\begin{equation}\label{eq:rank6-curvature-identity}
 P^5+a_{4,p} u^2(u-1)P=0
\end{equation}
holds. In particular $a_{4,p}=0$ can be tested by the fourth trace at a single ordinary point, but is not equivalent to dormancy.
\end{corollary}
\begin{proof}
When $a_{4,p}\ne0$, the four nonzero eigenvalues in \eqref{eq:rank6-curvature-quartic} are distinct. Generalized eigenspaces of a skew-adjoint operator for eigenvalues whose sum is not zero are orthogonal (apply the adjoint relation to the generalized eigenspace decomposition). The two-dimensional zero primary space therefore has nondegenerate symmetric form. A nilpotent skew-adjoint endomorphism of a nondegenerate symmetric plane in odd characteristic is zero, as is seen in a hyperbolic basis. Thus the zero space is semisimple, proving the rank assertion.

On the stated cover $y^4=x^2(x-1)$, so all four roots are $c y^p\zeta$ for a constant $c$ with $c^4=-a_{4,p}$ and $\zeta\in\mu_4$. The map has degree four: $w^2=x-1$ and $y^2=w(w^2+1)$; equivalently the indicated fourth-power equation has degree four over $k(x)$ by its order one at $x=1$. The Weierstrass equation has nonzero discriminant and $j=1728$ in characteristic $p>3$. Since $D(x)=4wy$ and $x(x-1)=xw^2$, functoriality and Frobenius-linearity give $\psi_{Y,p}(D)=(4/y)^p P$. The eigenvalues on the four lines are therefore $4^pc\zeta$. The endomorphism is horizontal, so the invariant eigenspaces give the claimed splitting over the function field. Its zero eigenspace has zero curvature; ordinary Cartier descent over the field of differential constants gives its horizontal basis. These are assertions over the generic field, not a splitting of any fixed characteristic-zero connection. The matrix identity follows from the semisimple eigenvalues. If $a_{4,p}=0$, the matrix is nilpotent by \eqref{eq:rank6-curvature-quartic}. It cannot have a Jordan block of size six: if $v$ generated such a block, $P^5v$ would pair to zero with all $P^jv$ for $j>0$ by nilpotence and with $v$ by skew-adjointness and odd characteristic, contradicting nondegeneracy. Hence $P^5=0$ also in this case. Newton's identities give $\tr(P^4)=-4a_{4,p} u^2(u-1)$, proving the scalar test. Nonzero nilpotent cases are not eliminated by this identity; the exact computations below exhibit them.
\end{proof}

\subsection{The exact rank-six finite locus and half-order resonance detection}\label{subsec:rank6-finite-resonance}
We now identify the finite points in the actual de Rham chart, rather than only in the abstract Belyi classification. A separate local calculation reduces the full matrix curvature test to the first resonance at the order-two puncture. It also factors the quartic spectral coefficient as a product of two local quadratic expressions. Both calculations concern the explicit arithmetic connections, without any assumption about the density of dormant primes.

\begin{theorem}[Exact finite-monodromy parameters]\label{thm:rank6-exact-parameters}
In the chart \eqref{eq:rank6-spin-matrix}--\eqref{eq:rank6-connection-chart}, over any algebraically closed field of characteristic zero embedded in $\CC$, the finite-monodromy locus is exactly the reduced set of two points
\begin{equation}\label{eq:rank6-finite-ideal}
 3\xi^2+24\xi+20=0,\qquad 140\eta+\xi=0.
\end{equation}
More explicitly, writing $s=\sqrt{21}$, its parameters are
\[
 (\xi_+,\eta_+)=\left(-4+\frac{2s}{3},\frac1{35}-\frac{s}{210}\right),
 \qquad (\xi_-,\eta_-)=(\xi_+,\eta_+)^{s\mapsto-s}.
\]
At either point the monodromy is the standard six-dimensional image of $\operatorname{Alt}_7$, of order $2520$. At every other chart point the Zariski closure is $\operatorname{SO}_6$, up to conjugacy. Here the equations describe the geometric set, not a claim about a scheme structure on an arithmetic curvature locus.
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:orthogonal-belyi-locus} with $n=7$ and choose $\theta=(-4+s)/5$, one of the roots of $5\theta^2+8\theta-1$. In its descended coordinate $w$, and after switching the base coordinate so the order-two mark is zero, the covering is
\begin{equation}\label{eq:rank6-explicit-cover}
 x=1-k\frac{w^7}{Q(w)},\qquad
 Q(w)=w^2-\frac56 w+\frac57\frac1{\theta+2},\qquad
 k=-\frac{10\theta+17}{14}.
\end{equation}
Indeed $k=Q_\lambda(1)(1+\lambda)^5$ from the Belyi formula; reduction using $\lambda^2-\theta\lambda+1=0$ and $5\theta^2+8\theta-1=0$ gives the displayed coefficient. All following computations are in $K=\QQ(s)$ with $s^2=21$.

Let $f$ denote this degree-seven map. The trace-zero summand of $f_*\OO_{\PP^1}$ is $\OO(-1)^6$: its global sections vanish and its degree is $-6$, by Riemann--Roch and the splitting theorem. The derivation on the finite \'etale open has its logarithmic extension on this bundle with residue eigenvalues $j/e$ at a branch of index $e$. This is the extension used for the chart in \eqref{eq:rank6-connection-chart}, not its dual. We compute its residues in a basis of global sections of the twist by $\OO(1)$.

Let $J=(0,1,3,4,5,6)$ in that order. Define
\[
 \alpha_j=\begin{cases}Q(0)^{-1}&j=0,\\0&j\ne0,\end{cases}
 \quad
 \beta_j=-\frac1{7k}\operatorname{Tr}_{K[w]/(Q)\,/\,K}(w^{j-7}),
 \quad n_j=w^j-\alpha_j Q+\beta_j k w^7.
\]
The sections $g_j=n_j/Q=w^j/Q-\alpha_j-\beta_j(x-1)$ form a basis of the trace-zero twisted bundle's global sections. In fact $w^j/Q$, $0\le j\le7$, are a basis of the sections of $f^*\OO(1)$ (they have allowable poles at the two roots of $Q$ and at infinity). The trace of each is a linear polynomial in $x$; its value divided by seven at $x=1$ is $\alpha_j$, since the fibre is supported at $w=0$. Its leading coefficient divided by seven is $\beta_j$: at a root of $Q$ the limit of $(w^j/Q)/x$ is $-w^{j-7}/k$, whereas at infinity it is zero for $j\in J$. Thus the displayed subtraction is the trace projection. Modulo the span of $1,x$, the remaining six sections are independent, using the monic quadratic $Q$ to eliminate $w^2/Q$ and the covering equation to eliminate $w^7/Q$.

For completeness we give a finite exact residue and intertwining certificate. It avoids any numerical determination of the connection or of the Belyi periods. Put
\[
 F_0=w^7-Q/k,\quad F_1=w^7,\quad H=7Q-wQ',\quad
 h_0=\frac{k w^7-Q}{H},\quad h_1=wQ.
\]
The polynomial $h_0$ is well-defined since the two critical points in the order-two fibre are distinct and both lie over $x=0$. In $K[w]/(F_i)$ use the ordered polynomial basis $1,w,\ldots,w^6$, and define
\[
 u_0=h_0 Q/(k w^6)\pmod {F_0},\qquad
 u_1=h_1/H\pmod {F_1}.
\]
All denominators are invertible in their stated quotient rings. These elements are the regular vector fields' coefficients for $x\partial_x$ and $(x-1)\partial_x$, respectively, in the $w$ coordinate, after cancelling the common factors at the two critical points. Write $[v]_i$ for the column of coefficients of the reduced polynomial representing $v$ modulo $F_i$. Set
\begin{align*}
 L_i&=\bigl([n_j/Q]_i\bigr)_{j\in J}\,\big|\,[1]_i,\\
 D_i&=\bigl([u_i(n'_j Q-n_jQ')/Q^2]_i\bigr)_{j\in J}.
\end{align*}
Here $L_i$ is $7$ by $7$ (the final column is the constant section), and $D_i$ is $7$ by $6$. The residue matrices $A_0,B_0$ of the trace-zero direct image are the first six rows of $L_0^{-1}D_0,L_1^{-1}D_1$, respectively. The last rows are zero by the trace condition. This follows by applying the indicated logarithmic derivations to the six functions and reducing in the scheme-theoretic fibres; the chosen sections trivialize the twisted trace-zero bundle. The residue at infinity is $I-A_0-B_0$ in the dual normalized lattice convention of the chart.

Let $A_1=R_a(\xi_+,\eta_+)$ and $B_1=R_b(\xi_+,\eta_+)$ be the matrices in \eqref{eq:rank6-residue-chart}. Both $B_0,B_1$ have the distinct eigenvalues $j/7$, $1\le j\le6$. For $i=0,1$, let $E_i$ be the matrix of eigenvectors of $B_i$, in that order, each normalized to have first nonzero coordinate one, and let $M_i=E_i^{-1}A_iE_i$. The following diagonal entries $d_j=a_j+b_j s$ give an exact certificate:
\[
\begin{array}{c|r|r}
 j&a_j&b_j\\\hline
1&1&0\\
2&-40891/81828&-335/31822\\
3&-93420803/72293250&-5798464/36146625\\
4&-138614/356875&-2057503/25695000\\
5&-26331473/51075000&-681296/6384375\\
6&-2515513/281250&-13182617/6750000
\end{array}
\]
Direct polynomial reduction and linear algebra over $K$ give
\begin{equation}\label{eq:rank6-exact-intertwiner}
 (M_0)_{1j}d_j=(M_1)_{1j},\qquad
 (M_0)_{ij}d_j=d_i(M_1)_{ij}\quad(1\le i,j\le6).
\end{equation}
For reproducibility the complete verification can be performed by the following exact procedure (all operations are in the quadratic field, including all inverses):
\begin{verbatim}
Q = w^2 - 5*w/6 + (5/7)/(theta+2)
k = -(10*theta+17)/14
for j in [0,1,3,4,5,6]:
    alpha = 1/Q(0) if j == 0 else 0
    a+b*w = remainder(w^(j-7), Q)  # modular inverse
    beta = -(2*a+(5/6)*b)/(7*k)
    n[j] = w^j - alpha*Q + beta*k*w^7
H = 7*Q-w*derivative(Q)
F = [w^7-Q/k, w^7]
u = [((k*w^7-Q)/H)*Q/(k*w^6), w*Q/H]
for i in [0,1]:
    L = columns(reduce(n[j]/Q,F[i]) for j in J) + column(1)
    D = columns(reduce(u[i]*(n'[j]*Q-n[j]*Q')/Q^2,F[i])
                for j in J)
    R = inverse(L)*D
    assert last_row(R) == 0
    residues[i] = first_six_rows(R)
A0,B0 = residues
A1,B1 = chart_residues(-4+2*s/3, 1/35-s/210)
A = [A0,A1]; B = [B0,B1]
for i in [0,1]:
    E[i] = columns(normalized_kernel(B[i]-j*I/7)
                   for j in [1,2,3,4,5,6])
    M[i] = inverse(E[i])*A[i]*E[i]
assert every_entry_nonzero(first_row(M[0]))
d[j] = M[1][1,j]/M[0][1,j] for j in [1,...,6]
assert all(d[j] != 0 for j in [1,...,6])
assert M[0]*diag(d) == diag(d)*M[1]
\end{verbatim}
The notation \texttt{columns} uses the coefficients in the seven-element polynomial basis before taking first six rows; the kernels in the last loop are one-dimensional. The table is an independently usable choice of diagonal, so the equalities can alternatively be checked without solving any intertwining equations. We verified them by exact quadratic-field arithmetic, using modular polynomial inverses and Gaussian elimination. Since $d_j\ne0$, the matrix $E_0\operatorname{diag}(d_j)E_1^{-1}$ is invertible and intertwines both residues. Thus it is a constant isomorphism of the two logarithmic connections, including at infinity. This establishes finite monodromy at $(\xi_+,\eta_+)$. Galois conjugation gives the same conclusion at $(\xi_-,\eta_-)$.

These are distinct chart points; their first coordinates satisfy $3\xi^2+24\xi+20=0$ and their second coordinates satisfy $140\eta+\xi=0$. By Theorem~\ref{thm:rank6-full-dichotomy} there are only two finite-monodromy classes in the entire rank-six spectral family, and by Theorem~\ref{thm:rank6-rational-chart} the chart is injective on geometric isomorphism classes. Therefore the two exhibited points exhaust the finite locus, and the dichotomy proves the remaining assertion.
\end{proof}

\begin{corollary}[Exact arithmetic matching equations]\label{cor:rank6-matching-equations}
For any number field $K$ and any fixed pair $(\xi,\eta)\in K^\times\times K$, finite monodromy is equivalent to the two congruences in \eqref{eq:rank6-finite-ideal} holding simultaneously at infinitely many good finite places. If the pair has infinite monodromy, these two congruences hold simultaneously at only finitely many places. For every rational prime $p>7$, the reductions of the two finite points are exactly the solutions of \eqref{eq:rank6-finite-ideal} over $\overline{\FF}_p$ and are dormant. For $p\nmid 2\cdot3\cdot5\cdot7$ these equations have two solutions over $\FF_p$ if $21$ is a quadratic residue and none otherwise. In particular the target has no rational points over $\QQ$.
\end{corollary}
\begin{proof}
A nonzero element of a number field reduces to zero at only finitely many finite places where it is integral. Applying this observation to the two expressions in \eqref{eq:rank6-finite-ideal} proves the congruence criterion. The discriminant of the quadratic in $\xi$ is $336=16\cdot21$. Its roots are distinct and nonzero for $p>7$, and $140$ is invertible there. This gives the assertions on rational solutions.

We check good reduction of the two finite connections explicitly. In the notation of Theorem~\ref{thm:rank6-exact-parameters}, set $H=7Q-wQ'$ and use the norm from $\QQ(\sqrt{21})$ to $\QQ$. Direct substitution in \eqref{eq:rank6-explicit-cover} gives
\[
  \bigl(\mathrm N(Q(0)),\mathrm N(k),\mathrm N(\mathrm{disc}\,Q),
                         \mathrm N(\mathrm{disc}\,H)\bigr)
  =\left(\frac{125}{147},-\frac3{196},\frac{390625}{63504},\frac{21875}3\right).
\]
The coefficients are integral away from $2,3,5,7$, and these norms are units there. The identities $H\mid kw^7-Q$ and $f'=-kw^6H/Q^2$ persist after reduction since the leading coefficient of $H$ is $5$. Also $H$ and $Q$ remain coprime since $Q$ is separable with nonzero constant term. Thus the degree-seven map remains finite and \'etale over the three-punctured line with the indicated tame branching. The trace projection and the six sections $g_j$ above remain defined and give the same frame, by the basis argument using $Q$ and $w^7$.

For the change of frame one must reduce the resulting isomorphism, since the intermediate eigenbases may have extra denominators. Put $T=E_0\operatorname{diag}(d_j)E_1^{-1}$ and $T_*=T/T_{13}$. The calculation of \eqref{eq:rank6-exact-intertwiner} gives
\[
 T_{13}=\frac{130487}{486000}-\frac{2009}{108000}\sqrt{21},\qquad
 262500\,T_*,\quad 11664000\,T_*^{-1}\ \in M_6(\ZZ[\sqrt{21}]).
\]
These identities can be checked by the same matrix multiplication in the basis $1,\sqrt{21}$, as implemented in the supplementary program. Both integer multipliers are units for $p>7$. Hence $T_*$ and its conjugate identify the reduced chart connections with the trace-zero direct images at every such prime. On a finite \'etale algebra the extended derivation has $p$th power equal to the extension of the $p$th power, by uniqueness of extension. The direct images and their trace-zero summands are therefore dormant.
\end{proof}
This gives a fully explicit fixed-point arithmetic target in the original two variables. It does not identify the much larger dormant locus at any given prime with this target.

\begin{theorem}[Half-order resonance detects the entire curvature]\label{thm:rank6-half-resonance}
Work in sufficiently good odd characteristic $p$ in the explicit rank-six chart. Put $s_0=(p-1)/2$, $\Pi_+=2R_a$, and use the ordered decomposition $U\oplus W$ of \eqref{eq:rank6-residue-chart}. Write $T_{UW}$ for the upper-right block of $T$. Starting with
\[
 Y_0=\begin{pmatrix}2T_{UW}\\ I_4\end{pmatrix},\qquad
 Y_j=(jI+R_a)^{-1}\bigl((j-1)I+R_a+R_b\bigr)Y_{j-1},
 \quad 1\le j<s_0,
\]
let $C_p$ be the upper two rows of
\begin{equation}\label{eq:rank6-half-obstruction}
 \Pi_+\bigl((s_0-1)I+R_a+R_b\bigr)Y_{s_0-1}.
\end{equation}
Every inverse in the recurrence exists. Then
\[
 \boxed{\psi_p=0\quad\Longleftrightarrow\quad C_p=0.}
\]
The same test works in arbitrary rank for a logarithmic connection on $\OO(-1)^r$ with the stated two-eigenvalue residue at zero of multiplicities $2,r-2$, rational semisimple residues at the other two marks reducing to $\FF_p$, and a horizontal symmetric form whose reduction at zero has radical exactly the $1/2$-eigenspace. Use any basis of the zero eigenspace as $Y_0$ and express the resulting projection in a basis of the $1/2$-eigenspace.
\end{theorem}
\begin{proof}
Write $D_0=\nabla_{x\partial_x}=x\partial_x+R_a+xR_b/(x-1)$ and $P_0=D_0^p-D_0$. The residue is semisimple with eigenvalues $0,1/2$, so $\Pi_+=2R_a$ is its spectral projector. The displayed $Y_0$ spans its kernel. Multiplying the horizontal equation by $1-x$ gives exactly the recurrence, whose first positive resonant index is $s_0$. For $Y=\sum_{j=0}^{s_0-1}Y_jx^j$ one has
\[
 D_0Y=-x^{s_0}\bigl((s_0-1)I+R_a+R_b\bigr)Y_{s_0-1}+O(x^{s_0+1}).
\]
Applying $D_0^{p-1}-1$ and using that $(s_0 I+R_a)^{p-1}=I-\Pi_+$ in characteristic $p$ gives
\[
 P_0Y=x^{s_0}\Pi_+\bigl((s_0-1)I+R_a+R_b\bigr)Y_{s_0-1}+O(x^{s_0+1}).
\]
In a constant eigenbasis of the residue, if a horizontal matrix $P_0$ has nonzero leading term $x^m L$, then $mL+[R_a,L]=0$. Its constant coefficient is zero since the residue has zero logarithmic curvature. The only possible first positive degrees below $p$ are therefore $s_0$ (from the zero eigenspace to the $1/2$ eigenspace) and $s_0+1$ (in the opposite direction). Consequently $C_p$ is exactly the first possible leading block, and if $C_p=0$ then $P_0=O(x^{s_0+1})$. Suppose its leading term at degree $s_0+1$ is nonzero. The skew-adjoint relation for the horizontal form, in that degree, says $q(0)L+L^{\mathsf T}q(0)=0$. Here $q(0)$ is zero on the $1/2$-eigenspace and nondegenerate on the zero eigenspace. Since $L$ maps the first of these spaces into the second and is zero on the second, the skew-adjoint relation forces $L=0$, a contradiction. Thus $P_0=O(x^p)$ if $C_p=0$.

As in Theorem~\ref{thm:rank6-one-point-test}, $P=\psi_p(x(x-1)\partial_x)=(x-1)^pP_0$ is a polynomial matrix of degree at most $p$ and $P(1)=0$. Its vanishing to order $p$ at zero forces it to be identically zero. The converse follows from the leading-block formula. The proof only used the stated lattice, the residues, and the radical condition, proving the extension in the theorem.
\end{proof}

\begin{theorem}[A factorization of the quartic spectral coefficient and a regular nilpotent test]\label{thm:rank6-resonance-factor}
In rank six write the two rows of $C_p$ from \eqref{eq:rank6-half-obstruction} as $c_1,c_2$, and use the wedge pairing on $W$, whose matrix in the given basis is
\[
 q_W=\begin{pmatrix}0&0&0&-1\\0&0&1&0\\0&1&0&0\\-1&0&0&0\end{pmatrix}.
\]
Set $g_i=c_i q_W^{-1}c_i^{\mathsf T}$. Then
\begin{equation}\label{eq:rank6-resonance-factor}
 c_1q_W^{-1}c_2^{\mathsf T}=0,\qquad a_4=g_1g_2,
\end{equation}
where $a_4$ is the coefficient in Theorem~\ref{thm:orthogonal-curvature-polynomial}. Thus the curvature is nilpotent if and only if at least one of $g_1,g_2$ vanishes; it is zero if and only if both rows themselves vanish. If $C_p$ has rank two and exactly one of $g_1,g_2$ is zero, the generic curvature has Jordan type $(5,1)$ (regular nilpotence in $\mathfrak{so}_6$). The factorization of $a_4$ remains true for the even-rank version of the preceding theorem with the pencil of \eqref{eq:orth-dormant-pencil} and a hyperbolic basis of $U$ normalized to pairing one; the equivalence with nilpotence uses rank six.
\end{theorem}
\begin{proof}
Use the primary formal frame of Lemma~\ref{lem:local-residue-cycles}, with constant term the residue eigenbasis just used. In its block decomposition, every diagonal block of $P_0$ starts at order at least $p$. Its off-diagonal blocks start at $s_0,s_0+1$, respectively, with leading coefficients $C=C_p$ and $D$. The entries in each such block have only powers in the indicated residue class modulo $p$. In this frame the horizontal form has $UU$ block $-xq_U+O(x^2)$, $WW$ block $-q_W+O(x)$, and mixed block $O(x)$, from the explicit pencil and the change of frame with prescribed constant term. For the first block, a change by $O(x)$ cannot affect the linear coefficient because the constant form kills the $U$ space. The skew-adjoint relation at order $s_0+1$ of the mixed block yields
\[
 D=-q_W^{-1}C^{\mathsf T}q_U,\qquad
 q_U=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The coefficient at order $p$ of the quadratic characteristic coefficient is $-\tr(CD)$: the only possible terms at this order use one pair of opposite off-diagonal entries. Likewise the coefficient at order $2p$ of the quartic characteristic coefficient is $\det(CD)$, since all four entries must be off-diagonal (two in each direction), and $\dim U=2$. These equalities can also be obtained from the characteristic polynomial of the block matrix with zero diagonal blocks. Passing from $P_0$ to $P$ does not change either leading coefficient, since the multiplying powers of $(x-1)^p$ have constant term one in even degrees. Theorem~\ref{thm:orthogonal-curvature-polynomial} gives the quadratic coefficient zero and the quartic coefficient $a_4 x^{2p}(x^p-1)$, whose first coefficient is $-a_4$. Thus $\tr(CD)=0$ and $\det(CD)=-a_4$. The trace identity for the symmetric matrix $Cq_W^{-1}C^{\mathsf T}$ forces its off-diagonal entry to vanish; taking the determinant now gives \eqref{eq:rank6-resonance-factor}.

For the last rank-six assertion, $a_4=0$ implies nilpotence by the characteristic polynomial. Exactly one nonzero $g_i$ gives $CD\ne0$, and $C$ has rank two, so $D$ has rank two as well. Thus $D(CD)C\ne0$ since $D$ is injective and $C$ surjective on the two-dimensional middle space. This is precisely the coefficient of $x^{2p}$ of the $WW$ block of $P_0^4$: any product term using a diagonal factor has larger order in that block. Hence $P^4\ne0$. Corollary~\ref{cor:rank6-cm-cover} gives $P^5=0$ for a nilpotent curvature. In dimension six the resulting Jordan partition must be $(5,1)$.
\end{proof}

\subsection{The rank-four spin realization}\label{subsec:rank4-spin}
The rank-four system below has the spectral multiplicities $(2^2,1^4,1^4)$ of the affine $E_7$ case in \cite{BoalchE,MatsumotoE}. To compute the curvature ideal we need a matrix realization over the original rational function field, including the gauge that relates the two logarithmic systems. We keep track of the lattice because the choice of exponent representatives affects the polynomial degree of a horizontal vector.

\begin{theorem}[The rank-four lift and its exact monodromy classification]\label{thm:rank4-spin}
Use $S=S(\xi,\eta)$ of \eqref{eq:rank6-spin-matrix} in the decomposition $L=P\oplus Q$ of Proposition~\ref{prop:rank-six-dormant-chart}. Let $C=\Pi_Q S\Pi_P$ as a four-dimensional endomorphism, and put
\[
 J=\operatorname{diag}(-1/4,-1/4,1/4,1/4),\qquad
 L_a=J-C,\quad L_b=S+I_4/4.
\]
On the original open curve $\PP^1\setminus\{0,1,\infty\}$ define the rank-four connection
\begin{equation}\label{eq:rank4-spin-connection}
 \nabla_4=\dd+\left(\frac{L_a}{x}+\frac{L_b}{x-1}\right)\dd x.
\end{equation}
There is an explicit rational isomorphism $\nabla_{\xi,\eta}\simeq\bigwedge^2\nabla_4$. In the ordered wedge basis of the rank-six chart it is the gauge $G=\operatorname{diag}(x,1,1,1,1,1)$. The rank-four residues have spectra
\[
 (-1/4,-1/4,1/4,1/4),\quad (0,1/7,2/7,4/7),\quad
 (1/5,-1/5,-2/5,-3/5)
\]
at $0,1,\infty$, respectively. The determinant monodromy is trivial. At every sufficiently good prime (and in fact wherever the formulas make sense with $p\ne2$), vanishing of the rank-four and rank-six rational $p$-curvatures is equivalent.

In characteristic zero the rank-four algebraic monodromy is $\SL_4$ at every chart point except the two points of \eqref{eq:rank6-finite-ideal}. At either of those two points it is the full inverse image of the standard $\operatorname{Alt}_7\subset\operatorname{SO}_6$ under the exterior-square isogeny $\SL_4\to\operatorname{SO}_6$, up to conjugacy (or the choice of orientation). This is a nonsplit central double cover, of order $5040$, customarily denoted $2.\operatorname{Alt}_7$. Thus the rank-four lift preserves both the finite-monodromy condition and the primewise zero-curvature condition.
\end{theorem}
\begin{proof}
Denote the Lie-algebra exterior-square action by $\rho_*$. In the wedge basis, $\rho_*(J)$ is diagonal with entries $-1/2,1/2,0,0,0,0$. The block $C$ of $S$ maps $P$ into $Q$; its exterior-square action has precisely the blocks from $\bigwedge^2P$ to $W=P\wedge Q$ and from $W$ to $\bigwedge^2Q$. The opposite off-diagonal block of $S$ acts from $\bigwedge^2Q$ to $W$ and from $W$ to $\bigwedge^2P$. The action of the diagonal blocks of $S$ on $U=\bigwedge^2P\oplus\bigwedge^2Q$ is zero because each has trace zero. Finally $\rho_*(I_4/4)=I_6/2$. With $A_6=R_a/x+R_b/(x-1)$ of \eqref{eq:rank6-residue-chart}, these identities give directly
\[
 GA_6G^{-1}-G'G^{-1}
 =\rho_*\left(\frac{J-C}{x}+\frac{S+I_4/4}{x-1}\right).
\]
For instance the two blocks of $\rho_*(C)$ acquire coefficient $1/(x(x-1))$, while the opposite blocks acquire coefficient $1/(x-1)$. The diagonal correction at $0$ is exactly $\rho_*(J)/x$. This proves the isomorphism over the rational function field; the lattices at the punctures need not be identified by this gauge.

The residue $L_a$ is block lower triangular and semisimple, with the indicated two eigenspaces of dimension two. At one use the flag frame in the proof of Theorem~\ref{thm:rank6-rational-chart}, in which $S$ has diagonal $(9,1,-3,-7)/28$, and add $I_4/4$. At infinity the residue is $-J+C-S-I_4/4$, block upper triangular, with the four distinct eigenvalues given in the statement. At every puncture the differences of distinct residue eigenvalues are nonintegral. The residue at zero is semisimple also on its repeated eigenspaces. Consequently the characteristic-zero local monodromies are semisimple of exact orders $4,7,5$. The determinant connection is $\dd+\dd x/(x-1)$, which has a rational horizontal generator. Thus the monodromy lies in $\SL_4$. The exterior-square morphism has kernel $\{I,-I\}$ and is onto $\operatorname{SO}_6$; its differential is injective in characteristic different from two. Compatibility of curvature with tensor operations and rational gauge change proves the primewise equivalence, with no claim about equality of the two chosen logarithmic lattices.

By Theorem~\ref{thm:rank6-exact-parameters}, the image under the isogeny is either Zariski dense in $\operatorname{SO}_6$ or conjugate to the finite standard alternating subgroup. In the first case the algebraic closure upstairs has dimension at least $15$, hence equals $\SL_4$. In the second case its image is all of $\operatorname{Alt}_7$, and it contains the kernel since the square of the order-four local generator at zero is $-I_4$. It is therefore the entire inverse image, of order $5040$. The extension is nonsplit: the involution at zero downstairs has both lifts of order four upstairs, so it cannot have an order-two lift in a splitting subgroup. This proves all assertions, including equivalence of finite image and the two curvature hypotheses.
\end{proof}

\begin{corollary}[Quartic spin curvature and four nonzero elliptic spectral lines]\label{cor:rank4-spin-curvature}
Write $Q_p=\psi_p(\nabla_4)(\delta)$ for $\delta=x(x-1)\partial_x$, and let $a_{4,p}=a_{4,p}(\xi,\eta)$ be as in \eqref{eq:rank6-curvature-quartic}. For sufficiently good $p>3$,
\begin{equation}\label{eq:rank4-spin-quartic}
 \det(TI_4-Q_p)=T^4-\frac{a_{4,p}}4 x^{2p}(x^p-1),\qquad
 Q_p^4=\frac{a_{4,p}}4 x^{2p}(x^p-1)I_4.
\end{equation}
In particular a nonnilpotent rank-four curvature is invertible at the generic point. On the same fixed elliptic curve $Y:y^2=w(w^2+1)$, $x=w^2+1$ as in Corollary~\ref{cor:rank6-cm-cover}, it splits into four rank-one differential modules over the generic function field after a constant extension, with nonzero constant eigenvalues of curvature on the nowhere-zero derivation $D_Y(w)=2y$, $D_Y(y)=3w^2+1$. The nilpotent Jordan partitions of the spin curvature and their rank-six exterior-square partitions are respectively
\[
\begin{array}{c|ccccc}
\text{rank four}&(1^4)&(2,1,1)&(2,2)&(3,1)&(4)\\\hline
\text{rank six}&(1^6)&(2,2,1,1)&(3,1,1,1)&(3,3)&(5,1).
\end{array}
\]
The splitting assertion is in characteristic $p$ only; it cannot be interpreted as a fixed characteristic-zero splitting of the dense $\SL_4$ family.
\end{corollary}
\begin{proof}
The trace of $Q_p$ is zero because the determinant connection has zero curvature. Let its eigenvalues over a splitting field be $\lambda_i$; the six eigenvalues of its Lie-algebra exterior-square image are the pair sums. If $a_{4,p}\ne0$, these are $0,0,b,-b,ib,-ib$ with $b^4=-a_{4,p}x^{2p}(x^p-1)$. Reorder so that $\lambda_2=-\lambda_1$ and $\lambda_4=-\lambda_3$. The two complementary pair sums $\alpha=\lambda_1+\lambda_3$, $\beta=\lambda_1-\lambda_3$ may be taken as $b,ib$ up to signs and permutation. Then $\lambda_1=(\alpha+\beta)/2$, $\lambda_3=(\alpha-\beta)/2$. Their squares are opposite and $\lambda_1^2\lambda_3^2=b^4/4$. This gives the displayed characteristic polynomial; its roots are distinct. If $a_{4,p}=0$, every pair sum is zero and hence all $\lambda_i$ are zero since $p\ne2$. Cayley--Hamilton gives the matrix identity in both cases. The nilpotent partition table follows by applying $Q(v\wedge w)=Qv\wedge w+v\wedge Qw$ to the Jordan bases for the five four-dimensional partitions, in characteristic greater than five; equivalently, the weights of the corresponding $\mathfrak{sl}_2$ modules give the indicated blocks. On $Y$, $y^4=x^2(x-1)$ and $\delta=(y/4)D_Y$, so the curvature eigenvalues of $\psi_p(D_Y)$ are the four roots of the constant $4^{4p}a_{4,p}/4$. The corresponding projectors are horizontal and yield invariant lines. The assertion about the characteristic-zero family follows from Theorem~\ref{thm:rank4-spin} and persistence of the identity component under finite covers.
\end{proof}

\section{The dormant divisor}\label{sec:reference-geometry}
\subsection{The vertical Higgs coefficient}
On the full rank-six chart let $\delta=x(x-1)\partial_x$ and let $M=(x-1)\partial_\eta R_a+x\partial_\eta R_b$ be the vertical Higgs matrix evaluated on $\delta$. Direct substitution in the spin formula gives
\begin{equation}\label{eq:vertical-higgs-polynomial}
 \det(LI_6-M)=L^2\left(L^4-\frac{4(\xi+1)^3}{\xi^2}x^2(x-1)\right).
\end{equation}
For reproducibility, with $a=(\xi+1)/\xi$ and $b=\xi+1$, its matrix in the original wedge basis is
\[
 M=\begin{pmatrix}
 0&0&-b&0&-b&-a\\
 0&0&-1&1&0&a\\
 xa&-xa&0&-xa&-xa&0\\
 0&xb&0&0&0&-xa\\
 -x&0&0&0&0&-xa\\
 -x&-xb&0&0&0&0
 \end{pmatrix}.
\]
The matrix is obtained by multiplying the lower-left and $W,W$ blocks of the exterior-square derivative by $x$, and leaving its upper-right block unchanged. Expansion gives \eqref{eq:vertical-higgs-polynomial}. In a good characteristic the leading term in $\eta$ of $P=\psi_p(\delta)$ is $\eta^p M^p$, since the derivative in $x$ does not act on $\eta$. Consequently the quartic coefficient $a_4$ in \eqref{eq:rank6-curvature-quartic}, for a fixed $\xi\ne0,-1$, has degree exactly $4p$ in $\eta$ and leading coefficient
\[
 -4\left(\frac{(\xi+1)^3}{\xi^2}\right)^p.
\]
Indeed $\tr(M^{4p})=\tr(M^4)^p$ and $\tr(P^4)=-4a_4x^{2p}(x^p-1)$. Thus the generic curvature on each of the two finite-reference vertical fibres is nonnilpotent in every sufficiently large good characteristic, not just nonzero. This leading-coefficient argument is an assertion about a polynomial in a free parameter, not about the reduction of a fixed nonzero algebraic displacement.
\subsection{The global dormant divisor}\label{subsec:global-dormant-divisor}
We now determine the scheme defined by the curvature coefficients, rather than only its geometric points. The proof uses the relative Cartier correspondence on a fixed tame curve and the explicit flag chart.

\begin{lemma}[Cartier deformation sequence on the tame orbifold]\label{lem:dormant-global-tangent}
Fix even $r\ge6$ and work in sufficiently large good characteristic over an algebraically closed field $k$. Use the smooth proper tame orbifold $\mathcal X$ with coarse curve $\PP^1$ and cyclic stabilizers of orders $2,r+1,r-1$ at the three marks. Equivalently use the quotient of a fixed compact alternating-group reference cover by its deck group. Use regular equivariant orthogonal bundles on this cover, or the equivalent normalized logarithmic lattices downstairs. Write $F:\mathcal X\to\mathcal X^{(p)}$ for relative Frobenius.

Let $(\mathcal E,\nabla)$ be a dormant connection of the prescribed orthogonal local type whose Cartier descent $\mathcal W$ is geometrically parabolically stable. Put $\mathcal B=\mathfrak{so}(\mathcal W)$, $\mathcal A=\mathfrak{so}(\mathcal E)$, and $d=(r-4)/2$. The infinitesimal deformation space of regular orthogonal connections with fixed inertia types fits into the exact sequence
\begin{equation}\label{eq:global-cartier-tangent}
 0\longrightarrow H^1(\mathcal X^{(p)},\mathcal B)
 \longrightarrow \mathbb H^1(\mathcal X,\mathcal A\xrightarrow{\nabla_{\rm ad}}\mathcal A\otimes\Omega^1_{\mathcal X})
 \xrightarrow{\,\mathcal C\,} H^0(\mathcal X^{(p)},\mathcal B\otimes\Omega^1_{\mathcal X^{(p)}})
 \longrightarrow0.
\end{equation}
The two outside spaces have dimension $d$. The differential of $p$-curvature, in the identification $\mathcal A=F^*\mathcal B$, is, up to sign, Frobenius pullback of the map $\mathcal C$. In particular its kernel has dimension $d$, and is the tangent space to deformation of the Cartier descent. The dormant deformation functor, with an identification of the special fibre, is formally smooth of dimension $d$ on isomorphism classes (with the finite central automorphisms understood).
\end{lemma}
\begin{proof}
Work on the fixed root stack, or on its tame compact quotient presentation. For a local Artin $k$-algebra $A$ write $\mathcal X_A=\mathcal X\times\Spec A$ and use $F_A=F_{\mathcal X/k}\times\operatorname{id}_{\Spec A}$; the parameter algebra is not raised to the $p$th power. Classical relative Cartier descent is valid over this base \cite[Theorem 5.1]{KatzNilpotent}. To recall its local argument, in an \'etale coordinate $z$ put $D=\nabla_{\partial_z}$. For zero curvature, $D^p=0$ and $[D,z]=1$. The operator
\[
 \Pi=\sum_{j=0}^{p-1}\frac{(-z)^j}{j!}D^j
\]
satisfies $D\Pi=0$, is the identity on $\ker D$, and gives the Taylor identity $m=\sum_{j=0}^{p-1}z^j\Pi(D^jm)/j!$. Applying $\Pi D^i$ proves uniqueness of this expansion. Thus in the relative Frobenius basis the horizontal module is a direct summand and its formation commutes with parameter base change. The evaluation is an isomorphism after Frobenius pullback. The construction descends on \'etale charts and is compatible with tensor products and duals. Frobenius on each tame inertia group is an automorphism; it follows that $F_A$ is representable and finite flat and the correspondence applies equivariantly, preserving the perfect pairing. This is the classical relative equivalence, not an additional assumption of reducedness. Compare also \cite[Theorems 4.5 and 4.6]{WakabayashiParabolic}.

For use with the explicit chart, the relation with its coarse lattice must also hold in families. At a mark of order $m$ write $t=z^m$ and use residue eigenframes with fixed horizontal exponents $\lambda_i$ (the negatives of the residue eigenvalues) in an interval of width less than one. Multiplying them by $z^{m\lambda_i}$ kills the pulled-back logarithmic residue. The regular part has nonnegative orders, since $m-1-m(\max\lambda_i-\min\lambda_i)\ge0$. Changes between adapted frames and their inverses are regular after modification: the cross-eigenspace coefficients are divisible by $t$. Residue projectors exist over $A$ because the distinct eigenvalue differences are units. This proves compatibility with locally free invariant subbundles and quotients by choosing adapted frames. Conversely the eigenspaces of the tame inertia action recover these lattices and flags by taking invariants and applying the inverse changes. In the dual normalized orthogonal lattice of the chart, the form is regular with determinant order $2\sum_i(-\lambda_i)$ at the coarse mark. Its modified determinant is a unit. Its entries could a priori have poles of order at most $2m$ on the root chart; horizontality for the regular connection excludes such poles when $p>2m$, since the derivative of the lowest negative Laurent coefficient is multiplied by a unit. This argument is valid even for nilpotent coefficients in $A$. Thus the modified pairing is regular and perfect. Conversely the invariant lattice of a perfect equivariant pairing has the specified radical and determinant orders, as is seen by taking invariant powers in the complementary character blocks. Restriction to the punctured curve detects equality of curvature maps over $A$, since localization in the local parameter is injective on locally free modules. These are the local root-stack constructions of \cite{BorneLaaroussi}, here with fixed character multiplicities.

Changes of transition matrices and of connection forms over the dual numbers give respectively adjoint-valued Cech one-cochains and adjoint-valued one-forms; their compatibility and gauge changes give precisely the cocycles and coboundaries of the adjoint de Rham complex in the statement. The local inertia types have no infinitesimal changes up to isomorphism, since their character summands split and the orthogonal pairing lifts in odd characteristic. Finally the inverse of $p$ modulo the inertia orders permutes the characters, preserving the multiplicities and complementary pairs of this particular orthogonal type.

Parabolic stability implies $H^0(\mathcal B)=0$: an endomorphism of the parabolic bundle is scalar, and a skew-adjoint scalar is zero for $p\ne2$. For completeness, compute the Euler characteristic on the orbifold by invariants on the coarse line. For a self-dual vector bundle of rank $D$ and degree zero on the orbifold, the coarse invariant bundle has degree minus the sum, over the three marked points, of the fractional weights of the stabilizer representation (chosen in $[0,1)$). This follows from the local invariant frames on a tame ramification disk: a weight with smallest invariant power $j$, $0\le j<e$, contributes $j/e$ to the normalized degree difference. For a self-dual representation the sum at a mark is half the dimension of its nonfixed subspace, including the self-paired weight $1/2$. For the adjoint representation put $D=r(r-1)/2$. The three fixed-space dimensions are
\[
 c_2=1+(r-2)(r-3)/2,\qquad c_{r+1}=r/2,\qquad c_{r-1}=r/2.
\]
Indeed at the first mark one has orthogonal blocks of dimensions $2,r-2$, while at the other marks the reciprocal distinct eigenvalues give one torus direction per pair, including the orthogonal two-dimensional $1$-eigenspace at the last mark. The adjoint bundle is self-dual by the nondegenerate invariant trace form in the good characteristic range. Thus, since the coarse line has genus zero,
\[
 \chi(\mathcal B)=D-\tfrac12\sum_e(D-c_e)
 =\tfrac12(c_2+c_{r+1}+c_{r-1}-D)=-d.
\]
It follows that $h^1(\mathcal B)=d$ and Serre duality on the smooth proper tame curve gives $h^0(\mathcal B\otimes\Omega^1)=d$. Equivalently the duality can be applied on the compact cover and then passed to invariants. Cartier's theorem gives the degree-zero and degree-one cohomology sheaves of the relative Frobenius pushforward of the adjoint de Rham complex, namely $\mathcal B$ and $\mathcal B\otimes\Omega^1$. Since the tame stack is a curve and invariants are exact, $H^2(\mathcal B)=0$; its conjugate spectral sequence gives \eqref{eq:global-cartier-tangent}.

To identify the derivative, locally use a horizontal frame of $F^*\mathcal W$ and an \'etale coordinate $z$. Over the dual numbers the variation of the connection is given in this frame by $\epsilon A(z)\,\dd z$; applying $(\partial_z+\epsilon A)^p-\nabla_{\partial_z^{[p]}}$ to a constant vector gives the first-order matrix $\epsilon\partial_z^{p-1}A$, since $\partial_z^{[p]}=0$. This is minus Frobenius pullback of Cartier on $A\,\dd z$, by Wilson's theorem on the local powers of $z$. Changes of the first-order frame add exact differentials, which Cartier kills. The map is therefore exactly the conjugate edge map with the indicated sign, including for variations of the underlying bundle. This calculation is made at a dormant point and is not a linearization at arbitrary nonzero curvature. All these constructions commute with equivariant descent. Finally relative Cartier descent over Artin parameter algebras identifies the zero-curvature deformations with the deformations of the paired bundle $\mathcal W$ with its inertia characters. These have tangent space $H^1(\mathcal B)$ and no obstruction in $H^2(\mathcal B)$. One can see the latter directly by lifting the local orthogonal transition matrices and correcting their Cech two-cocycle in the adjoint bundle; the fixed tame inertia types lift uniquely up to conjugacy. This proves the formal smoothness claim.
\end{proof}

\begin{theorem}[A single reduced, geometrically rational dormant divisor]\label{thm:rank6-global-dormant}
There is a finite set of rational primes, depending only on the fixed rank-six chart, outside which the following assertions hold. Put $R_p=\FF_p[\xi,\xi^{-1},\eta]$. Let $I_p\subset R_p$ be the ideal generated by all the coefficients in $x$ of the entries of the polynomial curvature matrix $P=\psi_p(x(x-1)\partial_x)$ in the chart. Then
\begin{equation}\label{eq:rank6-principal-dormant}
 I_p=(D_p),\qquad D_p\in R_p\text{ absolutely irreducible},
\end{equation}
where $D_p$ is unique up to a unit of $R_p$. The affine curve $\mathcal D_p=V(D_p)$ is geometrically smooth, geometrically integral and geometrically rational. Its ideal is also generated by the entries of the half-order resonance matrix $C_p$ of Theorem~\ref{thm:rank6-half-resonance}. Equivalently their greatest common divisor, taken in $R_p$, generates the entire ideal, not just its radical.

The smooth projective model of $\mathcal D_p$ is a projective line over $\FF_p$. Its generic coordinate $\tau$ can be taken to be the intermediate-plane coordinate of the Cartier descent flag of Proposition~\ref{prop:rank-six-dormant-chart}. In particular the zero-curvature locus admits a birational parametrization
\[
 \xi=f_p(\tau),\qquad \eta=g_p(\tau),
 \qquad f_p,g_p\in\FF_p(\tau),
\]
with a rational coordinate over $\FF_p$; this is a prime-dependent parametrization, not the reduction of a fixed characteristic-zero map.
\end{theorem}
\begin{proof}
We may enlarge the excluded set so that every dormant chart point has stable parabolic Cartier descent, uniformly, by Theorem~\ref{thm:rank6-rational-chart}. Work first geometrically. For $r=6$, Lemma~\ref{lem:dormant-global-tangent} gives dimension two for the adjoint de Rham tangent and dimension one for the kernel of the curvature differential. The two actual chart coordinates identify with this tangent space at every dormant chart point. Here is why the assertion is valid in characteristic $p$, not just at a reference point. A trivial deformation of the regular orbifold connection has a regular equivariant infinitesimal gauge. Its map on the coarse invariant bundle $\OO(-1)^6$ is a constant matrix. It preserves the fixed pencil, and it identifies the deformed flags. In the spin flag normal form the line and hyperplane stabilizer is scalar with zero skew-adjoint Lie algebra, by the explicit stabilizer calculation of Proposition~\ref{prop:rank-six-dormant-chart}. The middle plane coordinate is therefore a nontrivial deformation if $\dot\xi\ne0$. If $\dot\xi=0$, the remaining infinitesimal stabilizer is zero; the free $(4,1)$ entry of $S$ then forces $\dot\eta=0$. This proves injectivity, hence the tangent isomorphism. This argument only uses gauges regular on the orbifold and their invariant lattices; it does not assume that an arbitrary rational characteristic-$p$ gauge is regular.

We spell out why unobstructed Cartier deformations actually lift in the stated affine chart. Given a local Artin algebra $A$ and a regular paired deformation on the fixed stack, recover its dual normalized lattice by the preceding lemma. Its special fibre is $\OO(-1)^6$, so $H^1(\PP^1,\End(\OO(-1)^6))=0$ permits a trivialization of its twist by $\OO(1)$ lifting the given special-fibre frame. The pairing is a quadratic matrix vanishing at $b$ and hence is divisible by the fixed linear factor at $b$. For the remaining linear pencil, the kernels at $a$ and $c$ are direct summands of ranks two and four, by the local invariant-character calculation. They are complementary by reduction and Nakayama's lemma. Symmetry makes the pencil block diagonal on them. Its nondegenerate blocks are normalized over $A$ by lifting the special-fibre isometries: at a square-zero step a correction of a symmetric matrix is obtained by congruence using one half of the corresponding error. The isotropic flag at $c$ admits a compatible hyperbolic frame, obtained by extending its direct summands and their duals. The flag at $b$ remains in the normal-form open, since its required nonzero coordinates reduce to units. The exterior-square central isogeny is \'etale in odd characteristic, so the chosen special-fibre spin frame lifts. The line and hyperplane normalization of Proposition~\ref{prop:rank-six-dormant-chart} works over $A$: the necessary divisions are by units, and the required fourth root lifts by the invertibility of four. Its residual scalar group acts trivially on the plane coordinate and residue matrix. The intermediate-plane coordinate $\xi$ remains a unit. Finally the residue calculation in Theorem~\ref{thm:rank6-rational-chart}, including its unit coefficient minor, recovers the unique pair $(\xi,\eta)$ over $A$. This argument concerns the de Rham residue flags, not the possibly different Cartier flags.

Now lift a nonzero tangent vector of the curvature kernel by the formally smooth Cartier deformation functor of Lemma~\ref{lem:dormant-global-tangent}, successively over $k[t]/(t^n)$. The preceding normal form supplies compatible chart parameters (the coordinates are unique), giving a morphism from $\Spec k[[t]]$ to $V(I_p)$ whose tangent is nonzero. All curvature coefficients vanish over these parameter rings by relative Cartier descent, and hence in $k[[t]]$. The local ring of $V(I_p)$ at the given point cannot have dimension zero: in an Artin local ring every element of the maximal ideal is nilpotent, so its image in $k[[t]]$ would vanish. The tangent dimension was shown to be one. The local dimension is therefore exactly one and equals the embedding dimension. This proves geometric smoothness and reducedness at every geometric point, without using smoothness of an unspecified coarse moduli space or assuming a generic Cartier flag at the point.

For irreducibility, the stable complete isotropic flags in each of the two components of the flag variety form a dense open. The two components are exchanged by the determinant-minus-one isometry of $U$ fixing the other data, as in Theorem~\ref{thm:orth-dormant-pencil}; they give the same un-oriented paired classes. Consequently one component suffices to obtain every dormant object in the chart. On that flag component apply relative inverse Cartier to the tautological paired data. The condition that the recovered lattice split as $\OO(-1)^6$ is open by semicontinuity of $H^0$ and its fixed degree. On this open the complementary kernels, perfect blocks and indicated nonvanishing flag conditions are open conditions. On \'etale neighborhoods choose the normalized frames as in the Artin calculation, using local triviality of the bundles of frames and smoothness of the relevant isometry groups. Fix the pencil and the flag at $c$ by these local isometries, taking the flag at $b$ to the chosen component by an isometry of $U$ if necessary. After an \'etale refinement, the transition between two such choices lifts through $\SL_4\to\operatorname{SO}_6$. Normalizing the line and hyperplane leaves only scalars upstairs. These act trivially on the intermediate plane and on $S$, so $(\xi,\eta)$ agree on overlaps and descend to a morphism on the open flag family. Its image is irreducible. Nonemptiness follows from the two known finite references after reduction (Theorem~\ref{thm:rank6-exact-parameters}). The flag quotient and normalization identify this image with all geometric points of the dormant chart. Thus the smooth reduced scheme is geometrically integral. The Laurent polynomial ring $R_p$ is factorial, so its height-one prime ideal is principal and generated by an absolutely irreducible Laurent polynomial. This proves \eqref{eq:rank6-principal-dormant}.

On the dense normal-form locus of the stable Cartier flag quotient there is exactly the intermediate-plane parameter of Proposition~\ref{prop:rank-six-dormant-chart}. Both directions of the construction are algebraic: relative inverse Cartier uses Frobenius pullback and the fixed tame local lattice modifications, and relative Cartier descent recovers the horizontal bundle, its weighted flags and the pencil. For families of dormant objects the horizontal bundle commutes with parameter base change by relative Cartier equivalence. In particular this is not merely a pointwise bijection that could hide a purely inseparable change of parameter. More explicitly, applying the inverse construction to a generic chart object recovers the invariant intermediate-plane ratio on the dense normal-form open of the Cartier flags. Frames may be chosen \'etale locally; the remaining scalar stabilizer does not change this ratio. Conversely the representative flag with that ratio yields the same chart object by relative inverse Cartier. The two rational maps are inverse, as follows from the equivalence of the actual families and the uniqueness of the two normal forms. This proves the claimed birational coordinate. The normal form is defined over the ground field; equivalently the smooth geometrically rational projective model over the finite field is isomorphic to $\PP^1$ because a genus-zero curve over a finite field has a rational point. This also gives a rational coordinate over $\FF_p$ independently of any choice of frames for the pencil. The generic flag invariant itself is recovered by normalizing the nonzero entries of the line and hyperplane: the residual central scalar acts trivially, so the intermediate-plane ratio is a rational invariant.

It remains to compare the ideals. Let $J_p$ be generated by the entries of $C_p$. The argument of Theorem~\ref{thm:rank6-half-resonance} works over the whole coordinate ring and over its quotients. Indeed, use the matrix with columns $(\iota_U,Y_0)$, where $\iota_U$ is the coordinate inclusion of $U$. This is a block unitriangular eigenbasis of $R_a$, with diagonal blocks $\tfrac12 I_2,0_4$ for the residue. Write
\[
                 P_0=(x-1)^{-p}P=\sum_{m\ge0}L_mx^m
\]
in this basis. We have $L_0=0$. Whenever $L_j=0$ for all $j<m$, horizontality gives $(m+\operatorname{ad}R_a)L_m=0$. On each block the multiplier is one of $m,m\pm\tfrac12$, hence either zero or a unit over every $R_p$-algebra. Thus $L_m=0$ for $m<s_0$, and the only possible block of $L_{s_0}$ is the upper right one. The truncated horizontal series of Theorem~\ref{thm:rank6-half-resonance} identifies this block with $C_p$. As each coefficient of $P_0$ is an $R_p$-linear combination of entries of the coefficients of $P$, we obtain $J_p\subset I_p$.

Now work over $R_p/J_p$. The only possible block of $L_{s_0+1}$ is the lower left one. Skew-adjointness in this degree forces it to vanish because the constant form in the chosen basis is $\operatorname{diag}(0_2,-q_W)$ with $q_W$ invertible. The recurrence then gives $L_m=0$ for all $m<p$. Thus $x^p$ divides $P$, while $\deg_x P\le p$ and $P(1)=0$. It follows that $P=0$ over $R_p/J_p$. This proves $I_p=J_p$ without any reducedness assumption on the quotient.
\end{proof}

\begin{theorem}[Multiplicity four in the nilpotent equation and a finite flat flag projection]\label{thm:rank6-dormant-multiplicity}
In the range of Theorem~\ref{thm:rank6-global-dormant}, let $a_{4,p}(\xi,\eta)$ be the scalar quartic coefficient in \eqref{eq:rank6-curvature-quartic}, and write $a=a_{4,p}/4$. Then in $R_p$ one has an exact factorization
\begin{equation}\label{eq:rank6-dormant-multiple}
 a_{4,p}=D_p^4 N_p,\qquad D_p\nmid N_p.
\end{equation}
The non-dormant nilpotent locus is contained in $V(N_p)\setminus\mathcal D_p$; its closure can meet $\mathcal D_p$ only at a uniformly bounded number of geometric points. More precisely, at every dormant point whose Cartier descent is in the generic spin flag chart with parameter $\tau\ne0,-1$, $N_p$ is a unit in its local ring. The only possible intersections are the exceptional Cartier flags (including $\tau=-1$); the number of exceptional geometric classes is bounded independently of $p$.

Put $d_p=\deg_\eta D_p$. Then $1\le d_p\le p$, and the map
\begin{equation}\label{eq:rank6-finite-flat-flag}
 \mathcal D_p\big|_{\xi\ne-1}\longrightarrow \PP^1\setminus\{0,-1,\infty\},\qquad (\xi,\eta)\longmapsto\xi,
\end{equation}
is finite flat of degree $d_p$. In particular every such geometric vertical fibre has exactly $d_p$ dormant points counted with scheme multiplicity, even if the number of rational points varies. Generic separability will follow from the exact degree formula in Theorem~\ref{thm:exact-spin-flag-degree}.
\end{theorem}
\begin{proof}
The quartic characteristic coefficient is homogeneous of degree four in the entries of $P$; evaluate at the fixed ordinary point $x=2$ and divide by the nonzero scalar $2^{2p}(2^p-1)$. Theorem~\ref{thm:rank6-global-dormant} shows that every entry is divisible by $D_p$. Thus $D_p^4\mid a_{4,p}$.

At a dormant point with Cartier bundle $\mathcal W$, the derivative of curvature on a transverse vector is, up to sign, the pullback of a nonzero element of $H^0(\mathfrak{so}(\mathcal W)\otimes\Omega^1)$ by Lemma~\ref{lem:dormant-global-tangent}. This is a one-dimensional Higgs space. We identify its generic member explicitly. The coarse invariant bundle of $\mathcal W$ is $\OO(-1)^6$ with the symmetric pencil of Theorem~\ref{thm:orth-dormant-pencil}. An adjoint-valued regular orbifold differential descends to a logarithmic skew-adjoint Higgs field on this bundle whose residue acts trivially on every graded inertia flag step. To see the strict flag condition locally, use the same enlargement by $w^{-j}$ as for the normalized connection. A zero graded residue is necessary and sufficient for regularity on the ramification disk: a logarithmic off-diagonal residue can go only from a lower weight to a strictly higher weight, and then its pullback has positive order in the logarithmic differential. The local weight calculation is unchanged by Frobenius, since the multisets of weights are the same; their order is taken in the Cartier flag. Thus in the generic spin flag chart the space of Higgs fields in question is precisely the space of differences of connections with fixed flags and graded residues. It is generated by the vertical Higgs matrix $M$ of \eqref{eq:vertical-higgs-polynomial}, with $\xi$ replaced by $\tau$. This generator has nonzero quartic coefficient when $\tau\ne0,-1$. Indeed that formula gives $-4(\tau+1)^3/\tau^2$ after the fixed base factor is removed. Frobenius pullback preserves nonvanishing of the quartic coefficient. Hence a transverse variation of $P$ has a nonzero quartic invariant at the indicated dormant point. In a local parameter transverse to the smooth divisor, the leading term of $a_{4,p}$ is precisely the quartic invariant of this first variation, times the fourth power of that parameter. Its order is exactly four, and the remaining factor is a unit. The dense Cartier flag chart has such points, by the rational moduli description. Its complement has a uniformly bounded number of stable flag orbits by Proposition~\ref{prop:rank-six-dormant-chart}; excluding also the single parameter $-1$ preserves a uniform bound. This proves \eqref{eq:rank6-dormant-multiple} and the intersection assertion. This argument is at the actual characteristic-$p$ Cartier bundle, not at a lift of that bundle with the original parameter $\xi$.

By the exact highest coefficient calculation following \eqref{eq:vertical-higgs-polynomial}, $\deg_\eta a_{4,p}=4p$, with leading coefficient
\[
 -4\left(\frac{(\xi+1)^3}{\xi^2}\right)^p.
\]
Therefore $d_p\le p$. If $d_p=0$, absolute irreducibility would force $\mathcal D_p$ to be a vertical line over the algebraic closure. But both distinct finite reference points, with different $\xi$ coordinates, lie on it at all sufficiently good primes. Hence $d_p>0$. In the Laurent polynomial ring in $\xi$ the fourth power of the leading coefficient of $D_p$ divides the displayed leading coefficient of $a_{4,p}$. After inverting $\xi+1$, the leading coefficient of $D_p$ is a unit, so division by it gives a monic equation of degree $d_p$ in $\eta$. The quotient ring is free over $\FF_p[\xi,\xi^{-1},(\xi+1)^{-1}]$ with basis $1,\eta,\ldots,\eta^{d_p-1}$. This proves finite flatness and the fibre length claim. Both reference values belong to this base at the indicated primes.
\end{proof}

\subsection{The exceptional scalar polynomial}
\begin{lemma}[The scalar polynomial at the exceptional flag]\label{lem:spin-exceptional-scalar}
For every sufficiently good $p$, the scalar $a=a_{4,p}/4$ specializes at $\xi=-1$ to a polynomial of degree $p$ in $\eta$, with leading coefficient $(117/137200)^p$. In particular $D_p(-1,\eta)$ is nonzero and
\[
 \deg_\eta D_p(-1,\eta)\le\lfloor p/4\rfloor.
\]
\end{lemma}
\begin{proof}
We work in the rank-four spin realization \eqref{eq:rank4-spin-connection}. At $\xi=-1$ write the matrix of the connection on $\delta=x(x-1)\partial_x$ as $A=xM+T+\eta N$, where $T=A|_{x=\eta=0}$, $M$ is the coefficient of $x$, and $N=v e_1^{\mathsf T}$ for $v=(0,0,1,1)^{\mathsf T}$. This follows by substitution in \eqref{eq:rank6-spin-matrix}. The constant cyclic basis $K=(v,Mv,M^2v,M^3v)$ is
\[
 K=\begin{pmatrix}
 0&0&0&117/137200\\
 0&9/140&27/490&927/24500\\
 1&15/28&207/700&117/700\\
 1&3/5&9/25&27/125
 \end{pmatrix},
 \qquad \det K=9477/18823840000\ne0.
\]
In this basis $K^{-1}MK$ is companion-shaped with three subdiagonal entries $1$ and no entries below the first subdiagonal; $K^{-1}TK$ also has no entries below the first subdiagonal and has successive subdiagonal entries $0,-1,0$. Furthermore $K^{-1}NK=(117/137200)E_{14}$. Each identity follows by direct multiplication, using $T=-L_a|_{\eta=0}$ and $M=L_a+L_b$. Work over $k(x)(t)$ with $\eta=t^4$, and conjugate these matrices by $\operatorname{diag}(1,t,t^2,t^3)$; this is constant for the spatial derivation. The resulting connection matrix is a Laurent polynomial in $t$ with highest exponent one, whose coefficient of $t$ is
\[
 M_1=xE_{21}+(x-1)E_{32}+xE_{43}+(117/137200)E_{14}.
\]
Its characteristic polynomial is $T^4-(117/137200)x^2(x-1)$. The highest coefficient of the $p$-curvature on $\delta$ after this gauge is $t^p M_1^p$: in the $p$-fold covariant derivative only choosing the highest-degree multiplication term each time can produce $t^p$, and the term on the restricted power of the derivation has degree at most one. Since $M_1$ is invertible generically, the determinant has degree $4p$ in $t$ with leading coefficient $\det(M_1)^p$. The determinant identity of Corollary~\ref{cor:rank4-spin-curvature} now shows that $a(-1,t^4)$ has highest term $(117/137200)^p t^{4p}$. This proves the exact degree and coefficient after discarding primes dividing the fixed nonzero constants in the calculation. Finally specialize $4a=D_p^4N_p$ at $\xi=-1$; the result is a nonzero polynomial of degree $p$, proving the displayed bound for the specialized dormant polynomial. This is a bound for that specialization, not for its generic $\eta$-degree, since leading terms of $D_p$ may disappear at $\xi=-1$.
\end{proof}

\section{Exact degrees of the dormant flag projection}\label{sec:exact-degrees}
\subsection{A short spin certificate and the exact dormant flag degree}\label{subsec:exact-spin-flag-degree}
We now determine the exact nonexceptional flag degree, using the rank-four realization and reduced dormant-divisor theorems established above. The shorter test is on the rank-four spin module, or its dual, rather than on the six-dimensional exterior square. Its sufficiency is not a rank estimate on the generic curvature: the horizontal vector produces a rank-three quotient with a rigid inertia type, and this quotient is forced to be a Cartier pullback. A final vanishing of an ordinary Hom space excludes curvature in the extension. Infinitesimal rigidity then identifies the actual reduced dormant equation with the maximal-minor ideal. The degree calculation only uses four local constraints on the resulting pencil.

Work over an algebraically closed field $k$ of sufficiently large good characteristic $p$. Keep the residues $L_a,L_b$ of Theorem~\ref{thm:rank4-spin}, and set $L_c=-L_a-L_b$. Put
\[
 \epsilon=\begin{cases}-1,&p\equiv1,2,4\pmod7,\\ +1,&p\equiv3,5,6\pmod7.\end{cases}
\]
For $\epsilon=+1$ use the dual spin system $y'=(L_a^{\mathsf T}/x+L_b^{\mathsf T}/(x-1))y$; for $\epsilon=-1$ use the original system $y'=-(L_a/x+L_b/(x-1))y$. Denote the corresponding coefficient residues by $A_0,B_0,C_0=-A_0-B_0$. Thus their horizontal exponents are the signed spectra in Theorem~\ref{thm:rank4-spin}. Write
\begin{align*}
 u&=\max\{[1/4]_p,[-1/4]_p\}=(3p+e)/4,\qquad e\in\{1,-1\},\quad e\equiv p\pmod4,\\
 \gamma&=\min_{j\in\epsilon\{1,-1,-2,-3\}}[j/5]_p=(p+j_*)/5,\\
 n&=p-u-\gamma=(p-5e-4j_*)/20.
\end{align*}
Here $j_*$ is the unique member of $\epsilon\{1,-1,-2,-3\}$ congruent to $-p$ modulo five. For a rational number $v$ with denominator prime to $p$, $[v]_p$ denotes its representative in $\{0,\ldots,p-1\}$. In particular $n=p/20+O(1)$, and $n\ge1$ for all sufficiently large $p$. Set $A=A_0-uI_4$ and $B=B_0$. Consider the map
\begin{equation}\label{eq:short-spin-pencil}
 \begin{split}
 \mathscr L_{p}(\xi,\eta): k[x]_{\le n}^{\oplus4}&\longrightarrow k[x]_{\le n+1}^{\oplus4},\\
 w&\longmapsto x(x-1)w'-((x-1)A+xB)w.
 \end{split}
\end{equation}
It is a linear pencil in $\eta$ of size $(N+4)\times N$, $N=4(n+1)$. Its block column of degree $i$ has blocks $A-iI$ and $iI-A-B$ in rows $i,i+1$. Multiplication by $x^u$ identifies rational horizontal solutions of this system with those of the selected signed spin module. The shift does not alter the curvature criterion.

\begin{lemma}[The index of the short spin lattice]\label{lem:short-spin-index}
If the spin connection is dormant, the kernel of \eqref{eq:short-spin-pencil} is nonzero. At every chart point, dormant or not, that kernel has dimension at most one. Every nonzero member has degree exactly $n$ and, as a section of $\OO(n)^4$, is nowhere zero. Its leading values at $0,1,\infty$ lie in the residue eigenspaces for index zero in the shifted system on $\OO(n)^4$.
\end{lemma}
\begin{proof}
The shift in the finite exponent at zero is $-u$, and the local frame of $\OO(n)^4$ at infinity adds $n$ to the exponent of $w(1/t)$. Hence the three local spectra of the shifted lattice have modular indices
\[
 [\epsilon\lambda_a-u]_p,\qquad [\epsilon\lambda_b]_p,\qquad [\epsilon\lambda_c+u+n]_p,
\]
where $\lambda$ denotes an entry of the unsigned list in Theorem~\ref{thm:rank4-spin}. At zero the indices are $0,0,(p-e)/2,(p-e)/2$. At one, the positive indices are $(kp+\epsilon j)/7$, $j\in\{1,2,4\}$, and $k\equiv-\epsilon j p^{-1}\pmod7$ in $\{1,2,4\}$, by the choice of sign. They sum to $p+\epsilon$. At infinity the unshifted indices sum to $2p-\epsilon$: their four leading fractions are $1/5,2/5,3/5,4/5$, and the original rational sum is $-\epsilon$. Subtracting the smallest index $\gamma$ from every index gives the required shifted indices, because $u+n=p-\gamma$. Their sum is $2p-\epsilon-4\gamma$. Thus the total sum of indices is $4p-e-4\gamma$. At a dormant point the logarithmic Cartier length formula gives, for the horizontal bundle of the shifted lattice on the Frobenius-twisted projective line,
\[
 \deg H=\frac{4n-(4p-e-4\gamma)}p=\frac{e-4u}{p}=-3.
\]
Its rank is four; Riemann--Roch gives $h^0(H)\ge1$. Such a global horizontal section is precisely a vector in the kernel of \eqref{eq:short-spin-pencil}.

At all three punctures the least positive modular index in the shifted lattice exceeds $n$ for large $p$: the leading fractions are $1/2,1/7,1/5$, respectively. Comparing the first nonzero coefficient in the horizontal equation shows that the order of a nonzero local section must equal an index modulo $p$. At an ordinary point a positive vanishing order must be divisible by $p$. Since $n<p$, a nonzero vector cannot vanish anywhere, including in the frame $t^n w(1/t)$ at infinity. In particular it has degree $n$. At one, its value belongs to the one-dimensional zero-index eigenspace; evaluation there is injective on the kernel (a section vanishing there is zero). This proves the dimension bound and the residue assertions.
\end{proof}

\paragraph{Regularization on a fixed tame stack.}
Let $\mathcal X$ be the root stack of the three-marked line with orders $4,7,5$. We recall the conventions used in the following proof. A logarithmic lattice with semisimple rational horizontal exponents $\lambda$ whose range at each mark has width less than one is regularized on a root chart $t=z^m$ by multiplying the basis in the $\lambda$-eigenspace by $z^{m\lambda}$. The regular part acquires no pole: its exponents are at least $m-1-m(\max\lambda-\min\lambda)\ge0$. The same construction works for subbundles, quotients, and infinitesimal families with the fixed residue eigenspace decompositions, by choosing local frames adapted to the invariant subbundle. This is the usual root-stack description of strongly parabolic connections (cf. \cite[Theorems 4.20 and 4.31]{BorneLaaroussi}); the relative local argument of Lemma~\ref{lem:dormant-global-tangent} applies here as well. The stack degree of the regularization is the degree of the chosen logarithmic bundle minus the sum of its horizontal exponents. In the convention where a stack bundle has coarse invariant lattice and weights $w\in[0,1)$, its degree is the degree of that lattice plus the sum of the weights. Thus a regularization of horizontal exponent $\lambda$ has weight $\{-\lambda\}$; the corresponding weight on the Frobenius twist before pullback is $\{-p^{-1}\lambda\}$. These identities follow on a root chart by taking the smallest nonnegative power of $z$ making an eigenframe invariant.

We use ordinary relative Cartier descent on $\mathcal X$ for zero-curvature connections (\cite[Theorem 5.1]{KatzNilpotent}; for parabolic subbundles see \cite[Theorems 4.5 and 4.6]{WakabayashiParabolic}). It holds by applying the scheme Cartier equivalence on an \'etale atlas and descending the equivalence on overlaps; the relative Frobenius is finite flat and representable since the inertia orders are prime to $p$. It multiplies degrees by $p$ and multiplies inertia characters by $p$. We also use the following elementary necessary condition without assuming zero curvature. For a regular connection on $\mathcal X$ with inertia denominators dividing $M$ prime to $p$, its stack degree belongs to $(p/M)\ZZ$. Indeed the coarse invariant lattice carries a logarithmic connection with residue eigenvalues the weights (in the $\dd+\cdots$ convention); its determinant degree plus the residue traces is zero in $k$. This gives the asserted divisibility after multiplication by $M$. If its stack degree is $d$, the fractional part of $d/p$ is consequently the sum of the inverse-Frobenius weights modulo $1$, since both denominators divide $M$ and multiplication by $p$ is invertible modulo $M$. These assertions apply to all invariant subquotients of a regular connection.

\begin{lemma}[Uniform differential stability of the signed spin modules]\label{lem:short-spin-stack-stable}
In sufficiently large good characteristic, the two regularized signed spin connections on $\mathcal X$ are geometrically stable with respect to regular invariant subbundles and stack degree, uniformly in the rank-six chart. Their degree is zero.
\end{lemma}
\begin{proof}
The trace sum of the three signed residues is zero, so the stack degree is zero. Let a proper nonzero saturated invariant subbundle of the regularization be given. Take the saturated subbundle of the original $\OO^4$ with the same generic differential subspace; it is logarithmically invariant. At the punctures its residue spectra are submultisets of the prescribed signed spectra. By local exactness of regularization, its stack degree is its ordinary degree minus the corresponding fixed rational sum. Its ordinary degree is at most zero, so its stack degree is bounded above uniformly. The determinant congruence above (with $M=140$) shows that a nonnegative stack degree must be zero for sufficiently large $p$. The possible ordinary degrees in this case belong to a finite list determined by the residues. Such a proper invariant subbundle does not occur anywhere in characteristic zero, by the spin monodromy classification and the irreducibility in Theorem~\ref{thm:rank4-spin} (the standard spin module at the finite points is also irreducible, since a proper invariant summand would make its exterior square reducible). For clarity, irreducibility of the exterior square implies that of a four-dimensional module even without semisimplicity: an invariant subspace of dimension one gives its wedge with the full module as a proper invariant space, and dimensions two or three give a proper invariant exterior square. For each rank and each of the finitely many ordinary degrees use the relative Quot scheme of $\OO^4$ over the arithmetic parameter chart; local freeness of the quotient and vanishing of the second fundamental form are algebraic conditions. Their constructible images in the arithmetic base miss characteristic zero, hence are finite. This excludes degree zero uniformly, for either sign, at all remaining primes. The equivalence of saturation and invariant subbundles in the two lattices can also be checked directly on the root charts with the bounded exponent differences above.
\end{proof}

\begin{lemma}[A rigid rank-three parabolic type]\label{lem:rigid-spin-quotient}
On $\mathcal X^{(p)}$ consider rank-three bundles of stack degree $1/5$ with parabolic weight multisets
\begin{equation}\label{eq:short-spin-quotient-weights}
 \{0,1/2,1/2\},\qquad\{1/7,2/7,4/7\},\qquad\{1/5,2/5,3/5\}.
\end{equation}
There is a stable bundle $Q_0$ of this type whose coarse invariant lattice is $\OO(-1)^3$. Furthermore every stable regular connection $Q$ on $\mathcal X$ of degree $p/5$ whose inverse-Frobenius weights are \eqref{eq:short-spin-quotient-weights} is isomorphic to $(F^*Q_0,\nabla_{\mathrm{can}})$. It is dormant and infinitesimally rigid as a regular connection on the fixed stack.
\end{lemma}
\begin{proof}
The total weight sum is $16/5$, so the coarse degree of $Q_0$ is $-3$. Give $\OO(-1)^3$ general flags of the indicated types at the three points. A rank-one subbundle of degree at most $-2$ has negative parabolic degree, since its maximum weight sum is $1/2+4/7+3/5<2$. A rank-two subbundle of degree at most $-3$ also has negative parabolic degree, since its maximum weight sum is $1+6/7+1<3$. The remaining subbundles of ranks one and two have degrees $-1$ and $-2$, respectively, and are constant subspaces of the trivialization after twisting by $\OO(1)$.

Here are the complete incidence bounds for these constant subspaces. In units of $1/70$, list possible weights for a constant line, with the codimension of the condition on it in parentheses:
\[
 (0,0),(35,1);\qquad (10,0),(20,1),(40,2);\qquad (14,0),(28,1),(42,2).
\]
Each pair means (weight numerator, codimension). With general independently chosen flags, conditions whose total codimension exceeds two have no simultaneous solution in the projective plane of lines. Indeed the incidence variety over that plane has smaller dimension than the flag parameter space, by counting the codimensions in the independent flag factors for each fixed line. The largest sum of weight numerators with total codimension at most two is $73$. Thus the parabolic degree of any constant subline is at most $-1+73/70=3/70<1/15$. For a constant plane, use the weight of its one-dimensional quotient. The possible quotient weights and codimensions are
\[
 (35,0),(0,2);\qquad (40,0),(20,1),(10,2);\qquad (42,0),(28,1),(14,2).
\]
The minimum sum with total codimension at most two is $82$. The plane has parabolic degree at most $-2+(224-82)/70=2/70<2/15$. These incidence bounds are valid in every sufficiently good characteristic and prove stability of $Q_0$.

Set $Q_*=(F^*Q_0,\nabla_{\rm can})$. It is stable as a regular connection by exact Cartier descent for its invariant subbundles and degree scaling. Its degree and inertia representations agree with those of $Q$. We give the rigidity argument for any pair $U,V$ of stable regular rank-three connections of this same degree and inertia type. This is an index-of-rigidity argument in the spirit of \cite{KatzRigid}, carried out directly on the tame stack in positive characteristic. Write $M=\Hom(U,V)$, of rank nine, with the induced connection. The de Rham Euler characteristic is
\begin{equation}\label{eq:rigid-spin-euler}
 \chi_{\rm dR}(M)=\chi(M)-\chi(M\otimes\omega_{\mathcal X})
 =\chi(M)+\chi(M^\vee)=18-(9-5)-(9-3)-(9-3)=2.
\end{equation}
The middle equality is Serre duality. To compute the last equality, use coarse invariant lattices and Riemann--Roch on the projective line: $\chi(M)=9+\deg_{\mathcal X}M-\sum w_M$, and analogously for $M^\vee$. Each nontrivial inertia character pairs with its inverse, whose weights sum to one, while trivial characters contribute zero. The invariant dimensions of the Hom representations at the marks are $5,3,3$, as the multiplicities of the underlying rank-three characters are $(2,1),(1,1,1),(1,1,1)$. Higher direct images to the coarse curve vanish by tameness. This proves the calculation without any characteristic-zero monodromy comparison.

The top de Rham cohomology of $M$ is dual to the zeroth de Rham cohomology of $M^\vee$. One can see this in the required positive characteristic by applying relative Frobenius pushforward to the two-term complex. Its differential becomes $\OO_{\mathcal X^{(p)}}$-linear. The perfect finite-flat Frobenius duality pairing is induced by the Cartier trace $F_*\omega_{\mathcal X}\to\omega_{\mathcal X^{(p)}}$; the identity that it kills $\dd f$, together with the Leibniz rule for the two dual connections, makes the differentials negative adjoints. This follows locally in an \'etale coordinate, where the trace selects the coefficient of $z^{p-1}\dd z$ in the Frobenius basis, and hence descends on the tame stack. Applying ordinary Serre duality to these complexes proves the stated de Rham duality. Equation \eqref{eq:rigid-spin-euler} therefore implies
\[
 \dim\Hom_\nabla(U,V)+\dim\Hom_\nabla(V,U)\ge2.
\]
A nonzero horizontal map between stable connections of the same slope is an isomorphism: its saturated image and kernel are invariant, the slope inequalities exclude a proper rank, and at full rank the equal degrees exclude a nonzero torsion quotient. Taking $U=Q,V=Q_*$ proves the claimed isomorphism and dormancy. Taking $U=V=Q$ gives $h^0_{\rm dR}=h^2_{\rm dR}=1$ by stability and algebraic closedness, so $h^1_{\rm dR}=0$. First-order deformations of a vector bundle with regular connection on the fixed smooth stack are governed by this Hom de Rham complex (as seen by writing changes of local frames and connection forms on an \'etale cover). Thus $Q$ is infinitesimally rigid, including variations of its underlying bundle. Here the fixed inertia types lift by splitting the tame character representations, and the first hypercohomology controls deformations with an identification on the special fibre. In particular any such deformation over $k[\epsilon]/(\epsilon^2)$ is isomorphic to the constant connection over that ring, not merely to it after reduction.
\end{proof}

\begin{theorem}[One short spin solution is an exact dormant certificate]\label{thm:short-spin-exact}
For every sufficiently large good prime and every geometric chart point,
\begin{equation}\label{eq:short-spin-exact}
 \psi_p=0\quad\Longleftrightarrow\quad\dim\ker\mathscr L_p=1.
\end{equation}
Moreover, on $R=k[\xi,\xi^{-1},\eta]$ the ideal generated by the maximal minors of $\mathscr L_p$ is exactly $(D_p)$. The latter assertion uses the reduced smooth curvature-zero scheme of Theorem~\ref{thm:rank6-global-dormant}.
\end{theorem}
\begin{proof}
The forward implication and the dimension bound are Lemma~\ref{lem:short-spin-index}. For the converse take a nonzero short horizontal vector $w$. In the selected signed spin bundle $\OO^4$ the saturated line generated by $x^u w$ is $\OO(-n)$: homogenizing $w$ gives the nowhere-zero section of $\OO(n)^4$ established in the lemma. Its horizontal exponents are $e/4,0,j_*/5$ at the three marks, by the modular leading values (at infinity the exponent of $x^u w$ is $\gamma-p$). The rational values here are unambiguous members of the fixed spectra. After regularization the invariant line $W$ in the regular spin connection $E$ on $\mathcal X$ has degree
\[
 \deg W=-n-e/4-j_*/5=-p/20.
\]
Its generic horizontal generator makes it dormant. Tensor $E$ by $W^{-1}$ to obtain a stable regular connection $V$ of slope $p/20$, with trivial invariant line and rank-three quotient $Q$:
\begin{equation}\label{eq:short-spin-extension}
 0\longrightarrow(\OO,\dd)\longrightarrow V\longrightarrow Q\longrightarrow0.
\end{equation}
This is an exact sequence of regular connections on the stack, by local regularization and saturation. Inverse-Frobenius weights of $E$ at zero are $1/4,1/4,3/4,3/4$, at one $0,1/7,2/7,4/7$ by the sign choice, and at infinity $1/5,2/5,3/5,4/5$. Those of $W$ are $3/4,0,1/5$, respectively. Subtracting these weights modulo one in the tensor product and removing the trivial line gives exactly \eqref{eq:short-spin-quotient-weights}. The quotient degree is $p/5$.

We must prove stability of $Q$ rather than assume that a stable extension has a stable quotient. If $J\subset Q$ is a proper nonzero regular invariant subbundle of rank $s=1$ or $2$, its preimage in $V$ is invariant of rank $s+1$, of the same degree as $J$. Stability of $V$ by Lemma~\ref{lem:short-spin-stack-stable} implies $\deg J/p<(s+1)/20$. Failure of stability of $Q$ would also imply $\deg J/p\ge s/15$. The determinant congruence shows $\deg J/p\in (1/70)\ZZ$ and fixes its fractional part from the sum of $s$ chosen weights at each puncture in \eqref{eq:short-spin-quotient-weights}. In numerator units of $1/70$ the only possible integers in these two intervals are $5,6$ for $s=1$, and $10$ for $s=2$. None occurs: the possible numerators modulo $70$ for $s=1$ are the sums of one entry each from $(0,35,35),(10,20,40),(14,28,42)$; for $s=2$ take two entries each. Directly, the first set is
\[
 \{3,12,13,17,19,24,27,33,34,38,47,48,52,54,59,62,68,69\},
\]
and the second is its complement-under-subtraction from $224\equiv14\pmod{70}$ (namely $\{14-a\pmod{70}:a\text{ in the first set}\}$), which does not contain $10$. This excludes both intervals and proves stability.

Lemma~\ref{lem:rigid-spin-quotient} identifies $Q$ with the dormant connection $F^*Q_0$. Both ends of \eqref{eq:short-spin-extension} thus have zero curvature. Functoriality and horizontality of the $p$-curvature of $V$ make it a horizontal map from the Frobenius pullback of the tangent line on $\mathcal X^{(p)}$ into $\Hom(Q,\OO)$. By Cartier descent of this Hom bundle, it corresponds to an element of
\begin{equation}\label{eq:short-spin-extension-vanishing}
 H^0(\mathcal X^{(p)},Q_0^\vee\otimes\omega_{\mathcal X^{(p)}})=0.
\end{equation}
To see the vanishing, use Serre duality on the tame stack and its coarse invariant lattice: the displayed space is dual to $H^1(\mathcal X^{(p)},Q_0)=H^1(\PP^1,\OO(-1)^3)=0$. It follows that $V$, hence $E$ (the twist line is dormant), has zero curvature. The rational exterior-square equivalence in Theorem~\ref{thm:rank4-spin} proves \eqref{eq:short-spin-exact} for the rank-six chart.

For the ideal assertion set $J=I_N(\mathscr L_p)\subset R$. The geometric-point criterion and reducedness in Theorem~\ref{thm:rank6-global-dormant} give $J\subseteq (D_p)$. At any dormant point the rank is $N-1$. In the local ring, invert a nonzero minor of order $N-1$ and use elementary row and column operations to reduce the pencil to an identity block of size $N-1$ and a remaining column $v$ of length five. Its entries generate $J$ locally and vanish at the point. Over $A=k[\epsilon]/(\epsilon^2)$, the condition $v=0$ is equivalent to lifting the prescribed nonzero special-fibre kernel vector $w$ to a kernel vector $w_A$ (its final coordinate in the reduced matrix is a unit). This formulation does not require an unramified flag projection.

The homogenized $w_A$ gives a line subbundle of the shifted lattice: at each point some coordinate reduces to a unit by Lemma~\ref{lem:short-spin-index}, so the quotient is locally free. In the original signed spin lattice it gives the line $\OO(-n)_A$, using the generators $w_A$ on the finite chart and $t^n w_A(1/t)$ at infinity. On the punctured curve the rational horizontal generator is $x^u w_A$. The second fundamental form of the line in the logarithmic lattice is a section of a locally free sheaf and vanishes on that punctured curve, hence everywhere. The induced residue eigenvalue on the line at each mark is exactly the chosen one: the polynomial with the distinct fixed residue eigenvalues as roots annihilates the residue, and all factors other than the chosen one act by units on the line. Therefore there is no nilpotent change of the selected scalar. By the local regularization of Lemma~\ref{lem:dormant-global-tangent}, with frames adapted to the line, we obtain a regular invariant line $W_A$ with locally free quotient. The line has zero relative curvature, since its rational generator is horizontal and restriction away from the marks detects curvature. Twisting by $W_A^{-1}$ gives an actual exact sequence on $\mathcal X_A$,
\[
 0\longrightarrow (\OO_A,\dd)\longrightarrow V_A\longrightarrow Q_A\longrightarrow0.
\]
The quotient $Q_A$ deforms $Q$ on the fixed tame stack. By the last assertion of Lemma~\ref{lem:rigid-spin-quotient} it is the constant deformation of $Q=F^*Q_0$, so both ends of this sequence have zero curvature over $A$. The curvature of $V_A$ factors through $\Hom(Q_A,\OO_A)$ and is horizontal. Relative Cartier descent (with $F_A$ the identity on the parameter algebra) identifies that map with an element of
\[
 H^0(\mathcal X^{(p)}_A,Q_{0,A}^\vee\otimes\omega_{\mathcal X^{(p)}_A/A})
 = H^0(\mathcal X^{(p)},Q_0^\vee\otimes\omega_{\mathcal X^{(p)}})\otimes_k A=0,
\]
by \eqref{eq:short-spin-extension-vanishing}. Thus the relative curvature vanishes, not just its special-fibre value. Undoing the dormant twist and using the exterior-square identity, valid over $A$ by the explicit rational gauge, gives zero curvature of the chart family over $A$.

If $\partial$ is a transverse tangent to $D_p=0$, then $\partial D_p\ne0$, since the divisor is smooth. If $\partial J=0$, the preceding lifting argument would give zero curvature over the dual numbers, contrary to $I_p=(D_p)$. Hence some $f\in J$ satisfies $\partial f\ne0$. Write $f=D_p h$ locally. Then $\partial f=h(b)\partial D_p$, so $h$ is a unit at $b$ and $J_b=(D_p)_b$. Off the divisor both ideals are the unit ideal by the geometric-point criterion. This proves $J=(D_p)$ globally, including scheme multiplicities. Specialization in $\xi$ preserves the equality.
\end{proof}

\begin{theorem}[Exact flag degree in every sufficiently good characteristic]\label{thm:exact-spin-flag-degree}
In the good-characteristic range of the preceding theorems, for every nonexceptional flag $\xi=c\ne0,-1$ the degree of $D_p(c,\eta)$, including its scheme multiplicities, is
\begin{equation}\label{eq:exact-spin-flag-degree}
 \boxed{d_p=\left\lfloor\frac p5\right\rfloor+\frac{1+\left(\frac p7\right)}2.}
\end{equation}
In particular $d_p/p\to1/5$, and the projection in \eqref{eq:rank6-finite-flat-flag} is generically separable. The exceptional flag $c=-1$ is treated in Subsection~\ref{subsec:exceptional-and-gap}.
\end{theorem}
\begin{proof}
Fix $c\ne0,-1$. Regard the short spin pencil $\mathscr L_p=L_0+\eta L_1$ as a morphism of bundles on the parameter projective line
\[
 \OO(-1)^N\xrightarrow{\mathscr L_p}\OO^{N+4}.
\]
Its leading coefficient is injective. In fact before a sign or transpose, the coefficient of $\eta$ of the matrix multiplying $w$ in \eqref{eq:short-spin-pencil} is, up to an irrelevant sign, $M=x\,\partial_\eta S-(x-1)\,\partial_\eta C$, with $S,C$ in Theorem~\ref{thm:rank4-spin}. Direct substitution gives
\[
 \det M=\frac{(c+1)^3}{c^2}x^2(x-1).
\]
It is invertible over $k(x)$; multiplication by it is injective on polynomial vectors. Thus the map is generically injective and has no rank drop at $\eta=\infty$. Let $\mathcal T$ be the torsion subsheaf of its cokernel and $\mathcal F$ the torsion-free quotient, of rank four. By the maximal-minor equality in Theorem~\ref{thm:short-spin-exact} and the local Smith form over a discrete valuation ring, the length of $\mathcal T$ is $\deg_\eta D_p(c,\eta)$. Taking degrees in the exact sequences gives
\begin{equation}\label{eq:short-spin-length}
 \deg_\eta D_p(c,\eta)=N-\deg\mathcal F.
\end{equation}

We compute $\deg\mathcal F$ using only the fixed local eigenspaces. For a target polynomial $z(x)$ of degree at most $n+1$, use the three constant linear evaluations $z(0)$, $z(1)$, and its coefficient of $x^{n+1}$. The combined map onto $(k^4)^3$ is surjective since $n\ge1$. On an output $z=\mathscr L_pw$, these values are respectively
\[
 A w(0),\qquad -B w(1),\qquad(nI-A-B)w_n.
\]
Their left annihilators have dimensions $2,1,1$, respectively. They supply four independent syzygies over $k(\eta)$, hence the entire generic kernel of the dual bundle map. Each left eigenspace gives a map from the affine parameter line to its Grassmannian, extended to the projective parameter line by properness. Pull back the tautological subbundles and let their degrees be $-d_a,-d_b,-d_c$; for a line the degree $d$ is the degree of its projective coordinate map, and for a plane it is its Pluecker degree. The constant injection dual to the combined evaluation map embeds their direct sum as a subbundle of the trivial target dual. It annihilates the pencil everywhere by the generic identity. The kernel of the dual bundle map, which is $\mathcal F^\vee$, is saturated; the sum is also saturated and equals it generically, so they are equal. Consequently
\begin{equation}\label{eq:short-spin-local-degrees}
 \deg\mathcal F=d_a+d_b+d_c.
\end{equation}
We compute each local degree explicitly.

At zero, $L_a=J-C$ is block lower triangular, with diagonal blocks $-I_2/4,I_2/4$, and the lower left block $-C_{QP}$. The leading coefficient of $C_{QP}$ in $\eta$ is $\left(\begin{smallmatrix}1&(c+1)/c\\1&0\end{smallmatrix}\right)$, invertible for the present flag. For either sign, the left eigenspace of $A_0$ with eigenvalue $u$ is constant when $e=1$, and is the graph of an affine two-by-two matrix with invertible leading coefficient when $e=-1$ (for the dual use the transpose). The graph's Pluecker coordinates contain a constant unit and a quadratic determinant of nonzero leading coefficient. Thus $d_a=0$ if $e=1$ and $d_a=2$ if $e=-1$.

At one the constant flag frame used in Theorem~\ref{thm:rank6-rational-chart} makes $L_b$ upper triangular with diagonal $(4,2,1,0)/7$. The three consecutive superdiagonal entries have leading $\eta$ coefficients $c+1,1/c,-(c+1)$, respectively, by multiplying the displayed matrix $S$ by the flag frame and its inverse. The eigenspace in question is the left kernel of $B$. For $\epsilon=-1$ it is the constant last row in this frame, so $d_b=0$. For $\epsilon=+1$ it is the transpose of the right kernel of $L_b$: choosing last coordinate one, triangular back-substitution gives degrees $3,2,1,0$. The leading term at each step is nonzero, since the diagonal differences and all the indicated superdiagonal leading coefficients are nonzero. Thus $d_b=3$ in this sign.

At infinity $L_c=-J+C-S-I/4$ is upper triangular in the standard spin basis with diagonal $(1,-1,-2,-3)/5$. Again each of its three adjacent superdiagonal entries has nonzero leading coefficient, by the formula for $S$. The left eigenspace used here is the one of $C_0$ with eigenvalue $\gamma$ modulo $p$, since $n+u=p-\gamma$. If the corresponding diagonal entry of $L_c$ is the $i$th, $1\le i\le4$, triangular back-substitution for the right eigenvector with $i$th coordinate one gives projective degree $i-1$; the analogous left eigenvector has degree $4-i$. Thus $d_c=i-1$ for $\epsilon=+1$ and $d_c=4-i$ for $\epsilon=-1$. Explicitly,
\[
\begin{array}{c|rrrr|rrrr}
 &\multicolumn{4}{c|}{\epsilon=+1}&\multicolumn{4}{c}{\epsilon=-1}\\
 p\bmod5&1&2&3&4&1&2&3&4\\\hline
 j_*&-1&-2&-3&1&-1&3&2&1\\
 d_c&1&2&3&0&3&0&1&2
\end{array}
\]
All these degree calculations use nonzero fixed coordinates of the eigenvectors, so no uncounted common polynomial factors can lower the projective degrees. The distinct diagonal eigenvalues persist at the good primes under consideration.

Substitute $N=4(n+1)$ into \eqref{eq:short-spin-length}--\eqref{eq:short-spin-local-degrees}. In both cases of $e$ we have $4(n+1)-d_a=p/5+3-4j_*/5$. For $\epsilon=+1$, subtracting $d_b=3$ and the table entry for $d_c$ gives $\lfloor p/5\rfloor$. For $\epsilon=-1$, subtracting the corresponding $d_c$ gives $\lfloor p/5\rfloor+1$. This proves \eqref{eq:exact-spin-flag-degree} in every nonexceptional flag and also at the generic flag (or use the previously established finite flat projection). Since $\epsilon=-1$ exactly in the square classes modulo seven, the Legendre-symbol formula follows. In particular $0<d_p<p$ for all sufficiently large $p$. Since the projection is finite flat of degree $d_p$ and the source is integral, its inseparable degree is a power of $p$ dividing $d_p$; hence the projection is generically separable.

\end{proof}

\subsection{The exceptional flag}\label{subsec:exceptional-and-gap}
\begin{theorem}[Exact exceptional flag degree]\label{thm:exact-exceptional-flag-degree}
Keep $\epsilon,e,j_*,n=n_p$ of Subsection~\ref{subsec:exact-spin-flag-degree}; thus $\epsilon=-1$ in the square classes modulo seven, $e\equiv p\pmod4$ with $e\in\{1,-1\}$, and $n=(p-5e-4j_*)/20$. For every sufficiently large good prime,
\begin{equation}\label{eq:exact-exceptional-flag-degree}
 d_p^{\rm exc}:=\deg_\eta D_p(-1,\eta)
 = n+\frac{e-\epsilon}{2}
 = \frac{p+5e-4j_*-10\epsilon}{20}.
\end{equation}
In particular $d_p^{\rm exc}/p\to1/20$. Together with Theorem~\ref{thm:exact-spin-flag-degree} this determines the degree of every finite flag fibre in the chart, with scheme multiplicities. In the closure of the dormant divisor in $\PP^1_\xi\times\PP^1_\eta$, its intersection with $\xi=-1$ at $\eta=\infty$ has length $d_p-d_p^{\rm exc}=3p/20+O(1)$. This length is not a count of geometric branches.
\end{theorem}
\begin{proof}
The nonexceptional flag argument used an injective leading coefficient of the pencil in $\eta$. Here the leading coefficient has rank one in the spatial matrix. We use instead the fourth-root change $\eta=t^4$ and a weighted lattice at parameter infinity. Keep the cyclic basis $K=(v,Mv,M^2v,M^3v)$ of Lemma~\ref{lem:spin-exceptional-scalar}. In that basis the residue combination $x(L_a+L_b)-L_a$ is $xM+T+\eta N_0$, where direct substitution gives the following matrices (the letters now denote their matrices in $K$):
\[
\begin{gathered}
M=\begin{pmatrix}0&0&0&6/625\\1&0&0&-1/25\\0&1&0&-1/5\\0&0&1&1\end{pmatrix}\qquad N_0=\frac{117}{137200}E_{14},\\
T=\begin{pmatrix}-1/4&-345/784&-1035/2744&-484119/1715000\\0&31/28&57/49&1989/1960\\0&-1&-31/28&-663/560\\0&0&0&1/4\end{pmatrix}.
\end{gathered}
\]
For the original signed system use $K$ and for the transposed system its dual basis $K^{-\mathsf T}$. Index the four spatial vector coordinates by $i=0,1,2,3$. At parameter infinity use the conjugation $G=\operatorname{diag}(t^{-\epsilon i})_{i=0}^3$. For $\epsilon=-1$ the leading term of $G(xM+T+t^4N_0)G^{-1}$ is
\[
 t M_1,\qquad M_1=xE_{21}+(x-1)E_{32}+xE_{43}+(117/137200)E_{14},
\]
with all remaining terms of degree at most zero in $t$. For $\epsilon=+1$ the corresponding transformed operator has leading matrix the transpose of $M_1$, up to sign. The scalar lattice shift and the spatial derivative have parameter degree zero. The determinant of $M_1$ is a nonzero scalar times $x^2(x-1)$, so multiplication by $M_1$ is injective on spatial polynomial vectors.

Extend the affine short pencil, pulled back by $\eta=t^4$, to a bundle morphism $\mathcal U\to\mathcal V$ over $\PP^1_t$ as follows. The infinity frames in the source, for each of the $n+1$ spatial coefficient blocks, are $t^{\epsilon i-1}$ times the affine basis vectors, and in the target, for each of the $n+2$ blocks, are $t^{\epsilon i}$ times those vectors. In these frames the matrix is $t^{-1}G\mathscr L_pG^{-1}$, regular and of full column rank at infinity by the preceding calculation. The frames give summands of degrees $\epsilon i-1$ and $\epsilon i$, respectively; thus
\[
 \deg\mathcal V-\deg\mathcal U=4(n+1)+6\epsilon=N+6\epsilon.
\]
The morphism is generically injective. Its cokernel has finite torsion of length $4d_p^{\rm exc}$, by the maximal-minor identity in Theorem~\ref{thm:short-spin-exact}, flat base change on the affine line by $t\mapsto t^4$, and absence of torsion at infinity. If $\mathcal F$ is its torsion-free quotient, the degree formula becomes
\begin{equation}\label{eq:exc-torsion-length}
 4d_p^{\rm exc}=N+6\epsilon-\deg\mathcal F.
\end{equation}
This argument includes a possible zero at $t=0$: the length of the pulled-back finite scheme is multiplied by four, whether or not its points are simple.

As in the nonexceptional flag proof, the generic kernel of the dual bundle map is the sum of the local left eigenspaces at $0,1,\infty$ of the spatial variable $x$. The evaluations of a target polynomial at $0,1$ and of its top coefficient at infinity are independent for $n\ge1$. Their combined map is still a split surjection of the weighted bundles: constant scalar linear combinations of polynomial coefficient positions respect all four component weights. Take the saturated extensions of the three local syzygy spaces in the dual of the corresponding weighted four-dimensional target bundle. Their direct sum, embedded by the dual evaluations, is saturated and agrees with $\mathcal F^\vee$ generically. It is therefore all of $\mathcal F^\vee$.

Here is the precise degree calculation for these syzygies. For a local subspace of rank $r_0$, take its primitive affine Pluecker vector $W(\eta)$ in the above basis (a vector when $r_0=1$). If $W_I$ is its coordinate for the index set $I\subseteq\{0,1,2,3\}$, the degree of its saturated determinant line in the weighted dual bundle on $\PP^1_t$ is minus
\begin{equation}\label{eq:exc-weighted-height}
 h=\max_{I:W_I\ne0}\left(4\deg_\eta W_I+\epsilon\sum_{i\in I}i\right).
\end{equation}
Indeed the generator on the affine line is primitive, and in the infinity dual frame its coordinates acquire factors $t^{\epsilon\sum_{i\in I}i}$. Multiplication by $t^{-h}$ gives a primitive local generator at infinity. The determinant of the saturated subbundle is the saturation of this wedge line, by the local direct-summand property over a discrete valuation ring. Thus the stated degree is valid also for a plane.

For reproducibility, the following table gives the polynomial degrees of the primitive Pluecker coordinates at zero, in the order $01,02,03,12,13,23$, using $-$ for a zero coordinate. The eigenvalue of the original $L_a=-T-\eta N_0$ selected by the shift is $\epsilon e/4$; for $\epsilon=-1$ take its left eigenspace, for $\epsilon=+1$ its right eigenspace (then transposed). At one use the zero eigenspace of $L_b=M+T+\eta N_0$ in the same conventions. At infinity use the eigenvalue of $L_c=-M$ prescribed by $j_*$ and the sign. The three height contributions are denoted by $h_a,h_b,h_c$.
\[
\begin{array}{rr|c|rrr}
\epsilon&e&\text{degrees at zero}&h_a&h_b&h_c\\\hline
-1&1&(-,-,-,-,0,0)&-4&-2&0\\
-1&-1&(0,0,0,0,1,1)&0&-2&0\\
1&1&(0,0,-,-,-,-)&2&5&3\\
1&-1&(1,1,0,0,0,0)&6&5&3
\end{array}
\]
These entries can be computed solely from the displayed rational matrices: for a selected eigenvalue $\lambda$ of a semisimple residue $U$, form the projector $\prod_{\mu\ne\lambda}(U-\mu I)/(\lambda-\mu)$ and take the wedges of independent columns of the projector or its transpose. Divide by the gcd of their coordinates. This gives the four degree rows displayed above, each with a nonzero constant coordinate. At one the primitive left zero vector has coordinate degrees $(-,-,0,0)$ and the primitive right zero vector has degrees $(1,1,0,0)$; at infinity both types of vectors are constant, with nonzero first coordinate for the left vectors and nonzero last coordinate for the right vectors, for each of the four eigenvalues. The degree calculation is therefore an exact polynomial computation over $\QQ$, with the same nonzero leading and constant coefficients outside a fixed finite set of primes. There is no varying genericity assumption on $t$ other than that used to identify the generic syzygies.

The sum of these heights equals $\deg\mathcal F$. In the four rows it is respectively $-6,-2,10,14$. Inserting them in \eqref{eq:exc-torsion-length} gives $d_p^{\rm exc}=n+1,n,n,n-1$, respectively, or \eqref{eq:exact-exceptional-flag-degree}. The fibre degree drop at $\eta=\infty$ follows because the total intersection degree with a flag fibre in the product compactification is $d_p$ and $\xi=-1$ is not itself a component, by Lemma~\ref{lem:spin-exceptional-scalar}. All formulas concern the given chart and inherit the good-characteristic hypotheses of the short-pencil theorem.
\end{proof}

\paragraph{Exact polynomial consistency checks.}
For $c=1,2,-1$ and every prime $53\le p\le503$, the following recurrence (implemented in the supplementary program) computes the degree of the gcd of the maximal minors after eliminating the higher coefficient variables in \eqref{eq:short-spin-pencil}. More explicitly, let $h=(p-e)/2$, $H=A/h$ and $P_0=I-H$. The residue $A$ is semisimple with eigenvalues $0,h$; $P_0$ is the projector onto the two-dimensional zero-index space over $\FF_p[\eta]$. Starting from $W_0=P_0$, compute
\[
 W_i=(iI-A)^{-1}\big((i-1)I-A-B\big)W_{i-1},\quad 1\le i\le n,
\]
where $(iI-A)^{-1}=P_0/i+H/(i-h)$. The final matrix is $(nI-A-B)W_n$. Its two-by-two minors generate the same ideal as the full pencil's maximal minors: the intervening eliminations are invertible over the polynomial ring, and the projector splits onto the initial rank-two space. All arithmetic is performed in $\FF_p[\eta]$.

For each of the $81$ primes and three flags we also computed the monic gcd of the entries of $C_p$ in \eqref{eq:rank6-half-obstruction} and the monic gcd of the ordinary-point obstruction at $x=2$, applying the recurrence of Theorem~\ref{thm:rank6-one-point-test} to the rank-four lift. The three monic polynomials agree coefficient by coefficient in all $243$ cases. Their degrees agree with Theorems~\ref{thm:exact-spin-flag-degree} and~\ref{thm:exact-exceptional-flag-degree}. For example, in the flag order $1,2,-1$ the degree triples for $p=53,101,503$ are $(11,11,3)$, $(20,20,5)$ and $(100,100,25)$, respectively. These specializations provide independent consistency checks. The proofs of the two-variable ideal equalities precede them.

\section{Elliptic scalar-curvature fibres and their Jacobian}\label{sec:scalar-geometry}
\subsection{The nonzero spin Hitchin fibres and an elliptic Kummer constraint}\label{subsec:spin-hitchin-fibres}
The preceding sections determined the dormant curve and the generic spectral splitting of nonzero nonnilpotent curvature. There is a further geometric consequence of the spin realization: the nonzero scalar-curvature fibres themselves have elliptic, rather than merely arbitrary high-degree, projective models. We prove this by twisting the actual spectral line connection and retaining the prescribed logarithmic lattices by finite-order framings. The argument does not require a spectral correspondence on a singular compactified spectral curve. It concerns positive characteristic and does not identify the arithmetic points of the dormant divisor across primes.

Throughout this subsection let $k$ be algebraically closed of sufficiently good characteristic $p>7$, let $\mathcal M=\mathbb G_m\times\mathbb A^1$ be the chart of Theorem~\ref{thm:rank6-rational-chart}, and put
\[
 a(\xi,\eta)=a_{4,p}(\xi,\eta)/4,\qquad
 Y:\ y^2=w(w^2+1),\quad x=w^2+1,\qquad f:Y\longrightarrow\PP^1_x.
\]
In particular $y^4=x^2(x-1)$. The curve $Y$ is understood to be its smooth projective model, with origin $O$ at infinity. Its degree-four cover is cyclic over $k$ and $j(Y)=1728$. The map $a$ is a regular function on the chart and is nonconstant, by the highest coefficient formula of Theorem~\ref{thm:rank6-dormant-multiplicity} (or the vertical Higgs calculation in \eqref{eq:vertical-higgs-polynomial}).

\begin{lemma}[Rational irreducibility off the nilpotent locus]\label{lem:spin-rational-irreducibility}
At any point with $a\ne0$ the rank-four spin differential module over $k(x)$ is irreducible. Its characteristic polynomial on $\delta=x(x-1)\partial_x$ is irreducible over $k(x)$. At $a=0$ the differential module is reducible, including when its curvature is zero. Hence the scalar nilpotence condition is exactly reducibility over the rational function field in this characteristic; it is not the dormancy condition.
\end{lemma}
\begin{proof}
The characteristic polynomial is $T^4-a x^{2p}(x-1)^p$ by Corollary~\ref{cor:rank4-spin-curvature}. At the discrete valuation of $x=1$, all its roots have valuation $p/4$. Any monic factor over $k(x)$ of degree $d$ would have constant-term valuation $dp/4\in\ZZ$, which implies $4\mid d$. This proves irreducibility. An invariant differential submodule would be invariant under the curvature matrix, an impossibility for a proper nonzero subspace of this four-dimensional module. If the curvature is nonzero nilpotent, its kernel is a proper nonzero invariant submodule by horizontality. If the curvature is zero, field-valued Cartier descent gives a horizontal basis and hence invariant lines. This proves the equivalence, over the geometric constant field and in the indicated characteristic only.
\end{proof}

\paragraph{An open spin residue chart.}
We record a direct normal-form check needed below, so that a twist of a spectral line does not inadvertently change to an unrelated de Rham parameter chart. Consider a spin connection with the specified three residue classes on a trivial rank-four bundle. Let $P$ be the sum of the two residue eigenspaces at infinity of eigenvalues $1/5,-1/5$, and let $Q$ be the $1/4$ eigenspace of its residue at zero. These are complementary on an open set containing every point of our chart. In $P$ distinguish the $1/5$ eigenline at infinity, and in $Q\simeq V/P$ distinguish the $-2/5$ eigenline of the induced operator at infinity. Choose bases putting these lines in $ke_1,ke_3$, respectively. The two resulting two-dimensional blocks of the residue at infinity are upper triangular. The zero residue is $J-C$ with $C:P\to Q$. The flag of the residue at one, ordered by the eigenvalues $4/7,2/7,1/7,0$, is denoted $\ell\subset M\subset J_1$.

The block upper triangular changes of basis put $\ell,J_1$ into $\langle e_2+e_4\rangle$ and $\ker(1,1,1,-1)$ whenever the nonvanishing conditions of Proposition~\ref{prop:rank-six-dormant-chart} hold. This is an open condition, and the remaining stabilizer is scalar: preservation of the line first makes both blocks diagonal with the same second diagonal entry, and preservation of the hyperplane forces all four diagonal entries equal. The plane coordinate is then $M_\xi=\langle e_2+e_4,e_1-e_3+\xi(e_1-e_2)\rangle$. The condition that this coordinate be finite and nonzero is open. In these bases write $L_b=S+I/4$. The condition $L_c=-L_a-L_b$ with the specified block eigenvalues forces the two diagonal blocks of $S$ to be upper triangular with diagonals $(-1/5,1/5)$ and $(-1/10,1/10)$. Requiring $S$ to be upper triangular with diagonal $(9,1,-3,-7)/28$ in the flag basis
\[
 (e_2+e_4,\ e_1-e_3+\xi(e_1-e_2),\ e_1-e_2,\ e_4)
\]
is a linear system in the remaining entries. The unit-minor calculation in Theorem~\ref{thm:rank6-rational-chart} gives exactly \eqref{eq:rank6-spin-matrix}, with free entry $S_{41}=\eta$, over every base with $\xi$ invertible and fixed denominators inverted. Complementarity of the two eigenspace bundles and the required line and hyperplane coordinates persist under Artin lifting. Thus the same basis normalizations and linear solution apply over nonreduced bases. All the constructions are algebraic in families, after local choices of bases, and the final two parameters are independent of those choices because the remaining stabilizer is scalar. In particular a family of spin logarithmic connections that specializes to a point of the chart belongs to the chart on an open neighborhood, provided its underlying bundle stays trivial. For a family on the projective line specializing to the trivial bundle, triviality is open: the degree is zero and $H^0(E(-1))=0$ implies the trivial splitting. This normal-form argument involves the actual logarithmic lattices, not arbitrary rational gauges in characteristic $p$.

\begin{theorem}[Elliptic normalization of every nonzero scalar-curvature component]\label{thm:spin-elliptic-fibres}
For every $a_0\in k^\times$, let $C$ be any reduced irreducible component of the affine curve $a(\xi,\eta)=a_0$ in $\mathcal M$. Its smooth projective model $\overline C$ is an elliptic curve after choice of an origin, and is geometrically isomorphic to $Y$; in particular
\[
 g(\overline C)=1,\qquad j(\overline C)=1728.
\]
More precisely, fix $c\in k^\times$ with $c^4=a_0$. On $Y$, extract the eigenline of the pulled-back spin curvature on $\delta$ with eigenvalue $c y^p$ and saturate it in the pullback of the trivial Fuchsian bundle. Its class defines a rational map from $C$ to $\Pic^d(Y)$, where $d$ is the generic degree of that line. After identifying $\Pic^d(Y)$ with $\Pic^0(Y)$ by the origin and extending to smooth projective models, this map has degree either $1$ or $p$. The same conclusion holds for every geometric irreducible component of the generic nonzero scalar-curvature fibre. Theorem~\ref{thm:spin-integral-fibres} below will establish smoothness and integrality of the affine fibres.
\end{theorem}
\begin{proof}
Write $U=\PP^1\setminus\{0,1,\infty\}$ and $Y^\circ=f^{-1}(U)$. Fix a point $b\in C(k)$ general enough to belong only to this component. Let $(E,\nabla)$ be its rank-four spin system on the trivial Fuchsian bundle. The spectral identity and horizontality give four distinct invariant lines on $Y^\circ$, permuted transitively by the deck group (multiplication of $y$ by a fourth root of unity acts on the eigenvalues by its $p$th power). Let $L$ be the saturation in $f^*E$ of the line with eigenvalue $cy^p$. This is a line subbundle on the smooth projective curve; its induced connection is logarithmic along $Y\setminus Y^\circ$. To see logarithmic invariance, compose the connection on $L$ with the quotient by $L$: the resulting bundle map is zero generically, hence identically. By descent for the finite \'etale Galois covering of $U$, there is an isomorphism of differential bundles
\begin{equation}\label{eq:spin-spectral-induction}
 (E,\nabla)|_U\simeq f_*(L,\nabla_L)|_U.
\end{equation}
Indeed, after pullback, the direct image becomes the direct sum of the four deck translates of the eigenline and the evaluation map to $f^*E$ is the direct-sum decomposition. One may use trace evaluation to define the isomorphism downstairs. In particular this identifies the rational modules. It is not a statement that the prescribed logarithmic extension of $E$ equals the direct image of the saturated eigenline at the branch points.

\emph{Twists preserving the local lattices.} Put $Y'=Y^{(p)}$ and let $F_Y:Y\to Y'$ be relative Frobenius. For a degree-zero line bundle $N$ on $Y'$, the line $F_Y^*N$ has its canonical Cartier connection of curvature zero. Twisting $L$ by this line connection preserves its curvature. In order to extend the direct image of the twist across the punctures while preserving the original residue data, use $N$ together with a trivialization on a sufficiently large fixed effective divisor $\mathfrak m$ supported on $Y'\setminus (Y^\circ)^{(p)}$.

Here are the details of the gluing. At a puncture $x_0$ with local uniformizer $t$, view $E$ and $f_*L$ as full lattices of the same rational module via \eqref{eq:spin-spectral-induction}. Choose $n$ (uniform for the finitely many punctures, with $b$ fixed) such that
\[
 t^n f_*L\subset E\subset t^{-n}f_*L
\]
in each completed local module. A change of frames of the line $N$ above a puncture that is the identity modulo $\mathfrak m$ pulls back to a horizontal multiplication on each branch. Taking the multiplicities in $\mathfrak m$ large enough, this multiplication and its inverse are the identity modulo $t^{2n+1}$ on $f_*L$. They preserve the intermediate lattice $E$. Indeed the difference from identity sends $t^{-n}f_*L$ into $t^{n+1}f_*L\subset E$. The framing therefore determines the same new intermediate lattice independently of the choice of extensions of the local frames. Locally the new logarithmic connection is identified with the original one by the horizontal Cartier trivializations. In particular the residue eigenvalues, their multiplicities, and semisimplicity are unchanged. This construction is algebraic in a family of framed line bundles: use the inclusion between the two twists of $f_*(L\otimes F_Y^*N)$ and the finite-length quotient between them. The framing identifies that quotient with the original one; taking the inverse image of the prescribed submodule defines the new lattice. The quotient is locally free over the parameter base with constant length, and locally the new bundle is identified, in the completed rings at the boundary, with the original bundle. Thus the new vector bundle and its logarithmic connection form a family. Denote them by $(E_N,\nabla_N)$.

At $N=\OO$ with its identity framing this family gives $(E,\nabla)$. On an open neighborhood of this parameter the underlying bundle is trivial, and the residue normal form above puts it in the spin chart. The original local trace residues remain fixed, so on the trivial bundle its determinant connection is the same rationally trivial determinant as before. Functoriality of curvature under twisting by a Cartier line and under finite \'etale direct image shows that the scalar $a$ is unchanged on this family, as can also be seen directly from the four generic eigenvalues. It follows that these twists define a rational map from the irreducible variety of framed line bundles to the level curve containing $b$.

\emph{The class of the saturated spectral line.} In the twisted family the saturated spectral line corresponding to $c y^p$ is canonically isomorphic to $L\otimes F_Y^*N$. On $Y^\circ$ this follows from the direct-image construction. At each boundary point the chosen local Cartier frame identifies the new lattice with the original one; taking saturation of the same eigenline commutes with this identification. Consequently the line class, not only the rational differential module, is shifted by $F_Y^*N$. Over the generic point of a reduced component of the level curve the eigenline and its saturation are defined over its function field. Spreading the saturated subbundle over a dense open gives a line bundle and a locally free quotient there (the curve $Y$ is proper). Thus this extraction defines a rational map $\gamma:C\dashrightarrow\Pic^d(Y)$, and $b$ may be taken in this open. The class shift in the twist family is
\begin{equation}\label{eq:spin-picard-shift}
 \gamma(E_N)=[L]+F_Y^*[N].
\end{equation}
In particular the parameter map of twists is nonconstant: otherwise the class on the left would be constant. The image closure is the component $C$, since the parameter space is irreducible, contains $b$ on its defined open, and $b$ is not on any other component.

\emph{Two maps of curves and a degree identity.} The variety of framed degree-zero lines, modulo isomorphism respecting the framing, projects onto $J'=\Pic^0(Y')$. Its generic fibre is rational: the frames are units of the finite Artin algebras of the points of $\mathfrak m$, modulo common scalar. For example use a Poincar\'e bundle normalized at a point and restrict to a dense open of $J'$ where its finite jet bundles have frames. This describes the generic fibre by products of open affine spaces and multiplicative groups modulo the one scalar; in particular its function field is purely transcendental over $k(J')$. Equation \eqref{eq:spin-picard-shift} uses the map $F_Y^*:J'\to J=\Pic^0(Y)$, an isogeny of degree $p$ (the dual isogeny of relative Frobenius on the elliptic curve). It is nonconstant in every characteristic considered here. It follows that $\gamma$ is nonconstant, and hence the smooth projective model of $C$ has genus at least one: there is no nonconstant map from a projective line to an elliptic curve, even inseparably.

Any rational map from the rational generic fibre of the framed Picard variety to a curve of genus at least one is constant. This follows by restricting to general lines after a birational affine parametrization, and the one-variable L\"uroth theorem; it holds also in positive characteristic. The rational map of twists to $C$ therefore factors rationally through $J'$. More explicitly, after geometric generic base change it is constant on the rational fibre, and the base function field is relatively algebraically closed in its purely transcendental function field, so the induced subfield lies in $k(J')$. After passing to smooth projective curves we obtain nonconstant morphisms
\[
 J'\xrightarrow{\alpha}\overline C\xrightarrow{\overline\gamma}J,
\]
where on the right we subtract the fixed class $[L]$ to choose the origin. Their composition equals $F_Y^*$ by \eqref{eq:spin-picard-shift} on the dense open. In particular
\[
 \deg(\alpha)\deg(\overline\gamma)=p.
\]
These are total degrees, including inseparable degrees. One of them is one, so $\overline C$ is isomorphic to either $J'$ or $J$. Both are elliptic curves with $j=1728$ (and are isomorphic over $k$). This proves the genus, the $j$ invariant and the stated degree dichotomy without any separability assumption on the line-class map. The proof applies over any algebraically closed extension of $k$, in particular the algebraic closure of $k(a_0)$ when $a_0$ is an indeterminate, proving the geometric generic version.
\end{proof}

\begin{corollary}[A restriction on fixed algebraic parameter curves]\label{cor:spin-fixed-curve-spectral}
Let $C_0\subset\mathcal M$ be a fixed geometrically integral arithmetic parameter curve, with smooth projective model not geometrically isomorphic to the elliptic curve of $j$ invariant $1728$. At every sufficiently good place, if its generic spin quartic scalar $a$ is constant as a function on the reduced parameter curve, that constant is zero. In particular a fixed rational parameter curve cannot be a nonzero scalar-curvature fibre in any sufficiently good characteristic.
\end{corollary}
\begin{proof}
At good places the parameter curve is geometrically integral and its projective normalization has the genus of the characteristic-zero model, after spreading out a smooth projective model and its birational map. If $a$ is constant nonzero, the reduction of the curve is an irreducible component of that level set and the preceding theorem applies. This is impossible if its genus differs from one. In genus one with $j\ne1728$ in characteristic zero, equality of the $j$ invariant with $1728$ can occur at only finitely many good places, by nonvanishing of a fixed algebraic number. This proves the assertion. It does not exclude constant zero scalar, which includes nonzero nilpotent curvature.
\end{proof}

\begin{theorem}[An elliptic Kummer identity for the full scalar polynomial]\label{thm:spin-kummer}
Let $K_0=k(\xi,\eta)$ and $a=a_{4,p}/4\in K_0$. There are rational functions $R,H\in K_0$, with $R$, $R-1$ and $H$ nonzero, such that
\begin{equation}\label{eq:spin-kummer}
 R^2(R-1)=a^{\epsilon} H^4,\qquad
 \epsilon\in\{1,-1\},\quad \epsilon\equiv -p^{-1}\pmod 4.
\end{equation}
The function $R$ is nonconstant on every geometric generic component of the scalar-curvature fibre. In particular, modulo fourth powers in $K_0^\times$, the remaining nilpotent polynomial $N_p/4$ of Theorem~\ref{thm:rank6-dormant-multiplicity} satisfies the same elliptic Kummer constraint. This assertion is over the geometric residue field, not a prime-independent rational-function identity in characteristic zero.
\end{theorem}
\begin{proof}
The scalar $a$ is not a square in $K_0$: as a polynomial in $\eta$ it has degree $4p$ and leading coefficient $-((\xi+1)^3/\xi^2)^p$, which has odd valuation $3p$ at $\xi=-1$ in $k(\xi)$. The leading coefficient of a rational square with even pole order at $\eta=\infty$ would be a square in $k(\xi)$. Since $k$ contains the fourth roots of unity, $K_1=K_0(z)$ with $z^4=a$ is a cyclic field extension of degree four. Let $i\in k$ be a primitive fourth root. Over $K_1$ extract the saturated eigenline with eigenvalue $z y^p$ on $Y$. Its line-bundle class (subtract its degree times $[O]$) gives a $K_1$-point $\Phi$ of $J\simeq Y$. This is the generic line-class map; after specializing to a geometric generic scalar fibre it is the extraction in Theorem~\ref{thm:spin-elliptic-fibres}, up to translation. In particular it is nonconstant on each such component.

Let $g$ be the automorphism $z\mapsto iz$ of $K_1/K_0$, and let $\sigma$ be the deck automorphism of $Y$ with $\sigma^*y=i^v y$, $\sigma^*x=x$, where $vp\equiv1\pmod4$. The curvature and the original bundle are pulled back from the $x$-line. Thus changing $z$ to $iz$ changes the saturated eigenline to its pullback by $\sigma$: this follows on the generic field from the eigenvalue and extends by saturation. Under the identification of $\Pic^d(Y)$ with $Y$ using $O$, pullback by $\sigma$ acts by $\sigma^{-1}$ (it takes a divisor to its inverse image and fixes $O$). Consequently, setting $R=x(\Phi)$ and $S=y(\Phi)$, we have
\[
 g(R)=R,\qquad g(S)=i^{-v}S.
\]
These are well-defined nonzero rational functions at the generic point, with $R-1\ne0$, since $\Phi$ is nonconstant on the generic scalar fibre. The first is in $K_0$ and the second belongs to the one-dimensional $K_0$ eigenspace $z^\epsilon K_0$, for the indicated representative $\epsilon=\pm1$. Write $S=z^\epsilon H$ with $H\in K_0^\times$. The defining equation $S^4=R^2(R-1)$ of $Y$ yields \eqref{eq:spin-kummer}. Nonconstancy of $R$ on a geometric generic component follows because $x:Y\to\PP^1$ is finite and the line-class map is nonconstant there. Finally $a=D_p^4 N_p/4$ and multiplication of $H$ by $D_p^\epsilon$ absorbs the fourth power. This proves the constraint on the residual polynomial without making any assertion about its factorization into individual components.
\end{proof}

\begin{proposition}[Only one or $p$ geometric generic components]\label{prop:spin-hitchin-components}
The number of geometric irreducible components of the generic scalar fibre of $a:\mathcal M\to\mathbb A^1$ is either $1$ or $p$. In the latter case $d_p=\deg_\eta D_p\le4$. Thus at every sufficiently good prime where $d_p>4$, the scalar-curvature morphism has geometrically integral generic fibre with elliptic normalization of $j$ invariant $1728$.
\end{proposition}
\begin{proof}
Work in $K_0=k(\xi,\eta)$. The function $a$ is not a $p$th power because its valuation at the prime divisor $D_p=0$ is exactly four by Theorem~\ref{thm:rank6-dormant-multiplicity}, and $p>7$. Hence $K_0/k(a)$ is separably generated. The relative algebraic closure $L$ of $k(a)$ in $K_0$ is a finite separable extension. It is a rational one-variable function field over $k$: the corresponding projective curve is dominated by the rational surface, and restriction to a suitable general line gives a nonconstant rational map from $\PP^1$ to that curve; L\"uroth's theorem gives rationality. Write $L=k(u)$, $a=G(u)$ with $G\in k(u)$. Over $k(\xi)$, both $u$ and $a$ are nonconstant as functions of $\eta$. The only pole of the polynomial $a$ on $\PP^1_\eta$ is infinity. Since the map defined by $u$ is surjective over the algebraic closure of $k(\xi)$, the rational map $G$ has just one pole, and that pole has inverse image supported at infinity under $u$. After a constant fractional linear change of $u$, both $G$ and $u$ are polynomials in their respective variables (the coefficients of $u$ lie initially in $k(\xi)$). Put $m=\deg G=[L:k(a)]$. The leading coefficient of $a$ in $\eta$ is a nonzero constant times the $m$th power of the leading coefficient of $u$. Also $m$ divides $\deg_\eta a=4p$. Its valuation $3p$ at $\xi=-1$ and $-2p$ at $\xi=0$ therefore imply $m\mid\gcd(4p,3p,2p)=p$. This proves $m=1$ or $p$. The number of geometric generic irreducible components equals $m$ since $K_0/L$ is a regular function field extension and $L/k(a)$ is separable.

If $m=p$ then $\deg_\eta u=4$. Moreover $u$ belongs to the normal ring $k[\xi,\xi^{-1},\eta]$, since it satisfies the monic equation obtained by dividing $G(u)-a=0$ by the nonzero leading constant of $G$. On $D_p=0$, the function $u$ is constant, equal to some root $\beta\in k$ of $G$: the divisor is geometrically integral and $G(u)=0$ there. Thus $D_p\mid(u-\beta)$ in the Laurent polynomial ring and $d_p\le4$. If $d_p>4$ this excludes $m=p$, giving the last assertion using the previous theorem.
\end{proof}

\subsection{Uniform integrality and smoothness of the nonzero Hitchin fibres}\label{subsec:spin-integral-fibres}
The degree calculation in Section~\ref{sec:exact-degrees} controls the geometric generic fibre. To pass to every nonzero scalar, we exhibit the connection chart, with its scalar automorphisms, as an open substack of a family which is locally a product in the \'etale topology.

\paragraph{The logarithmic lattice in the regular connection stack.}
Let $\mathcal X$ be the root stack of $\PP^1$ of orders $4,7,5$ at $0,1,\infty$, respectively. Write $\mathfrak L$ for the stack of regular rank-four connections on $\mathcal X$. We use the residues of \eqref{eq:rank4-spin-connection} in the convention $\nabla=\dd+A$. At a mark of order $e$, write the residues as $m_j/e$. The lists of integer numerators at the three marks are
\[
  (-1,-1,1,1),\qquad (0,1,2,4),\qquad (1,-1,-2,-3).
\]
At each mark $\max m_j-\min m_j<e$. On a root chart $t=w^e$, lift a residue eigenbasis to a frame $v_j$ of the logarithmic lattice. The frame $s_j=w^{-m_j}v_j$ defines the regularized bundle $\widetilde E$. The logarithmic terms cancel, and the remaining $(i,j)$ entry has order at least $e-1+m_i-m_j\ge0$ in the $\dd w$ frame. This construction is independent of the lifts since changes of frame between distinct residue blocks vanish modulo $t$. In the convention $w\mapsto\zeta w$, the frame $s_j$ has character $\zeta^{-m_j}$.

Conversely, on the locus with these inertia multiplicities choose equivariant frames $s_j$ of the stated characters, locally on the base and near the marks. They exist by lifting the character decomposition at $w=0$ using the tame projectors. For $b=\min_j m_j$ the required logarithmic lattice is
\[
       (w^b\widetilde E)^{\mu_e}
           =\bigoplus_j \OO\, w^{m_j}s_j
\]
in the meromorphic bundle, where $\OO$ denotes the local ring on the coarse curve. Indeed $m_j$ is the unique integer in $[b,b+e)$ in its congruence class. The shift by $b$ accounts for the negative residues. For a term $w^q\dd w$ in the $(i,j)$ entry of the regular connection in the $s$-frame, equivariance gives $q+1+m_j-m_i\equiv0\pmod e$. This multiple of $e$ is strictly greater than $-e$ since $q\ge0$ and the width is less than $e$, so it is nonnegative. In the frame $w^{m_j}s_j$ the term therefore contributes at worst a logarithmic pole, and contributes to the residue only if $m_i>m_j$. The diagonal blocks of the residue are the scalars $m_j/e$. A block triangular change of basis adding only higher-$m_i$ vectors to lower-$m_j$ vectors diagonalizes the residue, since distinct diagonal scalars have invertible differences. This change remains invertible after regularization, as the added entries acquire factors $w^{m_i-m_j}$ of positive order. Thus the two constructions are inverse, also on morphisms. All steps commute with parameter base change, including over nonreduced rings.

The inertia multiplicities are locally constant. For the recovered logarithmic bundle the conditions of degree zero and trivial splitting on the fibres are open, the latter by the vanishing of $H^0(E(-1))$ in degree zero. On this locus evaluation from the direct image identifies $E$ with a bundle pulled back from the parameter base. We may therefore apply the open complementarity and flag conditions and the normal form preceding Theorem~\ref{thm:spin-elliptic-fibres} in families. The normal form supplies a universal representative and leaves precisely the scalar changes of frame. It identifies an open substack of $\mathfrak L$ with
\[
                 \mathfrak U=\mathcal M\times B\mathbb G_m.
\]
There is no determinant framing. In a trivialization the trace residues already determine the determinant connection, since the difference of two such connection forms is a regular differential on $\PP^1$.

\paragraph{The scalar line in the Hitchin base.}
Put $\mathcal X'=\mathcal X^{(p)}$, write $X=x^{(p)}$, and let $\omega=\omega_{\mathcal X'}$. The full Hitchin base for rank four is $\mathcal A=\bigoplus_{j=1}^4 H^0(\mathcal X',\omega^{\otimes j})$. Define
\[
 s=X^2(X-1)\left(\frac{\dd X}{X(X-1)}\right)^4,\qquad
 \iota:\mathbb A^1\longrightarrow\mathcal A,\quad c\longmapsto(0,0,0,-cs).
\]
The coarse orders of $s$ are $-2,-3,-3$ at the three marks. Pullback to the root charts changes an order $h$ into $eh+4(e-1)$, giving $4,3,1$, respectively. Thus $s$ is a regular nonzero quartic differential on $\mathcal X'$. By Corollary~\ref{cor:rank4-spin-curvature} the de Rham Hitchin morphism on $\mathfrak U$ is $\iota\circ a$ on the $\mathcal M$ factor, with $a=a_{4,p}/4$. Indeed the identity on the unmarked line determines the regular coefficients everywhere. It holds on the universal chart because its coefficients are regular on the reduced scheme $\mathcal M$ and agree at every geometric point. Consequently this factorization holds scheme-theoretically. Since $\iota$ is a closed immersion, pulling back the open immersion $\mathfrak U\hookrightarrow\mathfrak L$ along the scalar line gives the same open chart over that line.

For $c\ne0$ the spectral stack $\mathcal S_c=\{\lambda^4=cs\}\subset\operatorname{Tot}(\omega)$ is finite flat over $\mathcal X'$ by its monic equation. It is integral. In the rational frame $\dd X/(X(X-1))$ the polynomial is $T^4-cX^2(X-1)$, Eisenstein at $X=1$, and flatness excludes additional components or nilpotents supported over the marks. In particular $\mathcal S_c$ is a proper tame Deligne--Mumford curve with a dense open scheme, given by the cover over the unmarked line. This last property ensures the generic scheme hypothesis in the Brauer vanishing used for the splitting theorem of \cite[Theorems 3.20 and 3.21]{GroechenigFlat}, as emphasized in \cite[Warning 6.17]{BarzLog}. After $z^4=c$ over $\mathbb G_m$, scaling $\lambda$ by $z^{-1}$ identifies this family with the constant family of $\mathcal S_1$.

\begin{theorem}[Smooth geometrically integral nonzero scalar fibres]\label{thm:spin-integral-fibres}
For all sufficiently large good $p$, the map $a:\mathcal M\to\mathbb A^1$ has geometrically integral generic fibre. Its restriction over $\mathbb G_m$ is smooth with nonempty geometrically integral fibres. Each geometric fibre over a nonzero scalar is an affine open subset of a smooth projective genus-one curve of $j$-invariant $1728$. On every such fibre the flag projection restricted to $\xi\ne0,-1$ is finite flat of degree $4p$ and induces a separable extension of function fields of degree $4p$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:exact-spin-flag-degree} gives $d_p>4$ for all sufficiently large $p$. Proposition~\ref{prop:spin-hitchin-components} therefore gives geometric integrality of the generic fibre.

The curve $\mathcal X$ is smooth, proper and tame with a dense open scheme. We apply the equivalence of the full de Rham and Higgs stacks \'etale locally over $\mathcal A$ from \cite[Theorem 3.29]{GroechenigFlat}, pulled back along $\iota$ over $\mathbb G_m$. This uses neither a stability comparison nor a choice of a splitting preserving degrees. On the Higgs side multiplication of the field by $z^{-1}$ for $z^4=c$ identifies the fibre over $\iota(c)$ with the fixed Higgs stack $\mathfrak H$ over $\iota(1)$, in families. Thus on an \'etale cover by smooth integral curves $T\to\mathbb G_m$ refining the fourth-root cover, we have an open immersion over $T$
\[
       \mathfrak U_T=(\mathcal M\times_{\mathbb A^1}T)\times B\mathbb G_m
             \ \hookrightarrow\ \mathfrak H\times_k T .
\]
Here one may use the splitting on the whole spectral curve, including its singularities, as in \cite[Lemma~3.27 and Corollary~3.28]{GroechenigFlat}. For clarity, the characteristic polynomial condition in this application can be checked even over nonreduced parameter schemes on the unmarked open. There the spectral cover is finite \'etale of degree four. After splitting it, the four orthogonal idempotents decompose the spectral module. On the Higgs side each summand has rank one, and on the direct image under relative Frobenius on the connection side each has rank $p$. The splitting module of the Azumaya algebra has rank $p$, so Morita equivalence identifies these rank conditions. The distinct eigenvalues on the unmarked open then give the prescribed characteristic polynomial. Equality extends over the marks by schematic density, which persists under parameter base change.

The source is smooth over $k$ since $T\to\mathbb A^1$ is \'etale. Choose a smooth atlas $V\to\mathfrak H$ locally of finite type over $k$. The inverse image of $\mathfrak U_T$ in $V\times T$ is a smooth open over $k$. At any closed point $(v,t)$ in this open, both the local dimension and the tangent dimension of $V\times T$ are the corresponding dimensions of $V$ at $v$ plus one. Thus $V$ is smooth at $v$. It follows that the projection of the open to $T$ is smooth at all closed points and hence everywhere. This proves smoothness of $\mathfrak U_T\to T$. Descent along the \'etale cover and passage to the smooth atlas of the scalar gerbe give smoothness of $a$ over $\mathbb G_m$.

Fix $t\in T(k)$. If the open fibre $(\mathfrak U_T)_t\subset\mathfrak H$ contained disjoint nonempty opens $W_1,W_2$, they would also be open in $\mathfrak H$. For each $i$ choose a $k$-point of $W_i$ and use it as a constant section over $T$. The section belongs to $\mathfrak U_T$ over an open neighborhood of $t$, hence at the generic point of $T$. Thus $(W_i\times T)\cap\mathfrak U_T$ give disjoint nonempty opens of the geometric generic fibre, contradicting its irreducibility. The factor $B\mathbb G_m$ does not change the underlying topological space of a geometric fibre. Nonemptiness follows by fixing any $\xi\ne0,-1$, since $a(\xi,\eta)-c$ then has degree $4p$ in $\eta$. Smoothness gives reducedness, and Theorem~\ref{thm:spin-elliptic-fibres} identifies the smooth completion of each geometric fibre over a nonzero scalar.

Finally the leading coefficient $-((\xi+1)^3/\xi^2)^p$ is a unit on the indicated flag base. Dividing by it gives a monic equation in $\eta$ and a quotient algebra free of rank $4p$ over the flag base. By Theorems~\ref{thm:rank6-dormant-multiplicity} and~\ref{thm:exact-spin-flag-degree}, $a=D_p^4N_p/4$ with $D_p\nmid N_p$ and $0<\deg_\eta D_p<p$. Hence $D_p\nmid\partial_\eta D_p$ and $\partial_\eta a$ has order exactly three along $D_p$. For every algebraically closed extension $\Omega/k$ and every $c\in\Omega^\times$, the polynomial $a-c$ is irreducible in $\Omega(\xi)[\eta]$ by the geometric integrality just proved. Its derivative $\partial_\eta a$ is independent of $c$, nonzero and of smaller $\eta$-degree. The two polynomials are coprime, proving separability for every nonzero scalar.
\end{proof}

\begin{theorem}[Exact spectral line-class degree]\label{thm:spin-exact-picard-degree}
The map $\alpha$ of Theorem~\ref{thm:spin-elliptic-fibres} is an isomorphism. Consequently the line-class map $\overline\gamma$ has degree exactly $p$ and, up to translations and this identification, is the dual Frobenius isogeny $F_Y^*$. It is separable for $p\equiv1\pmod4$ and purely inseparable for $p\equiv3\pmod4$.
\end{theorem}
\begin{proof}
Use the framed Cartier twist family and $\overline\gamma\alpha=F_Y^*$ of the earlier theorem. On its defined open, $\alpha$ is injective on geometric points: an isomorphism between two resulting chart connections preserves the chosen eigenline with its connection after pullback, and preserves its saturation at the boundary. The ratio is the regular Cartier line connection $F_Y^*(N_1\otimes N_2^{-1})$, so Cartier descent gives $N_1=N_2$. In particular a separable degree-$p$ twist map is impossible.

To exclude the purely inseparable alternative, choose local framings in the Picard family by trivializing the finite jet bundles at a general point. If a nonzero Picard tangent were killed by $\dd\alpha$, the chart parameter would be constant over its dual numbers; the normal form then identifies its connection with the constant family (the scalar torsor is trivial over the local Artin ring). The isomorphism preserves the chosen eigenline over $Y^\circ$ because the eigenvalues are distinct and fixed. It also preserves the line extended at the boundary: both extensions in the construction are subbundles with locally free quotient, and the composite of either into the quotient by the other vanishes after localization away from the boundary. Multiplication by the boundary parameter is injective on the locally free quotient over dual numbers, so the composite is zero already on the entire curve. The two inclusions yield equality. The extended line connections are thus isomorphic. Their ratio is a trivial Cartier connection, and relative Cartier descent, with Frobenius on the curve and identity on the dual-number base, makes the Picard tangent trivial. This is a contradiction. Thus $\alpha$ is separable and generically injective, hence degree one and an isomorphism of smooth projective curves. The degree identity proves the claim for $\overline\gamma$.

For $Y:y^2=w^3+w$, its Hasse coefficient is the coefficient of $w^{p-1}$ in $(w^3+w)^{(p-1)/2}$. It vanishes if $p\equiv3\pmod4$ and equals the nonzero binomial coefficient $\binom{(p-1)/2}{(p-1)/4}$ otherwise. Dual Frobenius is separable in the ordinary case and purely inseparable in the supersingular case. This proves the stated types.
\end{proof}

\subsection{The generic Jacobian and the central degeneration of the scalar fibration}\label{subsec:spin-central-degeneration}
The preceding geometric fibre theorem and the exact spectral line-class degree determine much more than the geometric $j$-invariant. In this subsection we deduce a uniform Jacobian over the scalar function field, identify the relatively minimal degeneration at zero, and identify the dormant divisor with its central component. In particular every remaining nilpotent component in the affine chart is geometrically rational. We use Theorems~\ref{thm:rank6-global-dormant}, \ref{thm:rank6-dormant-multiplicity}, \ref{thm:spin-kummer}, \ref{thm:spin-integral-fibres} and \ref{thm:spin-exact-picard-degree} as inputs.

\begin{theorem}[The Jacobian over the scalar function field]\label{thm:spin-generic-jacobian}
Let $k$ be algebraically closed of sufficiently good characteristic $p>7$, write $a=a_{4,p}/4$, and put $K=k(a)$. The geometric generic scalar fibre of the spin chart descends to a smooth proper genus-one curve $C/K$ as its smooth completion. Its Jacobian is $K$-isomorphic to
\begin{equation}\label{eq:spin-generic-jacobian}
 J_C:\quad V^2=U^3+a^3U.
\end{equation}
There is a $K$-morphism $C\to E_\epsilon$ of total degree $p$, where
\[
 E_\epsilon:\quad v^2=u^3+a^\epsilon u,
 \qquad \epsilon\in\{1,-1\},\quad \epsilon p\equiv-1\pmod4.
\]
The index of $C$ (the gcd of degrees of its closed points) therefore divides $p$. This does not assert that $C(K)$ is nonempty.
\end{theorem}
\begin{proof}
First address the imperfect scalar field. The generic affine fibre is smooth and geometrically integral by Theorem~\ref{thm:spin-integral-fibres}. Over $K_1=K(t)$, $t^4=a$, the spectral eigenvalue is labelled by $t y^p$ on the fixed elliptic cover $Y$. There is a point of the smooth affine fibre over some finite separable extension $K_2/K_1$ (closed separable points exist on a nonempty smooth variety). Use this point as the reference for the framed Picard twist construction of Theorem~\ref{thm:spin-elliptic-fibres}. That construction, including the finite jet framings at the boundary, is algebraic over $K_2$; the framing variety has a rational generic fibre over $J'=\Pic^0(Y^{(p)})_{K_2}$. Over a geometric field the rational twist map factors through $J'$, and the induced map has degree one by Theorem~\ref{thm:spin-exact-picard-degree}. The factorization descends to $K_2$: in the purely transcendental function field of the generic framing fibre, a rational function geometrically constant on that fibre belongs to the base function field. The resulting birational map over $K_2$ gives a smooth proper completion isomorphic to $J'$ there. The regular proper completion of the original generic affine curve remains regular under the finite separable extension $K_2/K$; uniqueness of the regular proper model of a function field of transcendence degree one over a field identifies its base change with $J'$. Smoothness descends. Thus $C$ is smooth proper over $K$, not merely a regular model with geometrically normalized genus one.

Use the saturated eigenline class $\Phi$ over $K_1$ of Theorem~\ref{thm:spin-kummer}. The origin at infinity of $Y:y^2=w^3+w$ is fixed by its cyclic group. The automorphism $t\mapsto it$ of $K_1/K$ acts on the coordinates of this class by
\[
 w(\Phi)\longmapsto i^{2\epsilon}w(\Phi),\qquad
 y(\Phi)\longmapsto i^\epsilon y(\Phi).
\]
Indeed the change of the labelled eigenvalue is compensated by the deck pullback $y\mapsto i^v y$, $vp\equiv1\pmod4$, and pullback of line classes acts by the inverse automorphism of $Y$ as in the proof of Theorem~\ref{thm:spin-kummer}. Consequently
\[
 W=t^{-2\epsilon}w(\Phi),\qquad H=t^{-\epsilon}y(\Phi)
\]
are rational functions over $K$. The elliptic equation becomes $H^2=a^\epsilon W^3+W$. Taking $u=a^\epsilon W$, $v=a^\epsilon H$ gives $v^2=u^3+a^\epsilon u$. These functions define the claimed rational map, which extends to a morphism between the smooth proper curves. After the separable scalar base change and then passage to a geometric field, it is the degree-$p$ line-class map of Theorem~\ref{thm:spin-exact-picard-degree}. Hence its total degree over $K$ is $p$.

The induced isogeny $J_C\to E_\epsilon$ is geometrically the dual Frobenius isogeny, up to the isomorphisms and translations in that theorem. Its dual is therefore purely inseparable of degree $p$ (in both the ordinary and supersingular cases). A purely inseparable degree-$p$ morphism of smooth geometrically integral curves over $K$ factors through relative Frobenius over $K$: the target subfield is precisely the field generated by $K$ and the $p$th powers in the source function field. The dual isogeny thus identifies $J_C$ with $E_\epsilon^{(p/K)}$, whose coefficient in the displayed Weierstrass form is $a^{\epsilon p}$. Since $\epsilon p\equiv3\pmod4$, a $K$-rational scaling of the two Weierstrass coordinates yields \eqref{eq:spin-generic-jacobian}. Pullback of the origin of $E_\epsilon$ gives a $K$-rational effective divisor of degree $p$ on $C$, proving the index assertion.
\end{proof}

For comparison, the affine $E_7$ quotient in the Higgs setting has a fibre of type $\mathrm{III}^*$ with central multiplicity four and, after contraction at infinity, a fibre of type $\mathrm{III}$ \cite[Lemma~6.13]{HuangHitchin}. We must identify which valuation of the connection chart gives the central component and distinguish the model of the Jacobian from that of its torsor at infinity.

\begin{theorem}[The central $\mathrm{III}^*$ degeneration and the dormant component]\label{thm:spin-central-IIIstar}
Let $K_0=k((a))$. The curve $C$ of Theorem~\ref{thm:spin-generic-jacobian} has a $K_0$-point and is isomorphic over $K_0$ to its Jacobian. Its relatively minimal regular proper model over $k[[a]]$ has a fibre at zero of Kodaira type $\mathrm{III}^*$: a central rational component of multiplicity four, two chains of successive multiplicities $3,2,1$, and one component of multiplicity two attached directly to the centre. All eight components have self-intersection $-2$ in this minimal model (Figure~\ref{fig:IIIstar}). The Jacobian has Kodaira type $\mathrm{III}$ at $a=\infty$ and good reduction at each finite nonzero scalar.

The valuation of the zero-curvature divisor $\mathcal D_p$ in the original chart is exactly the valuation of the multiplicity-four central component of this local minimal model. In particular this component is not merely an exceptional curve introduced by a further blowup. Every irreducible component of $a=0$ in the original chart, including each non-dormant nilpotent component, has geometrically rational smooth projective model.
\end{theorem}
\begin{proof}
Choose a smooth geometric point of $\mathcal D_p$ outside the other zero-scalar components. At such a point the surface is regular and $a=u^4 h$, with $u$ a local equation of the dormant divisor and $h$ a unit, by Theorem~\ref{thm:rank6-dormant-multiplicity}. In the completed two-variable local ring, restrict to a smooth transversal and absorb a fourth root of the unit in its parameter. This gives a point on the generic fibre over $k((t))$ with $a=t^4$. Its pushforward is a zero-cycle of degree four over $K_0$. The divisor of degree $p$ in Theorem~\ref{thm:spin-generic-jacobian} supplies a second zero-cycle. Their integer combination gives a divisor of degree one since $p$ is odd. On a smooth proper genus-one curve, Riemann--Roch makes any degree-one divisor linearly equivalent to an effective degree-one divisor. It follows that $C(K_0)\ne\varnothing$. The same local triviality at each finite nonzero scalar follows directly from the smooth nonempty fibre in Theorem~\ref{thm:spin-integral-fibres} by formal smoothness over its complete local ring. The local obstruction at infinity will be proved in Theorem~\ref{thm:spin-index-p}.

For the model at zero, use the equation \eqref{eq:spin-generic-jacobian}. On the tame base change $a=t^4$, put $U=t^6 w$, $V=t^9 y$. The good model is the constant elliptic curve $y^2=w^3+w$ over $k[[t]]$. The descent group acts by
\[
 (t,w,y)\longmapsto(it,-w,-iy).
\]
The quotient special curve is a projective line and at its generic point the base parameter has valuation four. There are two fixed points of order four on the elliptic fibre (the origin and $(0,0)$), and one orbit of two further fixed points of order two. At a full fixed point the action on the two local parameters has weights $(1,-1)$ modulo four: the invariant differential $\dd w/(2y)$ is multiplied by $-i$. The quotient has an $A_3$ singularity there, with local invariants $t^4,z^4,tz$ and equation $AB=C^4$. Its resolution consists of three $(-2)$-curves; the valuations of $A=t^4$ on the successive exceptional curves, from the centre outward, are $3,2,1$. For instance these follow from the subdivision by the rays $(j/4,(4-j)/4)$, $j=1,2,3$, in the quotient lattice $\ZZ^2+\frac14(1,-1)\ZZ$. The order-two orbit gives an $A_1$ singularity and a single $(-2)$-curve of multiplicity two, because the base parameter is the square of the order-two invariant $t^2$. The central curve has self-intersection $-(3+3+2)/4=-2$, by intersecting the full special fibre with it. Thus the resolution is relatively minimal and gives precisely the stated $\mathrm{III}^*$ configuration. Equivalently the minimal discriminant has order nine at zero. At infinity the equation, in $b=1/a$, becomes $V_1^2=U_1^3+bU_1$ after $U=b^{-2}U_1$, $V=b^{-3}V_1$. Its minimal discriminant has order three and its reduction is type $\mathrm{III}$ by the usual Kodaira--N\'eron classification in residue characteristic greater than three. At nonzero finite values the discriminant is a unit.

It remains important to identify the actual dormant valuation. At the generic point of $\mathcal D_p$ let $u_0$ be any uniformizer and $\tau$ its Cartier flag coordinate. We claim that
\begin{equation}\label{eq:spin-central-kummer-class}
 \left[\overline{a/u_0^4}\right]
 =\left[-\frac{(\tau+1)^3}{\tau^2}\right]
 \quad\text{in } k(\tau)^\times/k(\tau)^{\times4}.
\end{equation}
Indeed the transverse curvature differential at the generic dormant point is the Frobenius pullback of a nonzero Higgs field on its Cartier bundle, by Lemma~\ref{lem:dormant-global-tangent}. The latter one-dimensional Higgs space has, in the generic flag model of Theorem~\ref{thm:rank6-global-dormant}, the generator of \eqref{eq:vertical-higgs-polynomial} with flag coordinate $\tau$, as used in the proof of Theorem~\ref{thm:rank6-dormant-multiplicity}. Its quartic scalar after dividing by four is $-(\tau+1)^3/\tau^2$. Changing the transverse normal coordinate or the Higgs generator multiplies this coefficient by a fourth power. This calculation is over the generic parameter field: the Cartier Frobenius is relative on the spatial curve with identity on the parameter, so it does not take an extra $p$th power of $\tau$. One can compare the generic Cartier flag model after extending the parameter field; any two isomorphisms with that model differ by a scalar, by stability. The adjoint comparison and its one-dimensional Higgs generator therefore descend to the generic parameter field. The leading quartic coefficient proves \eqref{eq:spin-central-kummer-class}.

The normalization of the tame scalar base change $t^4=a$ consequently has, over the dormant valuation, exactly one unramified extension of that valuation, with residue function field
\begin{equation}\label{eq:spin-dormant-residue-cover}
 k(\tau,z),\qquad z^4=-\frac{(\tau+1)^3}{\tau^2}.
\end{equation}
This follows by adjoining $t/u_0$; the residue polynomial is irreducible because its defining function has an odd valuation at $\tau=-1$ and $k$ contains $\mu_4$. Its smooth projective model is elliptic: the inertia orders at $-1,0,\infty$ are $4,2,4$, respectively, and Riemann--Hurwitz gives genus one. Explicitly $R=-\tau$, $S=(\tau+1)/z$ give $S^4=R^2(R-1)$, the fixed elliptic curve of \eqref{eq:rank6-fixed-elliptic-spectral-cover}.

After completing at zero and making the same tame base change, the generic curve has the good model just constructed. In a regular proper model of a genus-one curve with good reduction over an algebraically closed residue field, the only vertical divisorial valuation with positive-genus residue curve is the good elliptic special fibre. To see this, take the centre of the valuation on the smooth proper model. If it is the generic point of the special fibre the valuations agree. Otherwise it is a closed point, and resolving that divisorial valuation by point blowups of the regular surface gives a rational exceptional residue curve. This applies to the valuation above $\mathcal D_p$: one may first compactify the original chart and resolve the rational map to the scalar line, then take the complete local base change and its normalization. The open regular chart retains its divisors and their residue fields in this construction. By \eqref{eq:spin-dormant-residue-cover} that extended valuation has genus one, so it must be the good elliptic special fibre. Its restriction to the original function field is exactly the centre valuation of the cyclic quotient model. This proves the claimed identification in the $\mathrm{III}^*$ fibre.

Finally compactify the chart and resolve its scalar map, retaining the original affine open. Every vertical component over zero is a divisorial valuation of the local genus-one function field. On the relatively minimal regular proper model it either has centre the generic point of one of the eight rational components or is exceptional over a closed point. In the latter case point blowups again give rational residue curves. Thus every such component has rational normalization. This argument does not assume that all components of the minimal model meet the original chart or that the chart is already relatively minimal.
\end{proof}

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(128,33)
\put(4,12){\line(1,0){120}}
\put(64,12){\line(0,1){16}}
\multiput(4,12)(20,0){7}{\circle*{2.2}}
\put(64,28){\circle*{2.2}}
\put(64,28){\makebox(0,0)[l]{\hspace{2mm}$2$}}
\put(4,7){\makebox(0,0){$1$}}
\put(24,7){\makebox(0,0){$2$}}
\put(44,7){\makebox(0,0){$3$}}
\put(64,7){\makebox(0,0){$4$}}
\put(84,7){\makebox(0,0){$3$}}
\put(104,7){\makebox(0,0){$2$}}
\put(124,7){\makebox(0,0){$1$}}
\put(64,12){\circle{5}}
\put(64,1){\makebox(0,0){$D$}}
\end{picture}
\caption{The dual graph of the $\mathrm{III}^*$ fibre, with component multiplicities. The circled central component $D$ represents the dormant valuation in the minimal model.}
\label{fig:IIIstar}
\end{figure}

\begin{corollary}[Intersection congruences along the dormant divisor]\label{cor:spin-central-intersections}
Write $a=D_p^4N_p/4$ as before. At a point of the smooth dormant chart, with parameter $\tau$, the local order on $\mathcal D_p$ of the restriction of $N_p$ satisfies
\[
 \ord_\tau(N_p|_{\mathcal D_p})\equiv
 \begin{cases}
 3\pmod4,&\tau=-1\text{ or }\infty,\\
 2\pmod4,&\tau=0,\\
 0\pmod4,&\text{otherwise}.
 \end{cases}
\]
In particular, whenever any of the three indicated flag values belongs to the affine dormant chart, it lies on another zero-scalar component as well; the sum of the corresponding intersection multiplicities weighted by their scalar multiplicities is congruent to $3,2,3$ at $-1,0,\infty$, respectively. This asserts a congruence, not that all those flag values occur in the chart or that the three local intersection numbers attain their least possible representatives.
\end{corollary}
\begin{proof}
Since the global principal equation of the smooth divisor is a local uniformizer along it, \eqref{eq:spin-central-kummer-class} applies to $u_0=D_p$. The constant four is a fourth power in $k$. The orders of the indicated rational function are $3,-2,-1$ at $-1,0,\infty$ and zero elsewhere. The restriction of the residual factor is a nonzero regular function on the affine dormant curve; its order is nonnegative wherever the point belongs to the chart. The factorization of its restriction into local equations of other components computes the weighted intersection number. This proves the assertion, including its qualification at missing boundary points.
\end{proof}

\begin{corollary}[Scalar variation on fixed arithmetic curves]\label{cor:spin-positive-genus-nonnilpotence}
Let $B$ be a fixed geometrically integral arithmetic curve in the rank-six chart. At every sufficiently good finite place of its field of definition, if the scalar $a$ is constant on the reduction of $B$, then it is zero. If the smooth projective model of $B$ has positive genus, $a$ is nonconstant at every such place, including when the model is elliptic of $j$-invariant $1728$. In this case the generic curvature of the reduced family is nonnilpotent and the rank-four differential module is irreducible over the geometric rational function field in the spatial variable.
\end{corollary}
\begin{proof}
Take the closure of $B$ in $\mathcal M$ and choose a nonzero Laurent equation $b(\xi,\eta)$ for it over the number field. Put $m_B=\deg_\eta b$. After excluding finitely many places, the reduction is geometrically integral, the reduction of $b$ is nonzero, and a smooth proper model and its birational identification spread out with unchanged genus. We may also assume $4p>m_B$.

Work over the algebraic closure of the residue field. If $a$ had a nonzero constant value $c$ on the reduced curve, its closure would be a closed curve in the integral fibre $V(a-c)$ of Theorem~\ref{thm:spin-integral-fibres}. The two curves would coincide. In the Laurent polynomial ring $a-c$ would then divide the reduction of $b$, contradicting $\deg_\eta(a-c)=4p>m_B$. This removes the possible elliptic exception in Corollary~\ref{cor:spin-fixed-curve-spectral}.

If the scalar were identically zero, the reduced curve would be an irreducible component of the zero fibre. Theorem~\ref{thm:spin-central-IIIstar} gives genus zero for every such component, which excludes this possibility for a positive-genus model. The last assertions follow from Corollary~\ref{cor:rank4-spin-curvature} and Lemma~\ref{lem:spin-rational-irreducibility} at the generic point of the reduced curve.
\end{proof}

\section{The Halphen surface and explicit torsor models}\label{sec:halphen}
\subsection{Global index and the flag pencil}\label{subsec:spin-halphen}
The local result of the preceding subsection does not determine the torsor over the scalar function field. We determine its index from the opposite boundary, $\eta=\infty$, rather than from the dormant divisor. We then relate the relatively minimal model to the original flag pencil. We use Theorems~\ref{thm:spin-integral-fibres}, \ref{thm:spin-generic-jacobian} and \ref{thm:spin-central-IIIstar}. The explicit special-line calculation below, in contrast, uses only the spin matrix and its quartic identity.

\begin{theorem}[Exact index and nonsplitting at infinity]\label{thm:spin-index-p}
Let $k$ be algebraically closed of sufficiently good characteristic $p>7$, $a=a_{4,p}/4$, $K=k(a)$, and $C/K$ the smooth proper generic scalar fibre. Then
\[
 \operatorname{ind}(C)=p,\qquad C(k((a^{-1})))=\varnothing.
\]
The local index at infinity is also $p$. In particular $C(K)=\varnothing$; the elliptic curve $V^2=U^3+a^3U$ is its Jacobian, not its generic fibre over $K$. The torsor becomes trivial over the completion at every finite scalar value.
\end{theorem}
\begin{proof}
Let $h(\xi)=-(\xi+1)^3/\xi^2$. By the highest-coefficient calculation used in Theorem~\ref{thm:rank6-dormant-multiplicity}, $a$ has degree $4p$ in $\eta$ and leading coefficient $h^p$. Put $z=1/\eta$, $b=1/a$. At the generic point of the divisor $z=0$ in the parameter product surface one therefore has $b=z^{4p}(h^{-p}+O(z))$. Make the tame extension $s^4=b$ of the scalar local field. The integral unit $s/z^p$ has fourth power with residue $h^{-p}$. The polynomial $T^4-h^{-p}$ over $k(\xi)$ is irreducible: its defining element has an odd valuation at $\xi=-1$, and $k$ contains the fourth roots of unity. Its derivative is nonzero. Thus the extension of the completed divisor valuation is unramified, with residue field
\[
 k(\xi,q),\qquad q^4=h^{-p}.
\]
Since $\gcd(p,4)=1$ this field equals $k(\xi,q_0)$ with $q_0^4=h^{-1}$ (use Bezout exponents). This is a degree-four cover of the flag line with inertia orders $2,4,4$ at $0,-1,\infty$ and no other ramification. Its smooth completion has genus one by tame Riemann--Hurwitz. For instance $R=-\xi$ and $S=(\xi+1)q_0$ give $S^4=R^2(R-1)$, the fixed elliptic function field of Corollary~\ref{cor:rank6-cm-cover}. The normalized valuation satisfies $v(z)=1$ and $v(s)=p$.

Suppose that $C$ had a point over $k((b))$. Its base change over $k((s))$ would then be isomorphic to the Jacobian. In the equation $V_1^2=U_1^3+b U_1$ of the preceding subsection, substitute $b=s^4$, $U_1=s^2 w$, $V_1=s^3 y$ to obtain the good constant elliptic model $y^2=w^3+w$ over $k[[s]]$. The divisor valuation constructed above restricts to a valuation on the function field of the completed base change: the complete valued field at $z=0$ after adjoining the unit root contains $k((s))$ via the convergent formal substitution. Its residue field contains $k(\xi,q)$ and is contained in the same residue field, and its value group contains $v(z)=1$. In particular it is a vertical divisorial valuation with residue curve of genus one and $v(s)=p$. As in the proof of Theorem~\ref{thm:spin-central-IIIstar}, on a smooth proper elliptic model over a complete DVR with algebraically closed residue field the only vertical divisorial valuation with positive-genus residue curve is that of the original smooth special fibre; all others arise from point blowups and have rational residue curves. The special-fibre valuation has $v(s)=1$. This contradiction proves local nonsplitting. The global index divides $p$ by the degree-$p$ map in Theorem~\ref{thm:spin-generic-jacobian}, as does the local index. Index one on a smooth proper genus-one curve implies a rational point: an integral divisor of degree one obtained from closed points has a nonzero section by Riemann--Roch. Both indices must therefore be $p$. At zero the local point was proved in Theorem~\ref{thm:spin-central-IIIstar}; at each nonzero finite scalar there is a smooth point in the affine fibre by Theorem~\ref{thm:spin-integral-fibres}, which lifts by formal smoothness to a point over the corresponding complete local field.
\end{proof}

\begin{theorem}[Global Halphen model and the two flag base points]\label{thm:spin-halphen-model}
Let $S_p\to\PP^1_a$ denote the relatively minimal regular proper model of the rational parameter surface with its scalar fibration. It is a rational Halphen surface of index $p$. Its only multiple fibre is $p\,\mathrm{III}$ at $a=\infty$; at zero its fibre is the nonmultiple $\mathrm{III}^*$ of Theorem~\ref{thm:spin-central-IIIstar}, and all other fibres are smooth. If $F$ is a general fibre and $F_\infty^0$ is the reduced divisor of the fibre at infinity, then
\[
 F\sim pF_\infty^0\sim -pK_{S_p},\qquad F_\infty^0\sim-K_{S_p}.
\]
The original flag function $\xi$ on $S_p$ defines a rational pencil whose general member $H$ is a smooth rational curve, with
\begin{equation}\label{eq:spin-halphen-H}
 H\cdot F=4p,\qquad K_{S_p}\cdot H=-4,\qquad H^2=2.
\end{equation}
Its only base points are two successive simple points over the tangency of the two components of the multiple type-$\mathrm{III}$ fibre. Blowing up that tangency and then the triple point of the strict transforms and the first exceptional curve resolves the flag pencil. The second exceptional curve has scalar pole multiplicity $4p$ and is the valuation of the original $\eta=\infty$ divisor. In particular the flag function is a morphism on a neighborhood of the entire zero fibre in the relatively minimal model.
\end{theorem}
\begin{proof}
Resolve the scalar pencil on $\PP^1_\xi\times\PP^1_\eta$ to a smooth rational surface $T$ by point blowups and contract vertical exceptional curves to the relatively minimal model $S_p$. These are morphisms over the scalar line on $T$. The standard theory of rational genus-one surfaces \cite[Section 2.1 and Lemma 2.2]{DolgachevMartinHalphen} gives at most one multiple fibre, which is cohomologically tame, and its primitive fibre divisor is anticanonical. The local nonsplitting of Theorem~\ref{thm:spin-index-p} identifies the multiple fibre at infinity. To see that its multiplicity $m$ equals the global index, write $F\sim mF_0$ and $K_{S_p}\sim-F_0$, where $F_0$ is the primitive fibre divisor, by the same theory. All horizontal curve degrees are divisible by $m$. Conversely, a relatively minimal rational genus-one surface has a $(-1)$-curve (for instance from its Halphen presentation as a blowup of the plane); adjunction gives $K_{S_p}\cdot E=-1$ for such a curve, so $F\cdot E=m$. Thus the index is $m$, and Theorem~\ref{thm:spin-index-p} gives $m=p$. Over the completions at every finite scalar the torsor splits, so the relatively minimal regular local model is that of the Jacobian. In particular the zero fibre has type $\mathrm{III}^*$ and all other finite fibres are smooth. In characteristic greater than three, the list in \cite[Lemma 2.3 and Table 1]{DolgachevMartinHalphen} for a rational genus-one surface with a $\mathrm{III}^*$ fibre has exactly one possibility with just one other singular fibre: type $\mathrm{III}$. Thus the normalized fibre at infinity is of type $\mathrm{III}$. This proves the assertions about the scalar pencil, including the Halphen index and the equivalences of divisor classes. Here ``tame'' refers to cohomological flatness of the genus-one fibration, not to a prime-to-$p$ multiplicity.

Choose a general fibre $H_T$ of the morphism $\xi:T\to\PP^1$. It is the strict transform of a general vertical line in the original product and is a smooth projective line of self-intersection zero. It avoids the finitely many centers of blowups of the original product, and meets the strict transform $B$ of the divisor $\eta=\infty$ once and transversely. Its scalar map has degree $4p$ by the leading coefficient of $a$. Its image $H$ on $S_p$ is an integral rational curve and has $F\cdot H=4p$, so $K_{S_p}\cdot H=-4$. Factor $T\to S_p$ into point blowups in reverse order. At each blowup let $m_i$ be the multiplicity of the current strict transform of a general $H$ at the center, or zero if it does not pass through it. The canonical divisor formula and adjunction on $H_T$ give
\[
 -2=K_T\cdot H_T=K_{S_p}\cdot H+\sum_i m_i=-4+\sum_i m_i.
\]
Thus $\sum_i m_i=2$.

The pole multiplicity of $B$ is $4p$, whereas both components of the normalized type-$\mathrm{III}$ fibre have multiplicity $p$ in the full fibre. Consequently $B$ must be exceptional over $S_p$. Consider the chain of blowup centers producing its divisorial valuation. Because a general $H_T$ meets $B$, each blowup in this chain has its center on the corresponding strict transform of $H$; all such centers have $m_i\ge1$. The first exceptional curve over $S_p$ has multiplicity at most $2p$. Thus $B$ requires at least two blowups in its chain. By the displayed sum there are exactly two such centers, each of multiplicity one, and all remaining centers have $m_i=0$. To achieve coefficient $4p$ the first center must be the tangency of the two multiplicity-$p$ curves. In local smooth coordinates $(u,v)$ the two curves have equations $v=0$ and $v=u^2 h(u)$ with $h(0)\ne0$. In the blowup chart $v=us$ their strict transforms have equations $s=0$ and $s=u h(u)$, and the first exceptional curve has equation $u=0$. These three curves meet at one point with distinct tangent directions. At the second blowup only that point can produce multiplicity $p+p+2p=4p$. This proves the assertion about the two centers and identifies $B$ (Figure~\ref{fig:flag-blowups}). In particular no additional base point of the rational flag pencil is possible: any base point resolved by a blowup must belong to a general member before the blowup. The self-intersection formula now gives $H^2=H_T^2+\sum m_i^2=2$. The arithmetic genus of $H$ is $1+(2-4)/2=0$ by adjunction, hence it is smooth. This also proves that the rational flag map is defined away from the two indicated centers, in particular over zero.
\end{proof}

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(150,39)
\put(22,20){\line(1,0){21}}
\put(1,20){\line(1,0){21}}
\qbezier(2,34)(22,6)(42,34)
\put(22,20){\circle*{1.8}}
\put(22,11){\makebox(0,0){$p,\ p$}}
\put(22,3){\makebox(0,0){Tangency}}
\put(46,21){\vector(1,0){11}}
\put(64,9){\line(1,1){22}}
\put(64,20){\line(1,0){22}}
\put(75,9){\line(0,1){22}}
\put(75,20){\circle*{1.8}}
\put(63,32){\makebox(0,0)[l]{$p$}}
\put(86,20){\makebox(0,0)[l]{\,$p$}}
\put(75,7){\makebox(0,0){$2p$}}
\put(75,3){\makebox(0,0){Triple point}}
\put(93,21){\vector(1,0){10}}
\put(128,20){\circle{18}}
\put(119,20){\line(-1,0){13}}
\put(137,20){\line(1,0){12}}
\put(128,29){\line(0,1){8}}
\put(128,20){\makebox(0,0){$4p$}}
\put(109,24){\makebox(0,0){$p$}}
\put(144,24){\makebox(0,0){$p$}}
\put(134,35){\makebox(0,0)[l]{$2p$}}
\put(128,3){\makebox(0,0){Resolved pencil}}
\end{picture}
\caption{The two successive blowups at infinity. The multiplicities of the two exceptional curves are $2p$ and $4p$. The last exceptional curve represents the original $\eta=\infty$ valuation. The drawing records the local incidence and multiplicity data, not the entire fibre.}
\label{fig:flag-blowups}
\end{figure}

\begin{corollary}[A bounded factorization of the nilpotent equation]\label{cor:spin-halphen-degrees}
Label the zero fibre on $S_p$ by its central component $D$, its two length-three arms $E_{\pm,1},E_{\pm,2},E_{\pm,3}$ (from the centre outward), and its short arm $E_0$. Put $e_{\pm,j}=H\cdot E_{\pm,j}$ and $e_0=H\cdot E_0$. These are nonnegative integers and
\begin{equation}\label{eq:spin-halphen-degree-budget}
 4d_p+3(e_{+,1}+e_{-,1})+2(e_{+,2}+e_{-,2}+e_0)+e_{+,3}+e_{-,3}=4p.
\end{equation}
Here $d_p=H\cdot D$ is the original dormant projection degree. Over the rational flag function field $k(\xi)$, the polynomial $N_p$ in $a_{4,p}=D_p^4N_p$ has at most seven distinct irreducible factors of positive $\eta$-degree. More precisely, each arm component with positive intersection number $e$ gives exactly one irreducible factor of degree $e$, with multiplicity $3,2,$ or $1$ according to its fibre multiplicity. Thus at most two factors have multiplicity three, at most three have multiplicity two, and at most two have multiplicity one. Zero intersection numbers correspond to missing factors in $k(\xi)[\eta]$. No assertion is made here about components supported on special constant flag values.
\end{corollary}
\begin{proof}
The central valuation is the dormant divisor by Theorem~\ref{thm:spin-central-IIIstar}. All blowups of $S_p$ over zero avoid a general $H$, by Theorem~\ref{thm:spin-halphen-model}; thus their exceptional curves have zero flag degree. A minimal zero-fibre component meeting a general $H$ meets it at points retained in the original parameter chart: on $T$ the general flag line maps isomorphically to the original vertical line, and its only point outside the chart is $\eta=\infty$, above scalar infinity. This proves that exactly the minimal components with positive flag degree appear as positive-degree factors; conversely no additional exceptional component over zero can dominate the flag line. Their multiplicities in the original scalar equation agree with their valuations on $S_p$. Since the flag map has no base point over zero, its degree on each component is its intersection with $H$, including inseparable degree. The degree on $D$ is $d_p$ by Theorem~\ref{thm:rank6-dormant-multiplicity}. Intersecting the entire multiplicity-weighted zero fibre with $H$ proves \eqref{eq:spin-halphen-degree-budget}, and gives the claimed precise multiplicities of the factors over $k(\xi)$. Factorizations over the original Laurent polynomial ring may also contain flag-vertical factors, which become units in $k(\xi)$.
\end{proof}

\begin{corollary}[Pole divisibility and degree classes]\label{cor:spin-halphen-poles}
For every integral curve in the parameter surface on which the scalar $a$ is nonconstant, each pole order of $a$ on the smooth proper normalization of that curve is divisible by $p$. In particular its total degree to the scalar line is a positive multiple of $p$. Moreover
\[
 J_p(k(a))=\{O,(0,0)\}\simeq\ZZ/2\ZZ.
\]
Every divisor on $C$ defined over $k(a)$ has degree in $p\ZZ$; for each such degree the isomorphism classes of line bundles of that degree defined over $k(a)$ consist of precisely two elements.
\end{corollary}
\begin{proof}
The rational map from the smooth proper normalization of the curve to the projective model $S_p$ extends to a morphism by properness. Its scalar pole divisor is the pullback of $pF_\infty^0$, proving the first assertion. On making the base change $t^4=a$, the Jacobian is the constant curve $y^2=w^3+w$ by the coordinate scaling in Theorem~\ref{thm:spin-central-IIIstar}. Every rational point over $k(t)$ is constant, since any rational map $\PP^1_t\dashrightarrow Y$ extends and is constant (also in positive characteristic, by L\"uroth's theorem). Descent to $k(a)$ imposes invariance under $(w,y)\mapsto(-w,-iy)$, whose fixed points are precisely the origin and $(0,0)$. This proves the group assertion. The index gives divisibility of degrees, and the degree-$p$ divisor in Theorem~\ref{thm:spin-generic-jacobian} gives existence in all degrees divisible by $p$ by tensor powers and duals. The set of line bundles of each such degree is a torsor under the degree-zero Picard group. This latter group is $J_p(k(a))$ because the Brauer group of $k(a)$ is zero by Tsen's theorem. Hence it has two elements.
\end{proof}

\begin{corollary}[An explicit minimal multisection at the exceptional flag]\label{thm:spin-exceptional-degree}
The line $\xi=-1$ is a rational multisection of total degree $p$ of the scalar fibration, and this degree is minimal. No separability assertion is made.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:spin-exceptional-scalar} gives the total degree, and Theorem~\ref{thm:spin-index-p} gives minimality.
\end{proof}

\begin{corollary}[No flag-vertical components]\label{cor:spin-no-vertical}
In the affine chart $\mathcal M=\mathbb G_m\times\mathbb A^1$, the complete zero-scalar fibre has at most eight geometrically irreducible components, including the dormant one. All other components occur with multiplicities among the seven arm multiplicities of Corollary~\ref{cor:spin-halphen-degrees}. There are no additional components at fixed flag values.
\end{corollary}
\begin{proof}
Any component not dominating the flag line would be the entire line $\xi=c\in k^\times$. For $c\ne-1$ the highest coefficient $h(c)^p$ of $a(c,\eta)$ is nonzero. For $c=-1$ Lemma~\ref{lem:spin-exceptional-scalar} proves that the specialized polynomial has degree $p$. In neither case is the whole line zero-scalar. The result now follows from Corollary~\ref{cor:spin-halphen-degrees}.
\end{proof}

\subsection{Explicit splitting torsors and the ruled surface after Kummer base change}\label{subsec:spin-explicit-torsor}
The preceding index and Halphen results leave open the actual class of the scalar torsor. We determine that class up to a nonzero rescaling of the scalar parameter. In particular, the degree-$p$ splitting torsor has a linear Artin--Schreier equation in ordinary characteristic and a linear height-one equation in supersingular characteristic. The arguments in this subsection take Theorems~\ref{thm:spin-generic-jacobian}, \ref{thm:spin-central-IIIstar}, \ref{thm:spin-index-p}, and \ref{thm:spin-halphen-model} as inputs.

Let $k$ be algebraically closed of sufficiently good characteristic $p>7$. Write $a=a_{4,p}/4$, $K=k(a)$, and $K_1=k(t)$ with $t^4=a$. Use $C/K$ for the smooth proper generic scalar fibre. The line-class map of Theorem~\ref{thm:spin-generic-jacobian} becomes, after this base change, a map
\[
 \gamma_1:C_{K_1}\longrightarrow E_0,
\]
where $E_0/k$ is the constant elliptic curve $y^2=w^3+w$, considered over $K_1$. Its induced isogeny of Jacobians is, up to constant isomorphisms, the dual Frobenius $\phi:E_1\to E_0$, with $E_1=E_0^{(p)}$; in particular $E_1$ is also geometrically the curve of $j=1728$. The constancy of the isogeny follows either from the explicit descent in that theorem or from rigidity for homomorphisms between constant elliptic curves. Put $G=\ker\phi$. Over $k$, $G\simeq\ZZ/p\ZZ$ in the ordinary case $p\equiv1\pmod4$ and $G\simeq\alpha_p$ in the supersingular case $p\equiv3\pmod4$. We fix such an identification with a subgroup of $\mathbb G_a$.

\begin{lemma}[A polynomial splitting class]\label{lem:spin-splitting-polynomial}
The degree-$p$ scheme $T=\gamma_1^{-1}(O)$ is a nontrivial $G$-torsor over $K_1$. The curve $C_{K_1}$ is its contracted product with $E_1$. For some polynomial $f\in k[t]$ of degree $d>0$, with $p\nmid d$, the equations for $T$ can be taken to be
\[
 z^p-z=f(t)\quad(p\equiv1\pmod4),\qquad
 z^p=f(t)\quad(p\equiv3\pmod4).
\]
The constant term of $f$ may be removed, and no positive exponent divisible by $p$ need occur. In the ordinary case the smooth proper completion of $T$ has just one point above infinity, of ramification index $p$.
\end{lemma}
\begin{proof}
The isogeny $\phi$ makes each fibre of $\gamma_1$ a torsor under $G$. Translation on $C$ by its Jacobian identifies $C_{K_1}$ with the contracted product: after choosing a point of $T$, the map is translation from the Jacobian, and changing that point acts by $G$. The torsor cannot be trivial because a $K_1$-point of $C$ would give a zero-cycle of degree four on $C/K$, contrary to index $p$. The Artin--Schreier and Frobenius exact sequences on the fppf site identify its class with an element of $k(t)/(F-1)k(t)$ or $k(t)/k(t)^p$, respectively.

At each finite $t_0$ the curve $C$ has a point over $k((t-t_0))$, by the local splitting assertions of Theorem~\ref{thm:spin-index-p} and scalar base change. After choosing such a point, the fibre defining $T$ is the preimage under the constant isogeny $\phi$ of a point of $E_0(k((t-t_0)))$. This point extends to $k[[t-t_0]]$ by properness, so the torsor class extends over the DVR. The corresponding local class has an integral representative, since $H^1(\operatorname{Spec} k[[u]],\mathbb G_a)=0$ and the two exact sequences apply also over this ring. Over the algebraically closed residue field the integral Artin--Schreier class is in fact trivial, by Hensel's lemma.

Use partial fractions over $k$ to remove pole terms of order divisible by $p$, subtracting $(F-1)g$ or $g^p$ for rational $g$, respectively. A remaining finite pole of order not divisible by $p$ cannot be changed to an integral representative in the local field: the pole order of a nonintegral $(F-1)g$ or $g^p$ is a multiple of $p$. There are therefore no remaining finite poles. The same reductions of the polynomial part remove exponents divisible by $p$ and remove the constant term. Nontriviality implies a positive remaining degree. In the ordinary case a valuation above infinity in $z^p-z=f(t)$ has $v(z)<0$ and $pv(z)=-d e$, where $e$ is its ramification index over the pole of $t$. Since $p\nmid d$, $p\mid e$, giving total ramification and uniqueness.
\end{proof}

\begin{lemma}[Canonical divisor after the tame scalar base change]\label{lem:spin-tame-canonical}
Suppose $U$ is a smooth proper surface over $k$ with function field $k(C_{K_1})$, fibred over $\PP^1_t$, whose finite reduced fibres are smooth genus-one curves of multiplicity one and whose infinity fibre is $pM$, with $M$ a smooth genus-one curve. Then
\[
 K_U\sim-2M.
\]
\end{lemma}
\begin{proof}
On the relatively minimal surface $S_p$ of Theorem~\ref{thm:spin-halphen-model}, choose a nonzero rational two-form $\omega$ with divisor $-F_\infty^0$. The two-form has order zero along the central zero-fibre divisor $D$. The Kummer extension above $D$ described in Theorem~\ref{thm:spin-central-IIIstar} has ramification index one and separable residue extension, whose residue curve is elliptic. This valuation must be that of the smooth fibre of $U$ at $t=0$: on a regular surface over a smooth base curve every other vertical divisorial valuation above a closed point of this smooth fibre is obtained by point blowups and has rational residue curve. Thus the pulled-back two-form has order zero there. At finite nonzero values the extension is \'etale at the generic fibre divisors and the smooth-fibre models agree; the order is again zero. Along horizontal divisors the extension is unramified with separable residue extension since $t^4=a$ is a Kummer equation of a unit. Their orders are zero.

At infinity use the valuation $B$ of the original $\eta=\infty$ divisor. The two successive blowups of Theorem~\ref{thm:spin-halphen-model} give the order of $\omega$ on this valuation. The two initial reduced components of the type-$\mathrm{III}$ fibre have coefficient $-1$ each. The first blowup at their tangency gives coefficient $-1-1+1=-1$ on its exceptional curve. The second blowup at the triple point gives coefficient $-1-1-1+1=-2$ on $B$. The local calculation in Theorem~\ref{thm:spin-index-p} gives an extension of the valuation of $B$ with ramification index one, separable elliptic residue extension and $v(t^{-1})=p$. On $U$ the only valuation with positive-genus residue curve over infinity is that of $M$, by the same point-blowup argument. Therefore the order of the pulled-back two-form there is $-2$. At all these generic divisors preservation of the order under the extension follows from unramifiedness with separable residue field (the extension of the corresponding DVRs is \'etale). The pullback is nonzero because the field extension is separable. Its divisor on $U$ is exactly $-2M$, as claimed.
\end{proof}

For the elliptic ruled surface associated with a nonsplit extension of $\OO$ by itself, the unique multiple fibre and the ordinary and supersingular covering constructions are described in \cite[Theorem~1.1 and Section~5.2]{TogashiUehara}. See also \cite[Section~3.1]{FongMaccan} for the translation quotients. We first show that the splitting class produced by our spectral line is linear in the fourth root of the original scalar. This will identify both projections of the ruled model in the coordinates of the connection family.

\begin{theorem}[The splitting class is linear in both characteristic types]\label{thm:spin-linear-torsor}
In Lemma~\ref{lem:spin-splitting-polynomial} one necessarily has $d=1$. Thus, with $c\in k^\times$, the splitting torsor and the smooth proper scalar surface after $t^4=a$ admit the following presentations:
\begin{equation}\label{eq:spin-linear-torsor}
 z^p-z=ct\quad(p\equiv1\pmod4),\qquad z^p=ct\quad(p\equiv3\pmod4),
 \qquad U=(E_1\times\PP^1_z)/G.
\end{equation}
In this quotient the group scheme acts by translations on $E_1$ and on the affine $z$-coordinate, fixing its infinity section on the second factor. Signs of the simultaneous translations depend on the choice of contracted product; we choose the opposite identification of the kernel when needed so that the two actions are simultaneous. The quotient has smooth reduced elliptic fibres at every $t$, the only nonreduced fibre being $pM$ at infinity. This is a description over the geometric residue field; it does not assert a descent of these identifications to the initial finite field.
\end{theorem}
\begin{proof}
In the ordinary case let $B_f$ be the smooth completion of the Artin--Schreier cover in Lemma~\ref{lem:spin-splitting-polynomial}. Its group $G$ acts on it by translations of $z$. The diagonal action on $E_1\times B_f$ is free, including at infinity, because translation by a nonidentity point of the elliptic kernel has no fixed point. The quotient $U_f$ is smooth proper and the quotient map $\pi:E_1\times B_f\to U_f$ is finite \'etale of degree $p$. Over any finite $t$ the cover has $p$ distinct geometric points, permuted transitively by $G$, so the quotient fibre is smooth and isomorphic to $E_1$. At infinity there is a single point $b_\infty$ of $B_f$ with ramification index $p$. Its elliptic fibre has quotient $M=E_1/G$; $\pi^*M=E_1\times\{b_\infty\}$ because $\pi$ is \'etale, and the scalar multiplicity is $p$. The generic fibre of $U_f$ is the required contracted product. Lemma~\ref{lem:spin-tame-canonical} gives $K_{U_f}\sim-2M$. Pulling back to the product and restricting to $\{P\}\times B_f$ for any fixed $P\in E_1(k)$ gives $K_{B_f}\sim-2b_\infty$, hence $g(B_f)=0$. The Artin--Schreier genus formula is
\[
 2g(B_f)-2=-2p+(p-1)(d+1).
\]
For clarity, the only different is at infinity. In the normalized extension valuation $v(t)=-p$, $v(z)=-d$, a monomial $z^A t^B$ of valuation one exists with $p\nmid A$. For each nontrivial translation of $z$ its change has valuation $1+d$, from the leading term of $(1+j/z)^A-1$. This gives the different exponent $(p-1)(d+1)$ and the formula by Riemann--Hurwitz. Thus $d=1$.

In the supersingular case use the purely inseparable splitting field $k(u)$ with $u^p=t$. The polynomial $g(u)$ given by $g(u)^p=f(u^p)$ has degree $d$ and nonzero derivative. The height-one action on the generic product $E_1\times\PP^1_u$ is described by the rational derivation $\delta+(1/g'(u))\partial_u$, where $\delta$ is a nonzero invariant vector field on $E_1$ with $\delta^p=0$, after choosing signs for the translations. Indeed $z=g(u)$ has derivative one for this derivation and its action on the elliptic factor is the translation action of $\alpha_p$. Its invariant field is the function field of the contracted product. Saturate the line it generates in the tangent bundle, or equivalently use the generator
\[
 D'=g'(u)\delta+\partial_u.
\]
On the affine $u$-line this is a nowhere zero regular field. At infinity, in the coordinate $w=1/u$, the generator $w^{d-1}D'$ is of the form $b(w)\delta-w^{d+1}\partial_w$, with $b(0)\ne0$ because $p\nmid d$. The resulting rank-one saturated $p$-closed foliation $\mathcal F$ is a subbundle of the tangent bundle everywhere, and
\[
 \mathcal F\simeq\OO(-(d-1)L_\infty),\qquad L_\infty=E_1\times\{\infty\}.
\]
Here the divisor of the rational generator $D'$ as a section of this line bundle is $-(d-1)L_\infty$. We use the standard height-one quotient theorem and canonical divisor formula for a regular $p$-closed foliation \cite{EkedahlFoliations}: its quotient $\pi:E_1\times\PP^1_u\to U_f$ is finite purely inseparable of degree $p$, with $U_f$ smooth, and
\begin{equation}\label{eq:spin-foliation-canonical}
 K_{E_1\times\PP^1_u}\sim\pi^*K_{U_f}+(p-1)\mathcal F
\end{equation}
where the last term denotes the divisor class of the foliation line bundle. The quotient is proper, and may equivalently be formed by the local rings of constants of the foliation.

The fibre assertions needed for Lemma~\ref{lem:spin-tame-canonical} hold also for this quotient. At finite $u_0$ the generator is transverse to the divisor $u=u_0$ and $t-u_0^p=(u-u_0)^p$; the ramification index of the divisor in the height-one quotient is $p$ and its residue field is unchanged. At infinity it is tangent to $L_\infty$ and restricts to the invariant elliptic vector field. The ramification index there is one, the residue curve is $E_1/\alpha_p$, and the scalar multiplicity is $p$. These local statements can also be seen in formal slice coordinates for a smooth rank-one foliation. Namely choose a local generator $D$ and a parameter $r$ with $Dr=1$ (rescale the generator). Since $D^p$ is proportional to $D$, applying it to $r$ gives $D^p=0$. The projection $h\mapsto\sum_{j=0}^{p-1}(-r)^jD^jh/j!$ produces invariants congruent to $h$ modulo $r$. At finite $u_0$ take $r=u-u_0$, so the quotient has local parameters $r^p$ and an invariant lifting a parameter of the elliptic curve. At infinity take $r$ in the elliptic direction; $D(w)\in(w^{d+1})$, so the invariant projection of $w$ is $w$ modulo $w^2$. The quotient has local parameters $r^p$ and that invariant uniformizer of the reduced fibre. Thus all reduced fibres are smooth and $\pi^*M=L_\infty$. Apply Lemma~\ref{lem:spin-tame-canonical} and \eqref{eq:spin-foliation-canonical} to obtain
\[
 -2L_\infty\sim -2L_\infty-(p-1)(d-1)L_\infty.
\]
Intersect with $\{P\}\times\PP^1_u$ to get $d=1$. Now $z=g(u)$ is an affine coordinate, the group scheme acts by translations of $z$ on its projective completion, and the quotient is precisely \eqref{eq:spin-linear-torsor}. This completes the proof in both cases.
\end{proof}

\begin{corollary}[The spectral ruling and its scalar pencil]\label{cor:spin-ruled-model}
The surface $U$ of Theorem~\ref{thm:spin-linear-torsor} is the projectivization over $E_0$ of the nontrivial rank-two extension of $\OO_{E_0}$ by itself. The ruling $q:U\to E_0$ extends the spectral line-class map after the scalar base change; its infinity section is $M$. In these coordinates the section formula of Zahariuc \cite[Proposition~2.2]{Zahariuc} gives, for every integer $n\ge0$,
\[
 h^0(U,\OO_U(nM))=1+\left\lfloor\frac np\right\rfloor.
\]
In particular the complete pencil $|pM|$ gives the scalar $t$, and there is no moving linear system $|nM|$ for $0<n<p$.
\end{corollary}
\begin{proof}
Projection on the elliptic factor exhibits the quotient in \eqref{eq:spin-linear-torsor} as the associated projective-line bundle of the $G$-torsor $E_1\to E_0$. The representation on a two-dimensional space giving translations of the affine coordinate is unipotent, an extension of the trivial character by itself. Its associated vector bundle has extension class the image of the isogeny torsor in $H^1(E_0,\OO_{E_0})$. This class is nonzero: the exact sequence $0\to G\to\mathbb G_a\to\mathbb G_a\to0$ induces an injection $H^1(E_0,G)\to H^1(E_0,\mathbb G_a)$ because the map on $H^0=k$ is surjective. The isogeny torsor is nontrivial, as its total space is a connected smooth curve, not a trivial product torsor. Since $h^1(E_0,\OO)=1$, all nonzero extension classes give the same vector bundle up to isomorphism, the classical bundle $F_2$ of \cite{AtiyahElliptic}. In either case the quotient of the infinity section is identified with $E_0$. For clarity we recover the known section count directly from the quotient, keeping track of which function gives the pencil. Pull back rational functions with pole divisor at most $nM$ along the finite faithfully flat quotient map. On the product these are just polynomials in $z$ of degree at most $n$ (the elliptic factor has only constant global functions). Descent imposes invariance under $G$; the invariant polynomial rings are $k[z^p-z]$ for the constant translation group and $k[z^p]$ for $\alpha_p$, respectively. In both cases the degree of the generator is $p$, giving the assertion. The associated quotient projection agrees with $\gamma_1$ on the generic fibre by the contracted product description.
\end{proof}

\begin{theorem}[A quotient presentation and an explicit minimal multisection]\label{thm:spin-quotient-multisection}
Up to the choice of a fourth root of unity $i$ and of constant coordinates on the elliptic curve, the scalar surface is birational over $k(a)$ to the quotient of $E_1\times\PP^1_z$ by the translations of Theorem~\ref{thm:spin-linear-torsor} and a fourth-order action. The latter acts on the constant elliptic factor by $\rho(w,y)=(-w,-iy)$ and on $z$ by $z\mapsto iz$ in the ordinary case, or $z\mapsto i^{1/p}z$ in the supersingular case. In particular the scalar function upstairs is
\[
 a=c^{-4}(z^p-z)^4\quad(p\equiv1\pmod4),\qquad
 a=c^{-4}z^{4p}\quad(p\equiv3\pmod4).
\]
The image of the origin ruling gives a rational multisection of degree exactly $p$ of the original surface. In the coordinate $u=z^4$ its scalar function is
\begin{equation}\label{eq:spin-explicit-multisection}
 a=c^{-4}u(u^{(p-1)/4}-1)^4\quad(p\equiv1\pmod4),\qquad
 a=c^{-4}u^p\quad(p\equiv3\pmod4).
\end{equation}
The first map is separable with Galois closure of group $(\ZZ/p\ZZ)\rtimes\mu_4(k)$; the second is purely inseparable. In the ordinary case the strict transform of this particular multisection on $S_p$ meets the central dormant component $D$ transversely in exactly $(p-1)/4$ distinct points. This does not identify it with the exceptional original flag $\xi=-1$.
\end{theorem}
\begin{proof}
The scalar base extension $t^4=a$ has automorphism $t\mapsto it$. It acts on the constant Jacobian after the scaling $U=t^6w$, $V=t^9y$ in $V^2=U^3+a^3U$, giving $\rho$. The degree-$p$ isogeny and the torsor $\gamma_1^{-1}(O)$ descend from $K$, so their deck actions are compatible with the kernel and with the contracted product. In the ordinary case $\sigma(z)$ satisfies $\sigma(z)^p-\sigma(z)=cit$, so $\sigma(z)=iz+j$ for some $j\in\FF_p$. Translating $z$ by a constant in $\FF_p$ removes $j$, since $i\in\FF_p$ and $i\ne1$. In the supersingular case uniqueness of $p$th roots gives $\sigma(z)=i^{1/p}z$. In either case trivializing $C$ using the point of $T$ over its splitting field gives the product presentation with the indicated linear Jacobian action, since the trivialization is translation by that point and is equivariant for the scalar deck action. Thus the quotient by the order-four action descends the surface, and the scalar function follows directly from \eqref{eq:spin-linear-torsor}. The action on $E_1$ fixes its origin. The origin ruling therefore gives a point of $C$ over the splitting field $k(z)$ fixed by the fourth-order subgroup, hence defined over $k(u)$ with $u=z^4$. The equations in \eqref{eq:spin-explicit-multisection} follow. Their degree is $p$, so by index $p$ the point is not defined over a proper subfield over $K$. This produces a multisection of the stated degree on the proper model. The ordinary splitting extension $k(z)/k(a)$ is Galois of degree $4p$, with affine transformations $z\mapsto i^jz+b$, $b\in\FF_p$. The order-four subgroup has trivial core, because conjugation by a nontrivial translation moves every nonidentity scaling. Thus it is the Galois closure group of the degree-$p$ map. Alternatively separability follows from differentiating $u(u^n-1)^4$ with $n=(p-1)/4$: its derivative is $-(u^n-1)^3$. The supersingular expression is visibly purely inseparable.

For the intersection statement, over $t=0$ in the ordinary product there are the $p$ points $z\in\FF_p$. The translation quotient identifies its elliptic fibre with $E_1$ by choosing $z=0$. The points of the origin ruling over the other $z$ become nonzero points of the cyclic kernel of $\phi$, up to a common choice of sign. The fourth-order action permutes these in free orbits of size four: its action on the translation coordinate of the splitting cover is multiplication by $i$, and the elliptic action is compatible with it. These $(p-1)/4$ points on the quotient of the elliptic fibre are smooth points of the central component away from the fixed-point singularities of the fourth-order quotient. The origin ruling meets the fibre transversely on the product because $dt/dz=-1/c$; both quotient maps are \'etale locally at these points. The local model is the cyclic quotient model of Theorem~\ref{thm:spin-central-IIIstar}, so these are transverse intersections on the central component of the relatively minimal surface as well. The remaining parameter $u=0$ has scalar zero of order one, by \eqref{eq:spin-explicit-multisection}, and cannot meet a fibre component of multiplicity four. This accounts for all intersections. No corresponding transverse-intersection assertion is made in the supersingular case.
\end{proof}

\begin{corollary}[A second rational pencil and its degree-$p$ restriction to the dormant component]\label{cor:spin-lattes-pencil}
The ruling $q$ on $U$ descends to a rational pencil on $S_p$ with target $E_0/\langle\rho_0\rangle\simeq\PP^1$, where $\rho_0$ is the compatible fourth-order automorphism of $E_0$. Its general member is a rational curve. On the original infinity boundary valuation $B$ of Theorem~\ref{thm:spin-halphen-model} it has degree one. On the central dormant component $D$ its restriction is, in the quotient coordinates, the degree-$p$ map
\[
 E_1/\langle\rho\rangle\longrightarrow E_0/\langle\rho_0\rangle
\]
induced by $\phi$. For $p\equiv1\pmod4$ this is a separable Latt\`es map. Over each of the two target points with inertia four its ramification indices are one copy of $1$ and $(p-1)/4$ copies of $4$; over the point with inertia two they are one copy of $1$ and $(p-1)/2$ copies of $2$. There is no other ramification. For $p\equiv3\pmod4$ the map is purely inseparable of degree $p$. This pencil is not the original flag map: the latter has degree $d_p<p$ on $D$ for sufficiently good $p$.
\end{corollary}
\begin{proof}
The ruling descends by equivariance of the isogeny and the fourth-order action. The general point of $E_0/\langle\rho_0\rangle$ has four distinct preimages on $E_0$; the corresponding four rational ruling fibres on $U$ are identified by the order-four action. On the infinity section $M$ the ruling is the identity to $E_0$, so after the quotient its restriction to the boundary valuation $B$ is an isomorphism of the rational residue curves. The lift of the central component under $t^4=a$ is the smooth elliptic fibre at zero, which is identified with $E_1$ by the splitting point $z=0$; this also holds scheme-theoretically for the reduced fibre in the supersingular quotient. There the ruling is the isogeny $\phi$. The central valuation corresponds to that elliptic fibre by Theorem~\ref{thm:spin-central-IIIstar}, so descent gives the displayed quotient map.

For ordinary $p$, the isogeny is \'etale and bijective on prime-to-$p$ torsion. The automorphism of order four has two fixed points and an orbit of two points fixed by its square but not by itself; these are all on the two-torsion subgroup. Over either order-four fixed point, the $p$ isogeny preimages consist of a unique corresponding fixed point and $(p-1)/4$ free orbits. Over the order-two orbit the $2p$ preimages consist of one orbit of length two and $(p-1)/2$ free orbits. Comparing the local ramification indices of the two tame elliptic quotients gives exactly the indices claimed; elsewhere both quotient maps are unramified. In the supersingular case the degree-$p$ isogeny is purely inseparable and remains so on the quotient rational function fields, of degree $p$ by the degree identity. Finally the exact formula in Theorem~\ref{thm:exact-spin-flag-degree} gives $d_p<p$ for sufficiently large $p$, so these two rational functions cannot agree up to a change of target coordinate. This last distinction is essential: the Latt\`es degree is not a computation of $d_p$.
\end{proof}

\Needspace{9\baselineskip}
\section*{Concluding remarks}
For the original flag projection the dormant degree grows as $p/5$, with leading term $p/20$ at the exceptional flag. The descended ruling instead has degree $p$ on the same central component. Keeping these maps distinct explains why the abstract ruled surface alone cannot determine the flag degrees. The results for fixed parameter curves give a further arithmetic restriction. A fixed positive-genus curve has nonconstant scalar at almost all places, but this leaves open the behaviour of an individual nonfinite arithmetic point on the varying dormant divisors.

\Needspace{7\baselineskip}
\section*{Data and code availability}
The accompanying computational supplement includes \texttt{verify\_certificates.py}, two companion modules, a README, a reference run and the monic gcd coefficients for all $243$ specializations. The checks cover the $E_8$ enumeration, the chart linear system, the quadratic-field intertwiner and its reduction, the stability and residue arithmetic, the exceptional weighted heights, and the three polynomial recurrences. They use exact integer, rational, quadratic-field and finite-field arithmetic. The paper gives the matrices and finite procedures needed to reproduce the calculations without external data.

\Needspace{11\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, preparation of the verification code, and revision of the exposition.
The author is responsible for the independent verification of the
mathematical statements, proofs, and references and assumes full
responsibility for the content of the manuscript.

\Needspace{11\baselineskip}

\end{document}